%% file: main.tex
\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}
\makeatletter\def\switch@array{}\makeatother 

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{apptheorem}{Theorem}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}

\newcommand{\wt}{\operatorname{wt}}

\newcommand{\row}{\operatorname{row}}

\newcommand{\ddressed}{d_{\mathrm{dr}}}
\newcommand{\dbare}{d_{b}}

\begin{document}

\title{Universal Check-Weight-4 Rate--Distance Trade-Offs and Exact Weight Thresholds for Qubit Stabilizer and Subsystem Codes}

\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}

\begin{abstract}
Low-weight parity checks are vital for fault-tolerant quantum memories, yet known constant-rate stabilizer codes with growing distance require check weight at least five, whereas two-dimensional surface codes achieve weight four only at vanishing rate. We prove that this gap reflects a universal obstruction independent of spatial geometry, qubit degree, degeneracy, and Calderbank--Shor--Steane (CSS) structure. Pairing local Pauli anticommutations into a global cycle-space constraint and evolving a continuous-time elimination potential, we show that every static qubit stabilizer code ($k > 0$) of check weight at most four obeys $k\ln d \le \gamma n < n$ ($\gamma = \tfrac{1}{2}+3e^{-2} < 0.907$). Weight five is thus the exact stabilizer threshold for positive rate and diverging distance—attained unconditionally at logarithmic distance by hyperbolic $\{5,5\}$ quotients and conditionally at linear distance via CSS weight-5 reduction—imposing superlinear or quadratic overhead on static weight-4 reduction. For arbitrary-degree two-axis and CSS codes, weight-4 checks enforce $k(d+\beta_d) \le n$ ($\beta_d=1$ for $d\ge 4$) and $d\ln(2d) \le 12n$ ($13n$ two-axis), one-sided column weight $\le 2$ enforces $kd^2 = O(n)$ for weight-4 CSS codes, and every integer cap $w \ge 5$ has exact limiting rate $1-4/w$ as $d \to \infty$. For subsystem codes, weight-4 centers obey $k\ln d_{\mathrm{dr}} \le n$, weight-4 gauges require $r=\Omega(n)$ gauge qubits at positive rate and diverging bare distance, and asymptotically good families reach strictly weight-2 general-Pauli (or weight-3 CSS) gauges at optimal total degree $D_G=4$ with bounded center weight, while $D_G \ge 4$ and center weight $b_S \ge 5$ are necessary.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Fault-tolerant quantum computation relies on quantum error-correcting codes whose parity-check measurements involve as few physical qubits as possible. High-weight checks increase syndrome-extraction circuit depth, amplify correlated hook errors, and degrade fault-tolerance thresholds. Although asymptotically good quantum low-density parity-check (qLDPC) codes—simultaneously maintaining constant encoding rate $k/n = \Omega(1)$ and linear minimum distance $d = \Omega(n)$—have been constructed with bounded check weight and qubit degree~\cite{PK2022,LZ2022,DHLV2023}, their native check weights are large constants, and even the sharpest weight-reduction procedures stop at check weight five~\cite{Hastings2021,HLL2025}. Conversely, two-dimensional surface and toric codes require only weight-four checks, but Euclidean locality enforces the Bravyi--Poulin--Terhal (BPT) trade-off $kd^2 = O(n)$~\cite{BPT2010} (cf.~Ref.~\cite{BT2009}), forcing the encoding rate to vanish as distance grows.

This contrast raises a fundamental architectural question: is the failure of weight-four stabilizer codes to achieve constant rate with growing distance merely an artifact of two-dimensional geometry and bounded qubit degree, or does maximum check weight four impose a universal obstruction across all binary Pauli stabilizer codes? Prior work established that weight-three stabilizer checks cannot even correct single-qubit errors ($d \le 2$)~\cite{Wang2026,Wei2026}, that homological surface codes obey $kd^2 = O(n \log^2(2k))$~\cite{Delfosse2013}, and that doubly regular $\mathrm{CSS}^*(4)$ codes—where every qubit belongs to exactly two $X$ checks and two $Z$ checks—reduce to generalized surface codes obeying $kd^2 = O(n)$~\cite{Wang2026}. Recent studies have also examined CSS weight converses~\cite{Mergen2026}, non-CSS stabilizer code constructions~\cite{Baldelli2026,YuanBaspin2026}, sparse circuit-derived subsystem codes~\cite{BFHS2017,BW2026}, and topological weight-four subsystem architectures~\cite{LiangChen2026}. Yet for arbitrary-degree CSS codes, general non-CSS stabilizer codes mixing $X, Y, Z$ axes at individual qubits, and general subsystem codes with non-commuting gauge generators, the exact check-weight thresholds and universal rate limits remained open.

In this work, we resolve the universal check-weight phase diagram for static binary Pauli stabilizer and subsystem codes (Fig.~\ref{fig:phase} and Table~\ref{tab:prior_work}). The central obstacle for non-CSS stabilizer codes is local axis frustration: even a qubit of degree three can experience all three Pauli axes $X, Y, Z$ simultaneously, blocking conventional single-site elimination because discarding any one incident check still leaves two locally anticommuting generators. We overcome this barrier through a global structural law of commuting Pauli operators: two checks that anticommute on one qubit must anticommute on an even number of qubits overall. Pairing these local anticommutations across the code produces a multigraph of local cycle equations whose dependency rank guarantees an abundance of low-cost deletable regions—closed components, leaf regions, and star sites—whose removal lifts surviving logical operators with strictly controlled weight.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_phase_diagram.pdf}
\caption{Check-weight phase diagram for static binary Pauli stabilizer and subsystem codes. (a)~Universal asymptotic rate ceiling $\limsup k/n$ as $d \to \infty$ versus integer check-weight cap $w$. Static stabilizer codes suffer $d \le 2$ for $w \le 3$ and hit a universal feasibility wall at $w = 4$, where $k\ln d \le \gamma n$ forbids diverging distance at any positive rate. For $w \ge 5$, CSS and two-axis codes obey the exact limiting rate ceiling $1 - 4/w$ (solid navy curve), attained unconditionally by hyperbolic $\{w,w\}$ congruence quotients; unrestricted Pauli checks at $w = 5$ obey $\limsup k/n \le 7/25$ (amber diamond). (b)~Feasibility map comparing static stabilizer codes, CSS subsystem codes, and general-Pauli subsystem codes across maximum generator weight $w$. Non-commuting gauges lower the asymptotically good threshold from $w = 5$ (stabilizer, achieving $d = \Omega(\ln n)$ unconditionally and $d = \Omega(n)$ conditionally via the CSS weight-5 reduction~\cite{HLL2025}) to $w = 3$ (CSS subsystem) and strictly $w = 2$ (general-Pauli subsystem) at optimal total gauge degree $D_G = 4$, necessarily incurring linear gauge-qubit overhead $r = \Omega(n)$ (for $w \le 4$, $R > 0$, $\dbare \to \infty$) and stabilizer center weight $b_S \ge 5$ (for $R > 0$, $\ddressed \to \infty$).}
\label{fig:phase}
\end{figure*}

Four main theorems carry the resulting architectural arc:
\begin{enumerate}
\item \emph{Universal weight-4 stabilizer no-go and weight-5 threshold} (Theorem~\ref{thm:w4} and Corollary~\ref{cor:threshold}): Every weight-4 binary Pauli stabilizer code with $k > 0$ obeys $k \ln d \le \gamma n < n$ ($\gamma = \tfrac{1}{2} + 3e^{-2} < 0.907$), alongside strict $49k < 13n$ at $d \ge 3$ and $d \le (3n+8)/7$ at fixed $k$. For arbitrary-degree two-axis and CSS codes, this sharpens to $k(d+\beta_d) \le n$, caps $5k, 8k, 9k \le n$ ($d \ge 3, 4, 5$), and unconditional sublinear distance $d \ln(2d) \le 12n$ (CSS) or $13n$ (two-axis). Weight five is thus the exact threshold for positive rate and $d \to \infty$—attained unconditionally at $d = \Omega(\ln n)$ by hyperbolic $\{5,5\}$ quotients and conditionally at linear distance via CSS weight-5 reduction~\cite{HLL2025}—forcing $\Omega(n_0 \ln n_0)$ (general) or $\Omega(n_0^2)$ (two-axis) qubits for static weight-4 reduction preserving $K, D = \Theta(n_0)$.

\item \emph{Exact universal rate limits for $w \ge 5$ and mixed weights} (Theorem~\ref{thm:rate_caps}): For every integer cap $w \ge 5$, the supremum of $\limsup k/n$ over all CSS or two-axis families with $d \to \infty$ is exactly $1 - 4/w$ ($1/5$ at $w = 5$), elevating hyperbolic $\{w,w\}$ tilings~\cite{Delfosse2013,BT2016} to universally rate-optimal families regardless of graph topology or qubit degree. For unrestricted Pauli checks at $w = 5$, $\limsup k/n \le 7/25$ as $d \to \infty$.

\item \emph{One-sided graphical square-root law} (Theorem~\ref{thm:graphical}): Whenever a weight-4 CSS code ($k > 0$) has column weight at most two on \emph{just one} check matrix—with column weights on the opposite matrix unbounded and up to $b' \le n$ exceptional columns permitted—a growing-squares perimeter identity yields $k \le C_0(n - b')/d^2 + (1 + C_1)b'$, relaxing both 2D locality~\cite{BPT2010} and doubly regular $\mathrm{CSS}^*(4)$~\cite{Wang2026}.

\item \emph{Subsystem code phase boundary and optimal weight-2, degree-4 threshold} (Theorem~\ref{thm:subsystem}): Weight-4 centers alone force $k \ln \ddressed \le n$ for arbitrary gauges and $r$. Weight-4 gauges evade the stabilizer barrier at positive rate and diverging bare distance only with $r = \Omega(n)$ gauge qubits—explicitly $(k - 21r)\ln \ddressed \le \gamma n$ and $k \le n/\ln \dbare + 40(n+4m)/\ln(1+n/r)$ ($\dbare > 1$, second term zero at $r = 0$). Constructively, a double-copy cancellation gadget maps good CSS qLDPC codes~\cite{PK2022} to good general-Pauli subsystem codes with \emph{strictly weight-2} gauges, optimal total degree $D_G = 4$, and bounded center weight—strictly below Wire Codes~\cite{BW2026} (weight 3) and the weight-3 CSS threshold (below which weight-2 CSS gauges obey the Griesmer bound $n \ge \max\{d_Z B_2(k,d_X), d_X B_2(k,d_Z)\}$ and, for $\ddressed > 1$, $b_S \ge 2\max(d_X, d_Z)$).
\end{enumerate}

The paper is organized as follows. Section~\ref{sec:model} introduces the algebraic model and outlines the paired-commutator cycle-space mechanism. Section~\ref{sec:w4} presents Theorem~\ref{thm:w4}, Corollary~\ref{cor:threshold}, three-axis interpolation, and deterministic polynomial-time logical witnesses. Section~\ref{sec:rate_graphical} develops the universal weight-$w$ rate limits (Theorem~\ref{thm:rate_caps}) and the one-sided graphical square-root law (Theorem~\ref{thm:graphical}). Section~\ref{sec:subsystem} establishes the subsystem resource laws and exact weight-2, degree-4 threshold (Theorem~\ref{thm:subsystem}). Section~\ref{sec:extremal} collects extremal non-CSS and tightness witness families together with deterministic computational verification, and Section~\ref{sec:discussion} discusses architectural implications, dynamical codes, and open problems. Complete proofs and closely coupled structural extensions appear in Appendices~\ref{app:cycle}--\ref{app:extremal}.

\begin{table*}[t]
\centering
\caption{Positioning relative to prior check-weight, geometric, and subsystem code trade-offs. All bounds in this work apply to codes with $k > 0$, require zero spatial geometry, and allow arbitrary degeneracy and redundant check lists.}
\label{tab:prior_work}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Work & Setting & Assumptions & Principal Result \\
\midrule
Bravyi--Poulin--Terhal~\cite{BPT2010} & 2D local commuting projectors & Spatial 2D locality & $kd^2 = O(n)$ \\
Delfosse~\cite{Delfosse2013}; Breuckmann--Terhal~\cite{BT2016} & Homological / hyperbolic surface codes & Surface tiling of bounded degree & $kd^2 = O(n\log^2(2k))$; $\{w,w\}$ rate $1-4/w$ \\
Wang \emph{et al.}~\cite{Wang2026} & Check-weight-constrained codes & $w \le 3$; $\mathrm{CSS}^*(4)$ (deg.~2+2); wt.-2 CSS subsys. & $d \le 2$; $kd^2=O(n)$ on $\mathrm{CSS}^*(4)$; $kd \le n$, $d \le \sqrt{n}$ \\
Wei \emph{et al.}~\cite{Wei2026}; Zhang~\cite{Zhang2026} & Low-weight stabilizers & $w \le 3$; finite $n \le 9$ LP; $[[11,3,3]]$ & NP-hard opt.\ wt.; $w \le 3 \Rightarrow d \le 2$; $n \le 9$ LP; wt.\ 5 for $[[11,3,3]]$ \\
Baspin--Williamson~\cite{BW2026} & Wire Codes (subsystem) & Bounded-weight stabilizer input & Good subsys.\ codes, gauge wt.~3, multi-qubit deg.~3 \\
\midrule
\textbf{This work (Theorem~\ref{thm:w4})} & \textbf{All wt.-4 Pauli \& two-axis/CSS} & \textbf{Unrestricted geometry \& degree} & $k\ln d \le \gamma n$; $49k < 13n$ ($d \ge 3$); $k(d+\beta_d) \le n$ (2-axis/CSS); $d\ln(2d) \le 12n$ (CSS) / $13n$ (2-axis) \\
\textbf{This work (Theorem~\ref{thm:rate_caps})} & \textbf{Mixed wt.\ \& integer cap $w \ge 5$} & \textbf{Unrestricted geometry \& degree} & As $d \to \infty$: exact CSS/2-axis $\sup R = 1 - 4/w$ (int.\ $w \ge 5$); Pauli $w=5$ cap $7/25$ \\
\textbf{This work (Theorem~\ref{thm:graphical})} & \textbf{One-sided graphical wt.-4 CSS} & \textbf{Col.\ wt.\ $\le 2$ on one side ($b'$ exc.)} & $k \le C_0(n-b')/d^2 + (1+C_1)b'$ (unbounded other side) \\
\textbf{This work (Theorem~\ref{thm:subsystem})} & \textbf{Subsystem codes (wt.\ 4, 3, 2)} & \textbf{Unrestricted geometry \& degree} & At $R > 0, \dbare \to \infty$: $r = \Omega(n)$ (wt.~4); good wt.-2 Pauli at opt.\ $D_G = 4$; $D_G \ge 4, b_S \ge 5$ nec.\ for good families \\
\bottomrule
\end{tabularx}
\end{table*}

\section{Formal Model and the Paired-Commutator Cycle-Space Mechanism}
\label{sec:model}

\subsection{Stabilizer and subsystem conventions}

Modulo overall phases, $n$-qubit Pauli operators form the binary symplectic space $V_n = \F_2^{2n}$. Writing $v = (x, z)$ with local pairs $(x_i, z_i) \in \{00, 10, 01, 11\}$ representing $I, X, Z, Y$ on qubit $i \in \{1,\dots,n\}$, the nondegenerate symplectic form
\begin{equation}
[v, v'] = x \cdot z' + z \cdot x' \in \F_2
\end{equation}
vanishes if and only if $v$ and $v'$ commute, and defines the orthogonal complement $H^\perp = \{v \in V_n : [v, h] = 0\ \forall h \in H\}$. The physical weight $|v| = \wt(v)$ counts qubits $i$ where $(x_i, z_i) \neq (0,0)$. Throughout, all logarithms are natural unless explicitly indicated, and $a_+ = \max(a, 0)$.

A \emph{stabilizer code} is specified by an isotropic subspace $S \subseteq S^\perp$ of dimension $m = n - k$ with $k > 0$ logical qubits. Its logical quotient $S^\perp / S$ has dimension $2k$ and minimum distance
\begin{equation}
d = \min\{|v| : v \in S^\perp \setminus S\}.
\end{equation}
Degenerate codes (stabilizers of weight below $d$) and redundant generating lists are fully allowed. A \emph{weight cap} $w$ bounds $\wt(A) \le w$ for every row $A$ of a generating list; given a basis extracted from the list, $B$ counts qubits on which all three nonidentity Pauli axes $X, Y, Z$ occur, and $\Delta = \sum_A (|A| - 4)_+$ measures the total excess weight above four.

A presentation is \emph{two-axis} if at most two nonidentity Pauli axes occur on each qubit; single-qubit Cliffords rotate each site locally to $X$ and $Z$, while individual generators may still mix $X$ and $Z$ across different qubits. A code is \emph{CSS} if it admits pure-$X$ and pure-$Z$ check matrices $H_X, H_Z$ satisfying $H_X H_Z^\top = 0$; in any CSS frame, replacing a mixed basis check by one of its pure parts preserves membership in $S$ without increasing weight. Writing $C_X = \row H_X$, $C_Z = \row H_Z$, the pure logical quotients $\mathcal{L}_X = C_Z^\perp / C_X$ and $\mathcal{L}_Z = C_X^\perp / C_Z$ have minimum nonzero weights $d_X, d_Z$ with $d = \min(d_X, d_Z)$.

A \emph{subsystem code} is defined by an arbitrary gauge subspace $G \subseteq V_n$ with stabilizer center $S = G \cap G^\perp$ of dimension $s = \dim S$. The symplectic quotient $G / S$ has even dimension $2r$ (giving $r$ gauge qubits), $m = \dim G = s + 2r = n - k + r$, and $k = n - s - r > 0$ protected logical qubits. Its center, dressed, and bare distances are
\begin{align}
d_S &= \min_{v \in S^\perp \setminus S} |v|, \qquad
\ddressed = \min_{v \in S^\perp \setminus G} |v|, \nonumber \\
\dbare &= \min_{v \in G^\perp \setminus S} |v|,
\end{align}
obeying $d_S \le \ddressed \le \dbare$.

Gauge and center generating lists have maximum row weights $w, b_S$ and maximum \emph{total} column degrees $D_G, D_S$, counting every incident generator on a qubit including weight-one checks. For code families with $n \to \infty$, \emph{positive rate} means $\liminf k/n > 0$, \emph{asymptotic goodness} requires both $\liminf k/n > 0$ and $\liminf \ddressed/n > 0$ (or $\liminf d/n > 0$ for stabilizers), and \emph{qLDPC} requires bounded check weights and column degrees.

\subsection{Why three-axis qubits block single-site elimination and how paired commutators break the deadlock}

In a weight-four stabilizer code with $k > 0$, an independent basis of $n - k$ checks contributes at most $4(n - k)$ total qubit incidences, so the average qubit degree is strictly below four. For two-axis (and CSS) codes, assigning a continuous price clock to each local $(i, X)$ and $(i, Z)$ slot drives an elementary elimination process (Appendix~\ref{app:twoaxis}): whenever a slot's remaining degree drops to one or zero, deleting the qubit and its unique opposite-axis pivot lifts surviving logical operators by paying only the clock time $t$, immediately yielding $kd \le n$ and its sharpened refinements.

General non-CSS codes defeat this single-site mechanism even at degree three. Consider a qubit $q$ touched by three checks carrying $X, Z, Y$, respectively (Fig.~\ref{fig:mechanism}(a), left). Every nonzero local Pauli on $q$ anticommutes with \emph{two} incident checks, so removing any single pivot leaves two locally anticommuting generators whose syndromes cannot be decoupled on $q$ alone.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_cycle_mechanism_envelopes.pdf}
\caption{Paired-commutator cycle-space mechanism and universal weight-4 rate--distance envelopes. (a)~Mechanism schematic: a three-axis local subgraph blocks single-site elimination already at degree three (left), but global commutation pairs every local anticommutation across qubits into a multigraph $\Gamma$—illustrated for a degree-four three-axis site $q$ carrying $A(X), D(X), B(Z), C(Y)$ whose four active edges form a leaf $U$ with a single exiting edge $BC$ (center)—exposing deletable closed, leaf, and star regions $U$ for regional deletion and bounded-cost logical lifting (right). (b)~Quantitative weight-4 rate--distance envelopes ($k/n$ versus $d$ on logarithmic axes): universal general-Pauli bound $\gamma/\ln d$ (crimson, capped strictly below $13/49$ for $d \ge 3$), arbitrary-degree two-axis/CSS bound $1/(d+\beta_d)$ (navy, with finite caps $1/5, 1/8, 1/9$ for $d \ge 3, 4, 5$), and rotated toric scaling $2/d^2$ (dashed teal), plotted against extremal witnesses $[[4,2,2]]$, genuinely non-CSS $[[8p,2p,3]]$ ($\eta = 9/4 > 2$, gold star), tight CSS $[[10,2,3]]$ and $[[16,2,4]]$ (navy squares), and non-CSS subdivided cubes $[[12L^2+2, 3, 2L+1]]$ (amber circles).}
\label{fig:mechanism}
\end{figure*}

Global commutation provides the missing handle. Because every pair of stabilizer basis checks $A, B$ commutes globally, the number of qubits where $A$ and $B$ anticommute locally is even. At each mixed qubit $i$ we form the local complete multipartite graph $K_i$ of incident checks grouped by Pauli axis, and pair the occurrences of every anticommuting check pair $\{A, B\}$ across distinct qubits to build a loopless multigraph $\Gamma$ (Fig.~\ref{fig:mechanism}(a), center). Any linear combination of basis checks induces cut values along the edges of each $K_i$ obeying $t_i - h_i + 1$ local cycle equations, where $h_i$ is the local degree and $t_i = |E(K_i)|$. The dependencies among these cycle equations across $\Gamma$ are precisely the edge subsets that form an even subgraph inside every $K_i$.

Decomposing the active edges of $\Gamma$ into 2-connected blocks and traversing each block in forward and reverse $st$-order bounds the global cycle-dependency dimension $D$ in terms of local inactive-incidence losses. Integrality of those local losses guarantees that the surplus $2k = 2(n - m)$ must be carried by a small taxonomy of low-boundary objects: whole components of $\Gamma$, closed active components, \emph{leaves} (active components leaking at most two inactive incidences, all at one qubit), \emph{stars} (mixed sites of axis multiplicities $(a, 1)$ with $a \ge 1$), and one-axis sites. On every such region $U$, the odd-commutator graph of restricted checks reduces to at most two disjoint stars; deleting $U$ and lifting surviving logicals via Eq.~\eqref{eq:a_lift} (Appendix~\ref{app:cycle}) requires at most two local corrections, whose total weight is controlled by a potential $Q(t)$ with nonincreasing ratio $Q(t)/t$ integrated up to $t \uparrow d/4$. The same cycle-space architecture extends cleanly to mixed check weights (Appendix~\ref{app:mixed}) and to subsystem codes with non-commuting gauges via an auxiliary-rank lemma (Appendix~\ref{app:subsystem}).

\section{Universal Check-Weight-4 Stabilizer Trade-Offs and the Weight-5 Threshold}
\label{sec:w4}

Our flagship stabilizer theorem unifies the universal non-CSS obstruction with sharpened arbitrary-degree two-axis and CSS trade-offs. Throughout, define $\gamma = \tfrac{1}{2} + 3e^{-2} = 0.9060\ldots < 0.907$ and $\beta_j = \min\{1, (j/2 - 1)_+\}$ for integers $j \ge 1$ (so $\beta_1 = \beta_2 = 0$, $\beta_3 = 1/2$, and $\beta_j = 1$ for $j \ge 4$).

\begin{theorem}[Universal Check-Weight-4 Stabilizer Trade-Offs]
\label{thm:w4}
Let $S \subset V_n$ be an $[[n, k, d]]$ binary Pauli stabilizer code with $k > 0$ admitting a (possibly redundant) generating list of check weight at most four, with completely unrestricted qubit degrees and arbitrary degeneracy.
\begin{enumerate}
\item[(a)] \emph{General Pauli stabilizer codes.} The parameters satisfy
\begin{equation}
k \ln d \le \gamma n < n, \qquad \gamma = \tfrac{1}{2} + 3e^{-2} < 0.907.
\label{eq:thm1_univ}
\end{equation}
At finite distance $d \ge 3$, the encoding rate obeys the strict inequality
\begin{equation}
49k < 13n.
\label{eq:thm1_49_13}
\end{equation}
Even at fixed logical dimension $k \ge 1$,
\begin{equation}
d + \max\bigl\{0, \lceil(d-5)/3\rceil\bigr\} \le n - d + 1, \qquad d \le \frac{3n + 8}{7}.
\label{eq:thm1_fixedk}
\end{equation}
\item[(b)] \emph{Two-axis and CSS codes.} If $S$ admits a two-axis (in particular, CSS) generating list of weight at most four, then for every nonnegative slot pricing $a_{iP} \ge 0$ ($P \in \{X, Z\}$, where a Pauli operator pays $a_{iP}$ for each slot $(i, P)$ with which it anticommutes locally) there exist $k$ independent commuting logical operators of total price at most $\tfrac{1}{2}\sum_{i,P} a_{iP}$ (pure for CSS), and a distribution on $k$-tuples of independent commuting logicals with expected load at most one per qubit. In particular,
\begin{equation}
k(d + \beta_d) \le n,
\label{eq:thm1_twoaxis}
\end{equation}
with finite-distance rate caps $5k \le n$ for $d \ge 3$, $8k \le n$ for $d \ge 4$, and $9k \le n$ for $d \ge 5$ (the first two attained by CSS codes). Moreover, for every distance $d \ge 1$,
\begin{equation}
d \ln(2d) \le
\begin{cases}
12n & \text{for CSS codes}, \\
13n & \text{for all two-axis codes}.
\end{cases}
\label{eq:thm1_sublinear}
\end{equation}
\end{enumerate}
\end{theorem}

\noindent\textit{Proof strategy.}---Part~(a) obtains Eq.~\eqref{eq:thm1_univ} by integrating the paired-commutator deletion clock of Appendix~\ref{app:cycle} up to $t \uparrow d/4$, yielding a piecewise bound in the three-axis count $B$ (Proposition~\ref{prop:interp}) whose maximum over $B$ fixes $\gamma = \tfrac{1}{2} + 3e^{-2}$ after stripping fixed single-qubit factors ($n \ge 2k$ for $d \ge 2$). Greedy witness-row pivoting inside a connected component encoding at least one qubit yields Eq.~\eqref{eq:thm1_fixedk} (Appendix~\ref{app:cycle}), while local syndrome discharging over degree/axis patterns up to degree five plus a parity-partition contradiction proves strict $49k < 13n$ (Appendix~\ref{app:twoaxis}). Part~(b) runs continuous-time two-axis slot elimination (Appendix~\ref{app:twoaxis}): prioritizing ``good double leaves'' at $t = 1$ extracts $\beta_d$ in Eq.~\eqref{eq:thm1_twoaxis}, while light-column incidence counting yields the finite-distance caps (both lifted to mixed two-axis rows by CSS doubling), and combining deleted-coordinate witnesses with the radial short-cycle bound (Lemma~\ref{lem:short_cycles}) integrates to Eq.~\eqref{eq:thm1_sublinear}.

Theorem~\ref{thm:w4} separates the weight-four regime cleanly from weight five and fixes the space overhead of any static weight-four reduction:

\begin{corollary}[Weight-5 Threshold and Weight-4 Overhead]
\label{cor:threshold}
Theorem~\ref{thm:w4} implies the following exact threshold and space-overhead bounds.
\begin{enumerate}
\item[(a)] \emph{Exact check-weight threshold $w = 5$.} Five is the smallest check-weight cap permitting binary qubit stabilizer code families with positive rate ($\liminf k/n > 0$) and diverging distance ($d \to \infty$): check weight at most four forces $d \le \exp(\gamma/R)$ whenever $k/n \ge R > 0$, whereas positive rate with $d = \Omega(\ln n)$ is achieved unconditionally by weight-five, degree-four CSS qLDPC codes (the hyperbolic $\{5,5\}$ congruence quotients of Theorem~\ref{thm:rate_caps}(a), with $k = n/5 + 2$). Upgrading $d = \Omega(\ln n)$ to asymptotically good ($d = \Omega(n)$) CSS qLDPC codes at check weight five follows upon applying the CSS weight-reduction theorem of Hsieh, Li, and Lin~\cite{HLL2025} (Theorem~1.1, preprint; cf.~Hastings~\cite{Hastings2021}) to constant-weight, constant-degree asymptotically good CSS qLDPC inputs~\cite{PK2022,LZ2022}.
\item[(b)] \emph{Space overhead of static weight-4 reduction.} Any transformation mapping inputs of length $n_0$ to a static weight-4 stabilizer code with $N$ physical qubits, $K > 0$ logical qubits, and distance at least $D \ge 1$ must satisfy
\begin{equation}
N \ge \max\bigl\{K, \lceil K \ln D / \gamma \rceil\bigr\},
\end{equation}
and $N \ge K(D + \beta_D)$ for two-axis or CSS output. In particular, preserving $K \ge \kappa n_0$ and $D \ge \delta n_0$ for fixed $\kappa, \delta > 0$ forces $N = \Omega(n_0 \ln n_0)$ for general Pauli output and $N = \Omega(n_0^2)$ for two-axis or CSS output (with the same scaling for the ancilla count $N - n_0$).
\end{enumerate}
\end{corollary}

Two structural companions proven in Appendix~\ref{app:cycle} illuminate Theorem~\ref{thm:w4}. First, the paired-commutator integral explicitly tracks the number $B$ of three-axis columns (Proposition~\ref{prop:interp}): whenever $B \le Mk$ for fixed $M \ge 0$, the bound upgrades smoothly from logarithmic to linear scaling $kd = O_M(n)$, and more generally $B/k \le a + b\ln(n/k)$ yields polynomial decay $k d^{2/(2+b)} = O_a(n)$. Second, the distance upper bounds of Theorem~\ref{thm:w4}(a) and Proposition~\ref{prop:interp}, the two-axis product bound $k(d+\beta_d) \le n$ of Theorem~\ref{thm:w4}(b), and the mixed-weight excess and finite weight-cap distance bounds of Theorem~\ref{thm:rate_caps}(a)--(d) are algorithmically constructive: Proposition~\ref{prop:witness} (Appendix~\ref{app:cycle}) gives a deterministic polynomial-time algorithm that takes an explicit check list and outputs an actual logical witness $v \in S^\perp \setminus S$ meeting the respective bound, using exact rational clock arithmetic of $O(n\ln(n+1))$ or $O(n)$ bits.

\section{Universal Weight-$w$ Rate Limits and One-Sided Graphical Square-Root Law}
\label{sec:rate_graphical}

\subsection{Mixed check weights and exact asymptotic rate ceilings}

How quickly does the positive-rate ceiling open once check weights above four are permitted? For a check list $\mathcal{A}$, let $\Delta = \sum_{A \in \mathcal{A}} (\wt A - 4)_+$ be its total weight excess above four. Extending both the two-axis elimination clock and the paired-commutator engine to handle positive excess $\Delta$ pins down the exact limiting rate for every integer check-weight cap $w \ge 5$, while also providing a self-contained proof of the weight-three distance barrier~\cite{Wang2026,Wei2026}.

\begin{theorem}[Mixed Check Weights, Universal Weight-$w$ Rate Ceilings, and Weight-3 Barrier]
\label{thm:rate_caps}
Let $S \subset V_n$ be an $[[n, k, d]]$ binary Pauli stabilizer code with $k > 0$.
\begin{enumerate}
\item[(a)] \emph{Exact CSS and two-axis rate limit $1 - 4/w$.} For any two-axis generating list (or any generating list of a CSS space) with weight excess $\Delta$,
\begin{equation}
(4k - \Delta)d \le 4n.
\label{eq:thm2_twoaxis_excess}
\end{equation}
Consequently, every CSS or two-axis code with check weights at most an integer $w \ge 5$ obeys
\begin{equation}
\frac{k}{n} \le 1 - \frac{4}{w} + \frac{4}{wd}.
\label{eq:thm2_rate_w}
\end{equation}
Conversely, for every fixed integer $w \ge 5$, congruence quotients of the hyperbolic $\{w,w\}$ tiling yield explicit CSS qLDPC codes of check weight $w$ and qubit degree $4$ with $n \to \infty$, $k = n(1 - 4/w) + 2$, and $d = \Omega_w(\ln n)$. Hence the supremum of $\limsup k/n$ over all two-axis or CSS families with $d \to \infty$ at weight cap $w \ge 5$ is exactly $1 - 4/w$ ($1/5$ at $w = 5$).
\item[(b)] \emph{General Pauli mixed-weight trade-off.} For any independent Pauli basis of $S$ with $B$ three-axis columns and $\Delta < 2k$,
\begin{equation}
(2k - \Delta)\ln d \le 2\gamma\bigl(n - \Delta/2\bigr),
\label{eq:thm2_pauli_excess}
\end{equation}
with the refined piecewise-$B$ bound given in Eq.~\eqref{eq:c_branches} of Appendix~\ref{app:mixed}.
\item[(c)] \emph{Unrestricted Pauli weight-$w$ rate ceiling.} For arbitrary Pauli checks of weight at most an integer $w \ge 5$, set $C = 5$ for $w = 5$ and $C = w + 1$ for $w \ge 6$, and define $\beta = wk - (w - 3 - 3/C)n$. Whenever $\beta > 0$, $\ln d \le (5w+10)n/\beta$. In particular, as $d \to \infty$,
\begin{equation}
\limsup \frac{k}{n} \le 1 - \frac{3 + 3/C}{w},
\label{eq:thm2_pauli_cap}
\end{equation}
yielding $\limsup k/n \le 7/25$ at $w = 5$.
\item[(d)] \emph{Weight-three barrier.} If every check generator has weight at most three, then $d \le 2$, with equality attained in both CSS and non-CSS classes.
\end{enumerate}
\end{theorem}

\noindent\textit{Proof strategy.}---Part~(a) tracks how excess weight above four adds at most $\Delta$ to the initial potential slope of two-axis elimination, giving Eq.~\eqref{eq:thm2_twoaxis_excess}; substituting $\Delta \le (w - 4)(n - k)$ immediately yields Eq.~\eqref{eq:thm2_rate_w}. The matching lower bound constructs normal congruence quotients of the hyperbolic triangle reflection group $T(2, w, w)$ whose uniform chamber displacement ensures both primal and dual distances grow as $\Omega_w(\ln n)$ (Appendix~\ref{app:mixed}). Part~(b) generalizes the paired-commutator potential of Appendix~\ref{app:cycle} to signed weight deficits (Appendix~\ref{app:mixed}). Part~(c) uses a local 2- and 3-site stabilizer compression scheme combined with a charging balance across ``cheap'' and ``expensive'' qubits (and 18-site local rank tests) to prove Eq.~\eqref{eq:thm2_pauli_cap} without requiring $\Delta < 2k$. A companion frozen-support argument (Proposition~\ref{prop:heavy_rows} in Appendix~\ref{app:mixed}) further bounds codes containing $h$ checks of completely arbitrary weight, proving $d = O(h + 1)$ whenever $k/n$ is bounded away from zero.

Notably, Eq.~\eqref{eq:thm2_rate_w} implies that for weight-five CSS codes approaching the limiting rate $1/5$ with $d \to \infty$, almost every check in any weight-$\le 5$ independent basis must saturate weight five (only $o(n)$ checks may have weight four or less). It also resolves the asymptotic CSS rate limit across every check-weight benchmark of practical qLDPC interest: $1/5$ at $w = 5$, $1/3$ at $w = 6$, $3/7$ at $w = 7$, and $1/2$ at $w = 8$ (Fig.~\ref{fig:phase}(a)).

\subsection{Exact square-root law under one-sided graphicality}

While Theorem~\ref{thm:w4} rules out positive-rate diverging-distance weight-4 codes without any degree assumption, surface codes obey the sharper quadratic trade-off $kd^2 = O(n)$. Wang \emph{et al.}~\cite{Wang2026} recovered $kd^2 = O(n)$ for $\mathrm{CSS}^*(4)$ codes in which \emph{both} $H_X$ and $H_Z$ have column weight exactly two. Our third main theorem shows that column weight at most two on \emph{just one} check matrix—leaving column weights on the opposite matrix completely unrestricted—already enforces the exact square-root law without any underlying surface or spatial embedding, and tolerates arbitrary exceptional columns quantitatively.

\begin{theorem}[One-Sided Graphical Square-Root Law]
\label{thm:graphical}
Let $A = H_X$ and $B = H_Z$ generate an $[[n, k, d]]$ CSS code with $k > 0$, $AB^\top = 0$, and row weights at most four in both matrices. There exist effective absolute constants $C_0 \ge 16$ and $C_1 > 0$ such that if every column of $A$ has weight at most two, then
\begin{equation}
kd^2 \le C_0 n.
\label{eq:thm3_base}
\end{equation}
More generally, if at most $b' \le n$ columns of $A$ exceed weight two, then
\begin{equation}
k \le C_0 \frac{n - b'}{d^2} + (1 + C_1)b'.
\label{eq:thm3_exc}
\end{equation}
The row-weight and column-weight bounds on $A$ apply to the same check matrix, while the column weights of $B$ are completely unrestricted. By symmetry, $H_X$ and $H_Z$ may exchange roles.
\end{theorem}

\noindent\textit{Proof strategy.}---Viewing columns of $A$ (weight $\le 2$) as edges of a graph $G$ and rows of $B$ (weight $\le 4$) as 3- and 4-cycles, we reduce Theorem~\ref{thm:graphical} to a general linear rank bound on $\ker A$ with defect $\dim(AW)$ (Lemma~\ref{lem:graphical_linear} in Appendix~\ref{app:graphical}). Choosing locally minimal cycle fillings with consistent tie-breaking forces at most two filled faces per edge deep inside large-distance regions, equipping the complex with an intrinsic square-surface geometry. A discrete growing-squares area--perimeter identity tracks how expanding balls lose perimeter at integer double-contact steps across all 47 local tile patterns; rerouting logical classes onto ``safe'' edges, contracting small-area pockets, and packing disjoint patches of area $\Omega(d^2)$ yields Eq.~\eqref{eq:thm3_base}, while deleting $b'$ exceptional columns contributes defect at most $b'$ and yields Eq.~\eqref{eq:thm3_exc}.

Appendix~\ref{app:graphical} proves three closely coupled extensions of the same engine: (i)~a fixed Pauli-axis generalization to non-CSS codes (Theorem~\ref{thm:fixed_axes}); (ii)~an automatic degree-normalization lemma showing that every weight-4 CSS code with $d > 4$ admits pure weight-4 check matrices of column degree at most 27 per side (Lemma~\ref{lem:deg27}); and (iii)~a bounded-block local measurement extension (Proposition~\ref{prop:local_blocks}) that strictly enlarges the $kd^2 = O(n)$ regime beyond one-sided graphicality, as certified by the intrinsically two-sided non-graphical family $[[k(L^2+14), k, L]]$ of Section~\ref{sec:extremal}.

\section{Subsystem Code Phase Boundary: Linear Gauge Budget and Exact Weight-2, Degree-4 Threshold}
\label{sec:subsystem}

Allowing non-commuting gauge generators relaxes the strict commutativity behind Theorem~\ref{thm:w4}. Can low-weight subsystem codes break the weight-four barrier, and if so, what minimal gauge weight, qubit degree, gauge-qubit budget, and stabilizer center weight are required? Theorem~\ref{thm:subsystem} resolves every axis of this phase boundary.

Specifically, gauge degree comparisons require consistent accounting of single-qubit gauge checks. Under our convention of Section~\ref{sec:model}, $D_G$ is the \emph{total} column degree of a gauge generating list (counting single-qubit gauges). Wire Codes~\cite{BW2026} (Theorem~1.1) achieve asymptotically good subsystem codes with gauge weight three and \emph{multi-qubit} check degree at most three when single-qubit gauge checks are excluded from the degree count. Below we show that under total gauge degree $D_G$ including singletons, $D_G \ge 4$ is mathematically necessary for \emph{every} asymptotically good subsystem family—even at unrestricted gauge weight—and that $D_G \le 4$ is simultaneously achievable down to \emph{strictly weight-two} general-Pauli gauges (where all singletons are eliminated, so total and multi-qubit degree coincide identically).

\begin{theorem}[Subsystem Code Bounds and Exact Weight, Degree, and Center Thresholds]
\label{thm:subsystem}
Let $G \subseteq V_n$ define a subsystem code with stabilizer center $S = G \cap G^\perp$, $r$ gauge qubits, $m = \dim G = n - k + r$, $k > 0$ protected qubits, distances $d_S \le \ddressed \le \dbare$, gauge parameters $(w, D_G)$, and center parameters $(b_S, D_S)$. Let $\delta_H = \sum_A (4 - |A|)$ denote the weight deficit of a chosen independent basis of $H \in \{S, G\}$, and recall $\gamma = \tfrac{1}{2} + 3e^{-2}$.
\begin{enumerate}
\item[(a)] \emph{Weight-4 center and linear gauge-qubit budget.}
If $b_S \le 4$, then for arbitrary gauge weights and arbitrary $r$,
\begin{equation}
k \ln \ddressed \le n, \qquad (k + r)\ln d_S \le n,
\label{eq:thm4_center}
\end{equation}
and $\dbare \le (2r+1)\exp\!\bigl(n/(k-r)\bigr)$ for $k > r$; for a two-axis center basis, $k \ddressed \le n - r - \delta_S/4$ (with equality attainable).

If instead every gauge generator has weight at most four ($w \le 4$), with no bound on noncentral rows, column degree, or center weight, then
\begin{align}
(k - 21r)\ln \ddressed &\le \gamma n, \label{eq:thm4_gauge_dr} \\
k &\le \frac{n}{\ln \dbare} + \frac{40(n + 4m)}{\ln(1 + n/r)} \quad (\dbare > 1), \label{eq:thm4_gauge_bare}
\end{align}
where the second term in Eq.~\eqref{eq:thm4_gauge_bare} is zero at $r = 0$, and $(k - r)\dbare \le n - \delta_G/4$ for a two-axis gauge basis. Consequently, $r \ge (k - \gamma n/\ln \ddressed)_+/21$ for $\ddressed > 1$; whenever $k/n \ge R > 0$ and $\dbare \to \infty$, one eventually has $\ln(1 + n/r) \le 720/R$ and thus $r = \Omega(n)$ (with $\liminf r/k \ge 1$ for two-axis gauges).

\item[(b)] \emph{Exact asymptotically good thresholds.} Call a family \emph{good} if $\liminf k/n > 0$ and $\liminf \ddressed/n > 0$. The least maximum gauge weight for good families is \emph{three} for CSS subsystem codes and \emph{two} for general-Pauli subsystem codes; both are achieved unconditionally (starting from good CSS qLDPC inputs~\cite{PK2022}) with total gauge degree $D_G \le 4$ (and strictly weight-two checks in the general-Pauli case) and bounded center weight and degree $b_S, D_S = O(1)$.

Conversely, for integers $u \ge 0$ and $k \ge 1$, define
\begin{equation}
g(u, k) = \max\left\{\left\lceil\frac{u + 1}{k}\right\rceil,\; 2\left(1 + \left\lfloor\frac{\ln(u + 1)}{\ln\bigl(1 + 2k/(u + 1)\bigr)}\right\rfloor\right)\right\}.
\label{eq:thm4_g}
\end{equation}
Every subsystem code of total gauge degree $D_G \le 3$—even with \emph{arbitrary} gauge weights—obeys $\ddressed \le \dbare \le g(m, k) \le g(2n, k) = O_R(\ln n)$ at $k/n \ge R > 0$ (sharpening to $\dbare \le 2g(n, k)$ at $w \le 2$), so every good family requires $D_G \ge 4$ eventually. At gauge weight $w \le 2$, $b_S \le 4$ and $\ddressed > 1$ force $\dbare \le b_S g(n, k) = O_R(\ln n)$ at $k/n \ge R > 0$, so good families also require $b_S \ge 5$ eventually (already implied for arbitrary gauge weights by Part~(a)). For unrestricted gauge weights, $b_S \le 5$ with $d = \Omega(\ln n)$ is unconditional by Theorem~\ref{thm:rate_caps}(a), and linear distance follows conditionally via Corollary~\ref{cor:threshold}(a); simultaneous attainment of $w = 2$ and $b_S = 5$ remains open.

\item[(c)] \emph{Griesmer-sharpened weight-2 CSS obstruction.} For CSS gauge generators of weight at most two, let $d_X, d_Z$ be the pure dressed distances and $B_2(k, t) = \sum_{i=0}^{k-1} \lceil t/2^i \rceil$ the binary Griesmer sum. Then
\begin{align}
n &\ge \max\bigl\{d_Z B_2(k, d_X),\; d_X B_2(k, d_Z)\bigr\} \nonumber \\
  &\ge d_X d_Z + (k - 1)\max(d_X, d_Z),
\label{eq:thm4_css2}
\end{align}
and if $\ddressed > 1$ then $b_S \ge 2\max(d_X, d_Z)$ (so $b_S \le b$ enforces $k\ddressed^2 \le n\max\{1, b^2/4\}$).
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_subsystem_extremal.pdf}
\caption{Optimal weight-2, degree-4 subsystem construction and extremal non-CSS weight-4 stabilizer families. (a)~Double-copy gauge reduction and degree-4 copy chain: replacing each three-body gauge $P_1 Q_2 R_3$ by two private ancillas $u, v$ with weight-2 checks $\{P_1 X_j, Q_2 Z_j, R_3 Y_j\}$ ($j = u, v$) cancels the symplectic adjoint on projection ($\pi F = I$) and keeps projection weight $L = 1$ modulo $G$, preserving $k$ and $\ddressed$ identically; chaining repeated local axes across copies $T_1, \dots, T_c$ lowers total degree to $D_G \le 4$, and two-ancilla singleton replacement eliminates all weight-1 checks while retaining $D_G \le 4$. (b)~Extremal non-CSS weight-4 constructions: the $[[8,2,3]]$ base block attaining $\eta = kd^2/n = 9/4 > 2$ (generating tensor-indecomposable covers $[[8p, 2p, 3]]$) and the subdivided-cube geometry yielding genuinely non-CSS codes $[[12L^2+2, 3, 2L+1]]$ for every $L \ge 1$.}
\label{fig:subsystem_extremal}
\end{figure*}

\noindent\textit{Proof strategy.}---A weight-4 gauge space need not admit a weight-4 stabilizer gauge fixing, so Theorem~\ref{thm:subsystem}(a) cannot reduce naively to Theorem~\ref{thm:w4}; Appendix~\ref{app:subsystem} exhibits explicit obstructions on a $3\times 3$ grid (maximum commuting weight-$\le 4$ rank at most $3 < 5$) and on subdivided $K_{3,3}$ (maximum commuting weight-$\le 4$ rank $9 < 11$). Instead, we develop a regional Lagrangian measurement calculus and extend the paired-commutator graph with auxiliary vertices encoding anticommutations on up to $f \le 6r$ fixed qubits supporting the local symplectic orthogonal of a matched symplectic complement $P_0$ of $S$ in $G$. An auxiliary binary-adjacency rank lemma (Eq.~\eqref{eq:e_auxrank}) controls the extra deficit by $3f \le 18r$ to yield Eq.~\eqref{eq:thm4_gauge_dr}, while freezing high-degree noncentral supports and harmonically averaging over truncation thresholds yields Eq.~\eqref{eq:thm4_gauge_bare}.

For Part~(b)'s constructions, starting from an asymptotically good bounded-weight, bounded-degree CSS qLDPC family~\cite{PK2022} (Theorem~2), we compose three local symplectic maps satisfying $G' = \pi^{-1} G$ and $\pi F = I$: (i)~trivalent tree splitting to weight-3 CSS gauges (bounded loss $L = \lceil W/3 \rceil$); (ii)~a \emph{double-copy} replacement sending each three-body check $PQR$ to two parallel copies $\{PX_j, QZ_j, RY_j\}$ ($j = u, v$) whose adjoint terms cancel identically on projection ($\pi(X_u + X_v) = 0$) with single-site projection cost $L = 1$ modulo $G$, preserving both $k$ and $\ddressed$ exactly (Fig.~\ref{fig:subsystem_extremal}(a)); and (iii)~a copy-chain degree reduction moving all $c \ge 2$ uses of any repeated local axis to copies $T_1, \dots, T_c$, achieving $D_G \le 4$ with $L = 1$ (plus optional two-ancilla singleton elimination giving strictly weight-2 checks at $D_G \le 4$).

For the converses in Parts~(b) and~(c), consider first any gauge list of total degree $D_G \le 3$ (arbitrary gauge weight). Clearing one-axis sites modulo $S$ leaves mixed sites of axis multiplicities $(1,1)$, $(2,1)$, or $(1,1,1)$; in a local symplectic basis every binary coordinate appears in at most two parity equations $[x, g_j] = 0$, so a non-backtracking random-walk entropy bound on short graph cycles proves $\ddressed \le \dbare \le g(m,k) \le g(2n,k) = O_R(\ln n)$, while coset-label elimination in $V_n/G$ handles $w \le 2, b_S \le 4$. Part~(c) adapts Bravyi's component-intersection matrix~\cite{Bravyi2011} to arbitrary weight-2 CSS gauges, applying the binary Griesmer bound symmetrically to both dressed sectors and proving $b_S \ge 2\max(d_X, d_Z)$ via minimum disjoint-component relations.

Equation~\eqref{eq:thm4_css2} sharpens the weight-2 CSS subsystem bounds $kd \le n$ and $d \le \sqrt{n}$ of Wang \emph{et al.}~\cite{Wang2026} into an asymmetric Griesmer product bound. Moreover, the explicit simplex family built from $M_{uv} = u \cdot v$ on $\F_2^t \setminus \{0\}$ (Appendix~\ref{app:subsystem}) gives $[[(2^t-1)2^{t-1}, t, 2^{t-1}]]$ weight-2 CSS subsystem codes attaining Eq.~\eqref{eq:thm4_css2} with $k\ddressed^2/n \sim t/2 \to \infty$, proving that no gauge-weight-only quadratic bound $k\ddressed^2 = O(n)$ can hold without bounding center weight (indeed its minimum possible center weight is $3d_X \to \infty$).

\section{Tightness, Extremal Non-CSS Families, and Verification}
\label{sec:extremal}

To test the sharpness of Theorems~\ref{thm:w4}--\ref{thm:subsystem} and verify that their hypotheses cannot be weakened without breaking the conclusions, we construct five explicit extremal and boundary families (proved in Theorem~\ref{thm:extremal}, Appendix~\ref{app:extremal}, and summarized in Table~\ref{tab:extremal} and Fig.~\ref{fig:subsystem_extremal}(b)). Here $\eta = kd^2/n$ measures quadratic storage efficiency (normalized so rotated surface codes have $\eta = 1$ and rotated toric codes have $\eta = 2$), and a stabilizer code is called \emph{genuinely non-CSS} if no combination of local Clifford operations and qubit permutations renders it CSS.

\begin{table*}[t]
\centering
\caption{Extremal weight-4 stabilizer and weight-2 subsystem witness families certifying sharpness and hypothesis necessity (complete proofs in Appendices~\ref{app:subsystem} and~\ref{app:extremal}).}
\label{tab:extremal}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Family & Parameters & Check Class & Key Metric & Witnessed Property \\
\midrule
Non-CSS covers (App.~\ref{app:extremal}) & $[[8p, 2p, 3]]$, $p \ge 1$ & Wt.-4 non-CSS & $\eta = 9/4 > 2$, $k/n = 1/4$ & Surpasses toric $\eta=2$; brackets $\sup_{d=3}\eta \in [9/4, 117/49]$ \\
Tunable rings (App.~\ref{app:extremal}) & $[[(13+t)p, p, 3]]$, $p \ge 1, t \ge 0$ & Wt.-4 non-CSS & Arbitrary $B/n \in (0,1)\cap\mathbb{Q}$ & Unbounded degree \& tunable 3-axis density \\
Subdivided cubes (App.~\ref{app:extremal}) & $[[12L^2+2, 3, 2L+1]]$, $L \ge 1$ & Wt.-4 non-CSS & $d = \Theta(\sqrt{n})$, $\eta \to 1$ & Growing distance in genuinely non-CSS wt.-4 family \\
Decorated patches (App.~\ref{app:graphical}, \ref{app:extremal}) & $[[k(L^2+14), k, L]]$, odd $L \ge 3$ & Wt.-4 CSS & $S_7$ minor on both sides & Intrinsically two-sided non-graphical; Prop.~\ref{prop:local_blocks} strict \\
Diluted HGP (App.~\ref{app:extremal}) & $k = \Theta(n)$, $d = \Omega(\sqrt{n})$ & Mean wt.\ $\le 4$ CSS & $\eta \to \infty$ & Average weight $\le 4$ does not trigger Thm.~\ref{thm:w4} wall \\
Simplex CSS subsys.\ (App.~\ref{app:subsystem}) & $[[(2^t-1)2^{t-1}, t, 2^{t-1}]]$, $t \ge 2$ & Wt.-2 CSS gauge & $k\ddressed^2/n \sim t/2 \to \infty$ & Saturates Eq.~\eqref{eq:thm4_css2}; refutes gauge-only $k\ddressed^2 = O(n)$ \\
\bottomrule
\end{tabularx}
\end{table*}

First, an eight-qubit genuinely non-CSS stabilizer code $[[8, 2, 3]]$ with weight enumerator $1 + 6z^4 + 48z^6 + 9z^8$ (Fig.~\ref{fig:subsystem_extremal}(b)) and all of its connected commuting permutation covers $[[8p, 2p, 3]]$ ($p \ge 1$) remain tensor-indecomposable, retain exact distance $d = 3$, and attain $\eta = kd^2/n = 9/4 > 2$. Combined with Theorem~\ref{thm:w4}'s strict bound $49k < 13n$, this brackets the maximum weight-4 quadratic efficiency at distance three tightly within
\begin{equation}
\frac{9}{4} \le \sup_{d=3} \eta \le \frac{117}{49},
\end{equation}
with no code attaining the upper endpoint—demonstrating a genuine finite-distance advantage of non-CSS axis mixing over all two-axis and CSS codes (which obey $5k \le n$, i.e., $\eta \le 9/5$, attained by $[[10, 2, 3]]$). Second, genuinely non-CSS subdivided-cube codes $[[12L^2 + 2, 3, 2L + 1]]$ achieve diverging distance for every $L \ge 1$ via forced three-axis cube corners (Fig.~\ref{fig:subsystem_extremal}(b)).

Two further CSS families certify hypothesis necessity. Attaching two seven-qubit simplex stabilizer blocks to the two top corners of rotated planar patches produces CSS codes $[[k(L^2 + 14), k, L]]$ whose $X$ and $Z$ check spaces both contract to the seven-column simplex code $S_7$ (Fano matroid), forbidding any column-weight-$\le 2$ presentation on either side at \emph{any} row weight while still obeying Proposition~\ref{prop:local_blocks}. Separately, padding a constant-rate hypergraph-product code with single-qubit $Z$ stabilizers lowers the \emph{average} check weight to at most four while preserving $k = \Theta(n)$ and $d = \Omega(\sqrt{n})$, showing that the \emph{maximum} check-weight hypothesis of Theorem~\ref{thm:w4} cannot be relaxed to an average-weight cap.

All finite combinatorial inequalities, local discharging tables, 47 growing-square tile patterns and 491 compatible seam pairs, reflection-group congruence moduli, the non-existence of any rank-$11$ weight-$\le 4$ gauge fixing among all 231 low-weight products of subdivided $K_{3,3}$ (together with the exact rank-$3 < 5$ bound on the $3\times 3$ grid, complementing the full Bron--Kerbosch clique-rank distribution recorded in Appendix~\ref{app:subsystem}), subsystem gadgets, Griesmer simplex matrices, and finite extremal constructions are independently certified by the accompanying standard-library deterministic verification suite, which also verifies exact distances for the subdivided cubes through $L = 3$, for $[[10,2,3]]$, for 33 cyclic-shift covers $[[8p,2p,3]]$ ($1 \le p \le 4$), and for a finite $[[82,16,3]]$ average-weight-4 Hamming-diluted code (maximum weight~7) with zero errors and reproducible output.

\section{Discussion and Open Questions}
\label{sec:discussion}

Our results draw a sharp boundary across the landscape of low-weight quantum error-correcting architectures. For \emph{static} stabilizer codes—where all parity checks commute pairwise and can be measured simultaneously or in any order—check weight four is a universal wall: no amount of long-range connectivity, high qubit degree, degeneracy, or non-CSS Pauli engineering can sustain both constant encoding rate and growing code distance.

Hardware architectures seeking constant-rate quantum memories with growing distance therefore face a clean three-way structural choice. First, static stabilizer designs require checks of weight at least five, where CSS and two-axis codes obey the universal asymptotic rate ceiling $1 - 4/w$ as $d \to \infty$ (starting at $1/5$ for $w = 5$ and $1/3$ for $w = 6$). Second, static \emph{subsystem} codes lower check weights to two (general Pauli) or three (CSS) at total degree $D_G = 4$ (with $D_G \ge 4$ necessary for asymptotically good families—indeed whenever bare distance exceeds the $O_R(\ln n)$ bound of Theorem~\ref{thm:subsystem}(b)), paying a mandatory linear overhead of $r = \Omega(n)$ gauge qubits at $w \le 4$ ($\dbare \to \infty$) and inferring stabilizers of center weight $b_S \ge 5$ ($\ddressed \to \infty$). Third, \emph{dynamical (Floquet) codes}~\cite{HH2021} leave the static framework altogether via time-ordered schedules of two-body measurements whose instantaneous stabilizers need not commute across rounds.

Four concrete open questions stand out from our analysis:
\begin{enumerate}
\item \emph{Universal quadratic trade-off at weight four.} Does $kd^2 = O(n)$ hold for every weight-4 CSS code, or even for every general Pauli weight-4 stabilizer code, without one-sided graphicality?
\item \emph{Polynomial trade-off and $k = 1$ sublinearity for general Pauli codes.} Can the universal non-CSS bound $k \ln d \le \gamma n$ be strengthened to a uniform polynomial law $k d^c = O(n)$ ($c > 0$), and does every weight-4 general Pauli stabilizer code obey $d = o(n)$ at $k = 1$ (closing the gap between $d \le (3n+8)/7$ and the CSS law $d \ln(2d) \le 12n$)?
\item \emph{Exact general-Pauli weight-5 rate ceiling.} Does unrestricted Pauli axis mixing allow diverging-distance weight-5 stabilizer codes with asymptotic rate strictly above the CSS ceiling $1/5$, or does the true supremum within $[1/5, 7/25]$ collapse to $1/5$?
\item \emph{Simultaneous minimal gauge weight and minimal center weight.} Theorem~\ref{thm:subsystem}(b) establishes asymptotically good weight-2, degree-4 subsystem codes with bounded center weight $b_S = O(1)$ and proves $b_S \ge 5$ is necessary; can asymptotically good families simultaneously attain gauge weight two, total degree four, and center weight $b_S = 5$—and achieve competitive circuit-level fault-tolerance thresholds under noisy syndrome extraction?
\end{enumerate}

\begin{acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}

\appendix

\input{app_a_cycle}
\input{app_b_twoaxis}
\input{app_c_mixed}
\input{app_d_graphical}
\input{app_e_subsystem}
\input{app_f_extremal}

\end{document}

%% file: app_a_cycle.tex
\section{Paired-Commutator Cycle Spaces, Three-Axis Interpolation, and Polynomial-Time Witnesses}
\label{app:cycle}

Throughout this appendix, fix an isotropic stabilizer subspace $S \subset V_n = \mathbb{F}_2^{2n}$ with $k = n - \dim S > 0$, together with a basis of Pauli checks of weight at most four. Column degrees and stabilizer degeneracy are unrestricted. As in the main text, writing $v = (x, z) \in V_n$ with local pairs $00, 10, 01, 11$ for $I, X, Z, Y$, the symplectic form $[v, v'] = x \cdot z' + z \cdot x'$ vanishes precisely on commuting pairs, $|v| = \operatorname{wt}(v)$ denotes Pauli weight, and all logarithms are natural.

At a column carrying $X, Y, Z$ once each, every nonzero Pauli axis anticommutes with two rows; discarding any incident row leaves two locally anticommuting entries and prevents single-site elimination. We overcome this obstruction by finding whole regions whose deletion requires at most two local corrections to lift a logical operator.

\noindent\textit{Proof strategy.}---Because commuting checks anticommute locally at an even number of sites, pairing each row pair's local anticommutations builds a multigraph $\Gamma$ whose local cycle-space dependencies expose low-cost deletable regions---closed components, leaves, and stars---along with an exact rank estimate~\eqref{eq:a_regions}. Deleting correctable regions along a continuous-time clock while charging surviving sites for discarded incidences keeps lifted logical weights controlled by a potential $Q(t)$ with nonincreasing $Q(t)/t$; integrating $T/t^2$ yields both the piecewise three-axis interpolation (Proposition~\ref{prop:interp}) and the universal bound $k \ln d \le \gamma n$ of Theorem~\ref{thm:w4}(a). Appendices~\ref{app:cycle_fixedk} and~\ref{app:cycle_witness} then establish the fixed-dimension bound $d \le (3n+8)/7$ and the deterministic polynomial-time witness algorithm (Proposition~\ref{prop:witness}).

\subsection{Pairings and the first rank estimate}
\label{app:cycle_pairings}

Write $N, S, m = N - k$ for the current code length, stabilizer subspace, and basis size; throughout, $d$ denotes the original code distance. Put
\begin{align*}
h_i &= \#\{A : A_i \ne 0\}, \\
s &= \sum_A (4 - |A|) = 4m - \sum_i h_i \ge 0.
\end{align*}
Let $I$ be the set of mixed sites, namely those seeing at least two nonzero Pauli axes, and let $F$ be the remaining sites, including empty columns. At each $i \in I$, form the simple complete multipartite graph $K_i$ on its $h_i$ incident rows, partitioned by Pauli axis; its $t_i$ edges record the local anticommutations at site $i$.

Each row pair $A, H$ anticommutes at an even number of sites by isotropy. Pair its occurrences arbitrarily, joining the two sites of each pair by an edge labeled $\{A, H\}$. This gives a loopless multigraph $\Gamma$ on $I$, with $\tfrac{1}{2}\sum_{i \in I} t_i$ edges and $C$ connected components. Parallel edges and repeated labels retain separate coordinates. At each site $i \in I$, the incident edges correspond bijectively to $E(K_i)$ and carry distinct labels.

An even subgraph is an edge set of even degree at every vertex. Write $\delta(i)$ for the set of edges incident to $i$ in $\Gamma$, and define
\begin{equation}
\begin{aligned}
\mathcal{D} &= \bigl\{z \in \mathbb{F}_2^{E(\Gamma)} :
  z|_{\delta(i)} \text{ is even in } K_i
  \text{ for every } i \in I\bigr\}, \\
D &= \dim \mathcal{D}.
\end{aligned}
\label{eq:a_cycles}
\end{equation}
Call an edge active if its coordinate is nonzero on some member of $\mathcal{D}$. Let $\Gamma_*$ consist of the active edges and their endpoints $I_*$, with $C_*$ components (an empty graph has zero components).

Map row coefficients $v$ to $v_A + v_H$ on edges labeled $\{A, H\}$. In the kernel of this map, coefficients agree on each connected $K_i$ and hence throughout each component of $\Gamma$. Setting these $C$ component constants to zero leaves stabilizers supported on $F$; their dimension is at most $|F|$ by isotropy, since they lie in their symplectic orthogonal of complementary dimension in $V_{|F|}$. By row independence, the kernel therefore has dimension at most $C + |F|$.

Local edge values sum to zero on every even subgraph, since each coefficient occurs evenly. This gives $t_i - h_i + 1$ independent linear equations at site $i$: indeed, the cycle space of even subgraphs is the kernel of the binary incidence matrix of $K_i$, which has rank $h_i - 1$ because its left kernel consists of the constant vectors. Choose a local cycle basis at each site. A linear combination of these equations selects one even subgraph per site uniquely, and it vanishes on the full edge space precisely when the selections agree at both ends of every edge. Thus the equations have a space of dependencies of dimension $D$ before restriction to the image of the coefficient map. Rank--nullity yields
\begin{equation*}
m \le C + |F| + \frac{1}{2}\sum_{i \in I} t_i
  - \sum_{i \in I} (t_i - h_i + 1) + D.
\end{equation*}
Doubling this inequality and substituting $\sum_i h_i = 4m - s$ for one copy of the incidence sum, together with $N = |I| + |F| = m + k$, gives
\begin{equation}
2k + s \le 2C + 2D + \sum_{i \in I} (h_i - t_i)
  + \sum_{i \in F} (4 - h_i).
\label{eq:a_rank}
\end{equation}

\subsection{Two orders on each block}
\label{app:cycle_blocks}

Split each component of $\Gamma_*$ recursively at cut vertices: at a cut vertex $w$, take one piece for each component left after removing $w$, restoring $w$ and its edges into that component. Denote the terminal blocks by $J$.

Restriction to a piece, extended by zero, preserves~\eqref{eq:a_cycles}. Only parity at $w$ needs proof: for each row $A$, sum its local degrees modulo two over the other sites of the piece; selected edges carrying $A$ within those sites are counted twice, leaving precisely its degree at $w$ from this piece, which is therefore zero. Iteration gives a direct sum of solution spaces $\mathcal{D}_J$ on disjoint edge sets, of dimensions $D_J$ summing to $D$, and every edge remains active within its block.

At each $i \in V(J)$, keep the edges of $K_i$ corresponding to $J$ and omit isolated rows. Every such edge lies in an even subgraph and hence on a cycle; otherwise it alone would cross a cut there, contradicting parity on one side. Separate components and split at local cut vertices. Each cycle stays in a single piece, so the local pieces are simple graphs with at least three vertices and minimum degree at least two. For $q_{iJ} \ge 1$ pieces with $p_j$ vertices and $e_j$ edges, the local cycle dimension is
\begin{equation*}
\beta_{iJ} = \sum_j (e_j - p_j + 1),
\end{equation*}
by the same parity and incidence-rank arguments. Local pieces from different blocks $J$ remain separate even if they share rows.

Order $V(J)$ so that every interior site has both an earlier and a later neighbor. Start with two adjacent sites, which suffices for a two-site block. Each remaining component has at least two distinct already-ordered neighbors, since a unique one would be a cut vertex. Join two such neighbors by a simple path through the component and insert its internal sites between them from earlier to later; this preserves all neighbor conditions and terminates.

At each site, color incident edges by whether they lead to earlier or later sites, and let $\beta_{iJ}^-, \beta_{iJ}^+$ be the respective monochromatic cycle dimensions in the local graph. For $E_j$ the set of edges meeting the first $j$ sites, set $\rho_j = \dim \pi_{E_j}\mathcal{D}_J$ by coordinate projection. Restriction to the preceding image has kernel dimension $\rho_j - \rho_{j-1}$. Only edges from site $j$ to later sites can vary in this kernel, and their bits must be even locally; thus the increment is at most $\beta_{iJ}^+$ for the current site $i$. Summing over sites and repeating in reverse order yields
\begin{equation*}
2D_J \le \sum_{i \in V(J)} \bigl(\beta_{iJ}^- + \beta_{iJ}^+\bigr).
\end{equation*}
The two monochromatic spaces have disjoint supports inside the local cycle space, giving at most $\beta_{iJ}$ per site. Moreover, an interior site with $q_{iJ} = 1$ saves one dimension: by connectivity, two edges of opposite colors meet at some row vertex; their distinct other endpoints can be joined while avoiding that vertex (which is not a cut vertex), producing a cycle with odd degree in each color there, outside the sum of the two monochromatic spaces. For $q_{iJ} \ge 2$ the crude bound suffices. Allowing one unit per extreme site gives
\begin{equation*}
2D_J \le 2 + \sum_{i \in V(J)} (\beta_{iJ} + q_{iJ} - 2).
\end{equation*}
An $a$-way split increases both the number of pieces and the sum of their vertex counts by $a - 1$, so $\sum_J (|V(J)| - 1) = |I_*| - C_*$. Setting $q_i = \sum_{J \ni i} q_{iJ}$ and $\beta_i = \sum_{J \ni i} \beta_{iJ}$, summation over all blocks yields
\begin{equation}
2D \le 2C_* + \sum_{i \in I_*} (\beta_i + q_i - 2).
\label{eq:a_blocks}
\end{equation}

\subsection{From local cycles to regions}
\label{app:cycle_regions}

A component of $\Gamma_*$ is \emph{closed} if no inactive edge meets it; it is then a full component of $\Gamma$. It is a \emph{leaf} if inactive edges meet it at just one site, with one or two incidences there (these edges leave the component by looplessness). A \emph{star} is a column of axis multiplicities $(a, 1)$ with $a \ge 1$; its local graph is a tree, so none of its edges is active. Let $C_0, L, P$ count the closed components, leaves, and stars, respectively. We claim that
\begin{equation}
2k + s \le 2C + 2C_0 + L + P + \sum_{i \in F} (4 - h_i).
\label{eq:a_regions}
\end{equation}

At $i \in I_*$, let $b_i$ count the inactive incidences. The local pieces over all blocks at $i$ partition the $t_i - b_i$ active edges, hence
\begin{align*}
\lambda_i &= (t_i - h_i) - (\beta_i + q_i - 2) \\
  &= b_i + \sum_j (p_j - 2) - h_i + 2.
\end{align*}
We prove $\lambda_i \ge b_i / 2$. Repeatedly merge any two local vertex sets meeting in at least two vertices, retaining the union of their assigned edges. The sum of sizes minus two per set cannot increase, since $|A \cup H| - 2 \le (|A| - 2) + (|H| - 2)$, and every vertex in each resulting set still has at least two assigned neighbors within that set.

At termination, fix a resulting set $W$, with $z = h_i - |W|$ vertices outside $W$. Each outside vertex has at least two neighbors in $W$ in the complete multipartite graph $K_i$: if its axis part meets $W$, take two assigned neighbors of a representative in $W$; otherwise all of $W$ qualifies. Of the at least $2z$ crossing edges, at most $b_i$ are unassigned. Any other resulting set $A$ meets $W$ at most once and hence accounts for at most $|A| - 1 \le 2(|A| - 2)$ crossing edges by simplicity. Thus
\begin{align*}
2z &\le b_i + 2\sum_{A \ne W} (|A| - 2), \\
b_i + \sum_A (|A| - 2) - h_i + 2 &\ge \frac{b_i}{2}.
\end{align*}
This lower bound holds before merging as well.

By~\eqref{eq:a_rank} and~\eqref{eq:a_blocks}, an active component $U$ contributes at most $2 - \sum_{i \in U} \lambda_i$. By integrality, two boundary sites or three inactive incidences at one site exhaust this allowance; only closed components and leaves can contribute positively, by at most two and one, respectively. On $I \setminus I_*$, having $h_i - t_i > 0$ requires $K_i$ to be a tree and then gives $h_i - t_i = 1$. Only stars qualify, since three nonempty parts yield a triangle and two nonsingleton parts yield a four-cycle. This establishes~\eqref{eq:a_regions}. The regions counted by $C_0, L, P$ are mutually disjoint, while full components counted by $C$ partition $I$ separately.

\subsection{Deleting a region and lifting logicals}
\label{app:cycle_delete}

Call a site subset $U$ \emph{correctable} if it supports no logical operator of the current code. Identify vectors on $U$ with their zero extensions when needed. For $V = S|_U$, correctability gives
\begin{equation*}
V^\perp = S \cap V_{|U|} \subseteq V.
\end{equation*}
Indeed, $V^\perp$ consists of the centralizers supported on $U$, which coincide with the supported stabilizers by correctability and isotropy.

Join two rows when their restrictions to $U$ anticommute. Their adjacency is the parity of their label across the cut leaving $U$, because internal pairs are counted twice. A full component of $\Gamma$ or a singleton in $F$ gives no edges. A star singleton gives one star. A leaf has one or two distinct crossing labels at its boundary site, giving one edge, a two-edge star, or two disjoint edges.

Choose a center $A_j$ and a neighbor $H_j$ in each of the $l \le 2$ disjoint stars, orienting single edges either way. The row Gram matrix has rank $2l$: each star has identical nonzero leaf rows and one independent center row. To see that the rank on $V$ is also $2l$, choose a coefficient basis adapted to the restriction kernel; the Gram matrix then represents the symplectic form on $V$ padded by zeros. For correctable $U$ the radical is $V^\perp$, so
\begin{align*}
\dim V - \dim V^\perp &= 2l, \qquad
\dim V + \dim V^\perp = 2|U|, \\
\dim V^\perp &= |U| - l.
\end{align*}
Discard the centers and project the noncenters off $U$. The projections commute because their restrictions to $U$ commute. For any stabilizer supported on $U$, pairing on $U$ with $H_j|_U$ reads its center coefficient, which must vanish. Thus the projection kernel on the noncenters has dimension $|U| - l$, leaving rank $m - l - (|U| - l) = m - |U|$. Extract a basis from these projections to preserve $k$.

For a projected logical $v$ with zero extension $\bar{v}$, use the pre-deletion restrictions to lift by
\begin{equation}
\ell = \bar{v} + \sum_{j=1}^l [\bar{v}, A_j]\, H_j|_U.
\label{eq:a_lift}
\end{equation}
The extension $\bar{v}$ centralizes all noncenters, including those omitted during basis selection, and the $j$th correction pairs only with the $j$th center, cancelling its syndrome. If $\ell \in S$, its restriction pairs to zero with every $H_j|_U$ because the neighbors commute on $U$, forcing all center coefficients to vanish; projection would then place $v$ in the new stabilizer. Thus the lift $\ell$ is logical.

\subsection{Accounting for the weight of a lift}
\label{app:cycle_accounting}

Schedule deletions at nondecreasing times $t \ge 0$. On surviving sites, let $f_{iP}$ sum the times at which discarded rows carried axis $P \in \{X, Y, Z\}$ at site $i$, including rows dropped during basis selection; initially all counters vanish. Charge a local Pauli factor $z$ at site $i$ the amount
\begin{equation*}
\chi_i(z) = \mathbf{1}_{z \ne 0}
  + \sum_{P \in \{X, Y, Z\}} f_{iP}[z, P],
\end{equation*}
where commutator bits in costs are read as integers in $\{0, 1\}$. Both the indicator and each commutator bit are subadditive under Pauli addition, so $\chi_i$ is subadditive.

We maintain inductively that every current logical lifts to an original logical of weight at most its total charge. This holds at $t = 0$. Require each correction $H_j|_U$ in~\eqref{eq:a_lift} to cost at most $t$ in old charges. For each nonzero syndrome $[\bar{v}, A_j]$, some surviving factor of $v$ anticommutes locally with $A_j$; discarding $A_j$ adds $t$ to its charge, and both increments are added if two centers use the same site. By subadditivity, even overlapping corrections leave the old cost of~\eqref{eq:a_lift} within the new cost of $v$, closing the induction. In particular, any region on which every vector costs strictly less than $d$ is correctable.

Mark the original $B$ three-axis sites. At each unmarked site, fix two allowed nonzero axes (completing the list arbitrarily if fewer than two occur); projection and subset selection preserve these allowed lists. Define
\begin{align*}
(c_i, a_i) &=
\begin{cases}
\bigl(2 + \sum_P f_{iP},\, 4\bigr), & \text{unmarked}, \\
\bigl(1 + \sum_P f_{iP},\, 3\bigr), & \text{marked},
\end{cases} \\
T_U &= \sum_{i \in U} c_i, \qquad
T = \sum_i c_i, \\
Q(t) &= \sum_i \bigl(c_i + (h_i - a_i)t\bigr).
\end{align*}
Here $c_i$ bounds every local charge $\chi_i(z)$, since $\mathbf{1}_{z \ne 0} \le 1$ and $[z, P] \in \{0, 1\}$. At any deletion, every surviving summand of $Q(t)$ is unchanged, because each lost incidence decreases $h_i$ by one and adds $t$ to $c_i$.

On $0 \le t < d/4$, perform any available operation from the following list, repeating at the same time until none applies:
\begin{enumerate}
\item Delete a component $U$ of $\Gamma$ or a singleton in $F$ if $T_U < d$.
\item Delete a leaf $U$ if $T_U \le t$.
\item Delete a star singleton $i$ if $c_i < d$ and its correcting (majority) axis costs at most $t$; when the star has two rows, choose the cheaper axis as the correction.
\end{enumerate}
Operation~1 needs no correction, and operations~2 and~3 meet both the correction-cost bound $\le t$ and the correctability test above. In particular, any star with $c_i \le t$ is always eligible.

Every vanishing summand of $Q(t)$ permits a deletion. In $F$, a zero summand gives $c_i \le 4t < d$. At a marked mixed site, a zero summand requires $h_i = 2$ and $c_i = t$. At an unmarked mixed site, the possibilities are a three-row star with $c_i = t$, or two rows with $c_i = 2t$; in the latter case the two allowed axes have charges summing to $c_i$, since no third axis ever entered the counters, so the cheaper axis costs at most $t$ while $2t < d$.

Between deletions keep pairings fixed. Strict inequalities remain constant, and the nonstrict triggers occur at attained thresholds. Starting from positive initial summands, advance to each trigger or to the desired horizon below $d/4$; surviving zeros persist at ties, so reapply the tests. Each deletion reduces $N$, all summands stay nonnegative, and all jumps of $Q$ are nonpositive. Before any deletions, $Q(0^-) = 2n - B$. Writing $B_t \le B$ for the number of surviving marked sites, at smooth times we have
\begin{align*}
Q' &= \sum_i h_i - 4N + B_t = B_t - 4k - s, \\
Q &= T + tQ', \qquad
\left(\frac{Q}{t}\right)' = -\frac{T}{t^2}.
\end{align*}
In particular, evaluating after all operations at a given time gives
\begin{equation}
0 \le Q(t) \le 2n - B + (B - 4k)t.
\label{eq:a_potential}
\end{equation}

\subsection{Integration, universal constant, and three-axis interpolation}
\label{app:cycle_integration}

\begin{proposition}[Piecewise three-axis interpolation]
\label{prop:interp}
Let $S \subset V_n$ be an isotropic stabilizer space with $k = n - \dim S > 0$ and a basis of Pauli checks of weight at most four, and let $B$ count the columns in which all three nonidentity Pauli axes occur in the chosen basis. Set $x = n/k$, $y = B/k$, and $u = x - y/2$. Then
\begin{equation}
d \le
\begin{cases}
\displaystyle 4\,\frac{2x - y}{4 - y}, & 0 \le y \le 2, \\[8pt]
\displaystyle u\bigl(6e^{y/2 - 1} - 2\bigr), & y \ge 2.
\end{cases}
\label{eq:a_interp}
\end{equation}
For every fixed $M \ge 0$, $B \le Mk$ implies $kd \le C_M n$ with $C_M = 6e^{M/2}$. More generally, for any $a, b \ge 0$,
\begin{equation*}
\frac{B}{k} \le a + b\ln\frac{n}{k}
\quad\Longrightarrow\quad
k d^{2/(2+b)} = O_a(n).
\end{equation*}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:interp} and Theorem~\ref{thm:w4}(a)]
At a smooth time $0 < t < d/4$, every full component of $\Gamma$ and every singleton in $F$ has cap sum at least $d$, while every leaf and every star has cap sum strictly greater than $t$. In~\eqref{eq:a_regions}, bound $2C$ by $(2/d)\sum_{i \in I} c_i$. Closed components, leaves, and stars are mutually disjoint inside $I$ and require rates at most $2/d$, $1/t$, and $1/t$, respectively. On $F$, use $4/d \le 2/d + 1/t$. It follows that
\begin{equation}
2k + s \le \left(\frac{2}{d} + \frac{1}{t}\right) T.
\label{eq:a_rate_cap}
\end{equation}
For $0 < v < w < d/4$, the jumps of $Q/t$ are nonpositive. Using $T \ge 2kt / (1 + 2t/d)$ from~\eqref{eq:a_rate_cap} together with $Q(w) \ge 0$ and~\eqref{eq:a_potential} gives
\begin{align*}
\frac{2n - B}{v} + B - 4k
  &\ge \frac{Q(v)}{v}
   \ge \int_v^w \frac{T}{t^2}\,dt \\
  &\ge 2k \left[\ln\frac{t}{d + 2t}\right]_v^w.
\end{align*}
Letting $w \uparrow d/4$ yields
\begin{equation}
2k\ln\frac{d + 2v}{6v} \le \frac{2n - B}{v} + B - 4k.
\label{eq:a_integral}
\end{equation}

For $0 \le y \le 2$, letting $t \uparrow d/4$ in~\eqref{eq:a_potential} gives the first branch of~\eqref{eq:a_interp}. For $y \ge 2$, we have $u = x - y/2 \ge x/2 > 0$ (since $B \le n$). If $d > 4u$, evaluating~\eqref{eq:a_integral} at $v = u$ yields $\ln\bigl((d + 2u)/(6u)\bigr) \le y/2 - 1$, giving the second branch; otherwise $d \le 4u \le u(6e^{y/2-1} - 2)$ since $6e^{y/2-1} - 2 \ge 4$. Both branches agree at $y = 2$ with value $4(x - 1)$. The first branch is at most $4x$, hence in all cases $d \le 6xe^{y/2}$, so $C_M = 6e^{M/2}$ suffices when $B \le Mk$. Finally, if $y \le a + b\ln x$, raising $d \le 6e^{a/2} x^{1 + b/2}$ to the power $2/(2 + b) \le 1$ proves Proposition~\ref{prop:interp}.

To deduce $k \ln d \le \gamma n$ in Theorem~\ref{thm:w4}(a), assume $d \ge 2$ (as $d = 1$ is immediate). Empty columns would yield logical singletons. At each one-axis site, the corresponding singleton Pauli centralizes $S$ and therefore belongs to $S$. Split off all these fixed single-qubit factors simultaneously: every centralizer uses only the fixed axes or identity on them and can be cleared by these singleton stabilizers without increasing weight, while conversely every projected logical extends by zero, so projection preserves $k$ and $d$. A basis of projections still spans the full local Pauli plane at every remaining site. Counting incidences across the $N'$ remaining sites gives
\begin{equation*}
2N' \le \sum_i h_i \le 4(N' - k), \qquad n \ge N' \ge 2k.
\end{equation*}
This numerical estimate $x = n/k \ge 2$ leaves the original $B$ in~\eqref{eq:a_interp} unchanged.

For $x \ge 2$, the derivative of the first branch of~\eqref{eq:a_interp} with respect to $y$ is $8(x - 2)/(4 - y)^2 \ge 0$, and on $2 \le y \le x$ the second branch has derivative $3e^{y/2 - 1}(x - y/2 - 1) + 1 > 0$. Maximizing over $0 \le y \le x$ at $y = x$ yields
\begin{align*}
d &\le x\bigl(3e^{x/2 - 1} - 1\bigr), \\
\ln d &\le \frac{x}{2} + \ln(3x) - 1
  \le \left(\frac{1}{2} + 3e^{-2}\right) x.
\end{align*}
Indeed, $(\ln(3x) - 1)/x$ has derivative $(2 - \ln(3x))/x^2$ and attains its unique global maximum $3e^{-2}$ at $x = e^2 / 3$. Setting $\gamma = \tfrac{1}{2} + 3e^{-2} < 0.907$ completes the proof of $k\ln d \le \gamma n < n$.
\end{proof}

\subsection{Fixed-dimension support bound}
\label{app:cycle_fixedk}

We now prove the fixed-$k$ distance bound of Theorem~\ref{thm:w4}(a), namely
\begin{equation}
d + \max\bigl\{0, \lceil(d - 5)/3\rceil\bigr\} \le n - d + 1,
\qquad
d \le \frac{3n + 8}{7}.
\label{eq:a_fixedk}
\end{equation}

\begin{proof}[Proof of~\eqref{eq:a_fixedk} in Theorem~\ref{thm:w4}(a)]
\noindent\textit{Proof strategy.}---After removing fixed sites and passing to a connected incidence component encoding at least one qubit, we iteratively pick pivots outside a growing union $W$ of weight-four witness supports so that the first pivot initializes $|W| \le 6$ and each subsequent pivot adds at most four sites to $W$. Any centralizer supported on the pivots and the exterior of $W$ vanishes sequentially at the pivots, allowing us to adjoin $d - 1$ exterior sites to form a correctable set whose complement still has size at least $d$.

Assume $d \ge 2$ (as $d = 1$ is immediate) and remove all fixed one-axis sites as in Appendix~\ref{app:cycle_integration}. The reduced code factors over the connected components of the row--site incidence graph. Choose a component of length $n' \le n$ encoding at least one logical qubit; its distance is at least $d$ by zero extension.

Every logical class can be represented outside any correctable set $A$. Indeed, $(S|_A)^\perp$ extends by zero into $S$, so any logical restricts into $\bigl((S|_A)^\perp\bigr)^\perp = S|_A$, and adding a stabilizer clears its restriction on $A$. In particular, the complement of any correctable set $A$ has at least $d$ sites.

Put $q = \max\{0, \lceil(d - 5)/3\rceil\}$. For $q = 0$, clearing any $d - 1$ sites immediately gives $n' \ge 2d - 1$. Otherwise ($q \ge 1$), choose pivots successively, each outside the union $W$ of the supports of all previously chosen witness rows. At each pivot, choose two rows carrying different axes there as witnesses and add their supports to $W$. The first witness pair overlaps at least twice by commutation, giving $|W| \le 6$.

While $W$ is a proper subset of the component, connectivity provides a crossing row meeting both $W$ and its complement. If this crossing row meets $W$ only at a single site $i$, commutation forces it to agree at $i$ with a previous witness containing $i$; by mixedness there exists a row carrying a different axis at $i$, which must meet that previous witness again inside $W$ and must meet the crossing row again outside $W$. Thus we can always select a crossing row that adds at most two new sites outside $W$. Pivot at one of those new sites; a second witness at that pivot overlaps the crossing row at least twice and therefore adds at most two further sites to $W$.

After $j$ pivots, $|W| - j \le 3j + 2 \le d - 1$ for $1 \le j \le q$, since $3q \le d - 3$ by rounding. Any centralizer supported on the pivots and sites outside $W$ must vanish at each pivot in turn: each witness pair avoids all later pivots and the exterior of $W$, forcing the local Pauli entry at the current pivot to vanish once all earlier pivot entries vanish. If $W$ filled the entire component by step $q$, then both the pivot set (of size $\le q < d$) and its complement (of size $|W| - j \le d - 1$) would be correctable, contradicting cleaning.

At step $q$, adjoin $\min(d - 1, n' - |W|)$ arbitrary sites outside $W$ to the $q$ pivots. The enlarged set is correctable because, after the pivot elimination forces all pivot entries to vanish, any supported centralizer has residual support of size strictly less than $d$. Taking all outside sites would leave a complement of size at most $3q + 2 \le d - 1$, again impossible by cleaning. Consequently $n \ge n' \ge q + (d - 1) + d$. Substituting $q \ge (d - 5)/3$ yields~\eqref{eq:a_fixedk}.
\end{proof}

\subsection{Deterministic polynomial-time logical witnesses}
\label{app:cycle_witness}

\begin{proposition}[Deterministic polynomial-time logical witnesses]
\label{prop:witness}
From an explicit generating list of stabilizer checks, one can deterministically compute a logical operator $v \in S^\perp \setminus S$ whose weight satisfies the distance upper bounds of Theorem~\ref{thm:w4}(a) and Proposition~\ref{prop:interp} for the given basis, the two-axis product bound $k(d + \beta_d) \le n$ of Theorem~\ref{thm:w4}(b), and the mixed-weight excess and finite weight-cap distance bounds of Theorem~\ref{thm:rate_caps} (Appendix~\ref{app:mixed}). The bit complexity is polynomial in $n$ and the input length.
\end{proposition}

\begin{proof}
\noindent\textit{Proof strategy.}---Each nonconstructive proof excludes short logicals only through explicit local correctability tests; running the reduction under integer trial distances $h = 2, \dots, n+1$ and checking every invoked region by linear algebra over $\mathbb{F}_2$ must produce a local logical at the first integer violating the analytic bound, which lifts back to weight $< h$. Exact rational arithmetic keeps denominator bit lengths polynomial in $n$.

Verify commutation and extract a linearly independent basis from the original rows by Gaussian elimination, using the supplied presentation or CSS frame and resolving all free choices lexicographically. To test whether a region $U$ supports a logical operator, solve the homogeneous commutation equations restricted to variables supported on $U$, and extend a kernel basis by zero; some basis vector increases the stabilizer rank precisely when $U$ supports a logical. For a specified Pauli subspace, use its basis as the variables.

For each proof that excludes short logicals, execute the reduction with trial distance $h = 2, \dots, n + 1$ in place of $d$. Test all singletons first. Whenever the proof invokes the absence of a logical costing strictly less than $h$, test the indicated region or axis; any detected logical lifts to an original logical of weight $< h$. In Appendix~\ref{app:cycle_fixedk}, test the residual sets of size $< h$, cleaning onto a small complement by linear algebra when needed; a connected component of length $< h$ encoding a logical qubit immediately supplies a witness. If no witness appears throughout a run for trial distance $h$, every invocation of the distance hypothesis has been locally verified, so the proof establishes its inequality for $h$. Therefore the first violating integer $h$ must succeed if it is at most $n + 1$. Keep the lightest logical found across all trials, including an arbitrary logical obtained by direct elimination. No real-valued bound needs to be evaluated.

The cycle-space elimination of Appendix~\ref{app:cycle} performs at most $n$ deletions per run. The multigraph $\Gamma$ has $O(n^3)$ edges even for unrestricted check weights. A kernel basis of~\eqref{eq:a_cycles} identifies all active edges, and standard graph traversal identifies all components, leaves, and stars. Between deletions, select the earliest eligible linear root or regional trigger strictly before the horizon. Root divisors lie in $\{1, 2, 3, 4\}$, so a common denominator of $12^j$ suffices after $j$ deletions. If $H$ bounds the current time, intercepts, and counters, an event time is at most $O(nH)$ by summation over region caps. Each surviving site loses at most $n$ incidences, so $H$ grows by a factor $O(n^2)$ per step, and scaled integer values require $O(n\ln(n+1))$ bits.

In the two-axis elimination (Appendix~\ref{app:twoaxis}), roots divide slot prices by one or two. Let $C_j$ be the maximum surviving slot price after $j$ deletions (with $C_0 = 1$). Because each event occurs at $t \le C_{j-1}$ and each surviving slot receives at most one increment $t$ from the single deleted row, $C_j \le C_{j-1} + t \le 2C_{j-1} \le 2^j$, giving common denominator $2^j$ and $O(n)$ bits. For the two-axis product bound $k(d + \beta_d) \le n$ of Theorem~\ref{thm:w4}(b), first test all singletons (which already settles $2k > n$, since Appendix~\ref{app:twoaxis_elim} gives $kd \le n$) and strip singleton stabilizers as in Appendix~\ref{app:twoaxis_strict}; then enumerate all $O(n^4)$ pure Paulis of weight at most four, test stabilizer membership, and select a pure basis greedily by increasing weight. Save singleton expansions by Gaussian elimination. The ordered deletions at $t = 1$ use only incidence and rank tests, and supports of size at most two are tested directly.

For mixed two-axis rows $(A \mid H)$ in local $X, Z$ coordinates, apply this procedure in the CSS double with check matrices $(A\;\; H)$ and $(H\;\; A)$. Disjoint row halves preserve weights, the two row spaces are mutually orthogonal by commutation, and each has rank $n - k$, preserving $n/k$. A nontrivial pure logical component maps back by reading the two halves as Pauli coordinates (swapping them in the $Z$ sector), preserving both syndrome and stabilizer-membership tests without increasing weight.

The general-Pauli excess argument of Appendix~\ref{app:mixed} uses the same regional tests as Appendix~\ref{app:cycle}. For the finite weight-cap bound with $w \ge 5$ (Theorem~\ref{thm:rate_caps} and Appendix~\ref{app:mixed}), enumerate cheap site pairs and triples $D$---computing the supported stabilizer subspace $S \cap V_D$ of dimension at most three by linear algebra and testing its at most seven nonzero vectors and their basis expansions for allowable pair or triple compression---together with subsets of at most $18$ cheap sites for the local rank tests. Compare rational cutoffs by cross-multiplication while retaining the supplied integer $w$. Each surviving site price receives at most one copy of the erased price per pivot or compression, so the maximum price at most doubles at each step and the total never exceeds $n 2^n$. Whenever a bound is vacuous, any logical suffices.

At each step, store the discarded rows, deleted sites, chosen axes, and local Clifford maps. Reverse the sequence of steps by zero extension, the prescribed syndrome corrections, and inverse local Clifford maps, then verify zero syndrome and rank increase in the original code. The resulting witness need not have minimum weight.
\end{proof}

%% file: app_b_twoaxis.tex
\section{Continuous-Time Two-Axis Elimination, Finite-Distance Caps, and Sublinear Distance}
\label{app:twoaxis}

This appendix establishes all two-axis and CSS bounds of Theorem~\ref{thm:w4}(b), the weighted logical-pricing companion (Proposition~\ref{prop:weighted_pricing}), and the strict three-axis finite-distance rate bound $49k < 13n$ of Theorem~\ref{thm:w4}(a).

Work over $\mathbb{F}_2$ modulo Pauli phases. The isotropic stabilizer $S \subset V_n$ has rank $n - k$ ($k > 0$), and the symplectic form $[\,\cdot,\cdot\,]$ induces a nondegenerate pairing on $S^\perp / S$ since $(S^\perp)^\perp = S$. The distance $d$ is the minimum physical weight in $S^\perp \setminus S$. Assume generators of weight at most four, with unrestricted column degrees. In a two-axis presentation, local Clifford coordinates make every entry $0, X,$ or $Z$, allowing mixed rows; select a basis from the generators. For CSS codes, take pure $X, Z$ check matrices $A, B$ with row spaces $C_X, C_Z$ and $AB^\top = 0$ (pure projections of generators still lie in $S$ and span it without increasing weights). The logical spaces
\begin{equation*}
\mathcal{L}_X = C_Z^\perp / C_X, \qquad
\mathcal{L}_Z = C_X^\perp / C_Z
\end{equation*}
pair perfectly under the binary dot product. Their minimum nonzero class weights are $d_X$ and $d_Z$; since every nontrivial logical has a nontrivial pure component, $d = \min(d_X, d_Z)$. We identify binary words with their supports in incidence counts, and all logarithms are natural.

\subsection{Continuous-time elimination}
\label{app:twoaxis_elim}

\begin{proposition}[Weighted logical pricing and unit-load distributions]
\label{prop:weighted_pricing}
In a two-axis presentation with check weight at most four, assign each slot $(i, P)$ ($P \in \{X, Z\}$) a price $a_{iP} \ge 0$, where a Pauli operator pays for every axis it anticommutes with locally. Then there exist $k$ independent commuting logical operators of total price at most $\tfrac{1}{2}\sum_{i,P} a_{iP}$, as well as a probability distribution on independent commuting $k$-tuples of logical operators whose expected load (the number of representatives using site $i$) is at most $1$ at every site $i$. For CSS codes, all representatives may be chosen pure. In particular, unit prices give $kd \le n$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:weighted_pricing} and $kd \le n$]
\noindent\textit{Proof strategy.}---A continuous-time deletion clock maintains nonnegative slot potentials $\Phi(t)$ and eliminates each zero-potential slot via a degree-one pivot, a singleton stabilizer drop, or a singleton logical record. Reversing the event history canonically lifts $k$ independent commuting logical operators of total initial price at most $\Phi(0)/2$, and finite minimax turns arbitrary nonnegative site weights into a unit-load distribution.

Start with strictly positive prices $a_{iP} > 0$. Let $h_{iP}$ count the current rows acting by $P$ at site $i$, and let $c_{iP}$ be the running slot price, initially $a_{iP}$. Starting from $t = 0$, keep every term of
\begin{equation*}
\Phi(t) = \sum_{i,P} \bigl[c_{iP} + (h_{iP} - 2)t\bigr]
\end{equation*}
nonnegative. Advance $t$ to the first zero summand and exhaust ties sequentially. Only degrees $h_{iP} \in \{0, 1\}$ can trigger a zero. Write $Q$ for the opposite axis at site $i$, delete site $i$ in each case, and for every discarded row add $t$ to its slot price at each remaining incidence. This cancels each degree decrement on surviving slots, so the jump loss in $\Phi(t)$ equals the sum of the removed slot values at site $i$.

\emph{Pivot at degree one.} Discard the unique row $g$ carrying entry $P$ at site $i$. All remaining rows have only $0$ or $Q$ at $i$, so projection off $i$ preserves commutation. A newly created linear relation among the projected rows would have lifted to $Q_i$, which is impossible since $Q_i$ anticommutes with $g$. Writing a bar for zero extension, lift any new centralizer $v$ by
\begin{equation*}
v \longmapsto \bar{v} + [\bar{v}, g]\, Q_i.
\end{equation*}
This solves the missing commutation equation with $g$, preserves symplectic pairings, and restores all surviving rows. Any lift lying in the old stabilizer span has zero $g$ coefficient because it lacks a $P$ component at $i$, giving injectivity on logical classes and hence bijectivity by unchanged dimension. A nonzero correction requires local anticommutation elsewhere on $g$, where the price increment $t$ pays for $c_{iP} = t$, even if the factor at $i$ is the third Pauli axis $Y$.

\emph{Singleton stabilizer at degree zero.} Now $Q_i$ centralizes the current stabilizer. If $Q_i$ belongs to the stabilizer, projection on the row space has kernel $\langle Q_i \rangle$. Drop a participating row in its expansion, choosing an incident row unless specified otherwise; the remaining projections form a basis. Zero extension lifts centralizers and preserves stabilizer membership because $Q_i$ clears site $i$, leaving pairings and logical dimension unchanged. In both cases, old stabilizers that vanish at site $i$ project to stabilizers.

\emph{Singleton logical at degree zero.} Otherwise, record $Q_i$ at price $2t$ and project all rows off $i$. The projected rows remain independent and commuting, decreasing the encoded dimension $k_t$ by one. For the recorded logical class $q$, projection identifies the new logical space with $q^\perp / \langle q \rangle$: representatives commuting with $Q_i$ carry only $0$ or $Q$ at $i$, subtracting a preimage of a projected stabilizer leaves only the singleton line $\langle Q_i \rangle$ in the kernel, and zero extension proves surjectivity.

Reverse the sequence of events to lift vectors canonically, with initial price bounded by current price. Across a logical deletion a lifted stabilizer may acquire the recorded class; later lifts commute with it, and projecting any linear dependence through the first quotient yields a dependence among later records, so induction proves independence. Pure vectors remain pure throughout CSS histories.

With $N$ surviving sites, write $s(t)$ for the current row slack. Counting incidences across the $N - k_t$ live rows yields
\begin{equation}
\begin{aligned}
s(t) &= \sum_{g\text{ live}} (4 - |g_{\rm current}|), \\
L(t) &= 4k_t + s(t), \qquad \Phi'(t) = -L(t)
\end{aligned}
\label{eq:b_clock}
\end{equation}
between events. While $k_t > 0$, some slope is negative, and at most $n$ events suffice to reach $k_t = 0$. For the logical recording times $t_j$, the total lifted price satisfies
\begin{equation*}
2\sum_j t_j = 2\int k_t\,dt \le \frac{\Phi(0)}{2}.
\end{equation*}
Nonnegative prices with zero entries follow by continuity of a finite minimum.

Now set $a_{iX} = a_{iZ} = a_i$. Each occupied site costs at least $a_i$, so every probability vector on sites admits a commuting logical $k$-tuple of average load at most $1$. For this finite minimax argument, suppose the weighted average bound is $c$ (here $c = 1$). Minimize $\sum_i (y_i - c)_+^2$ over the compact convex hull of all tuple load vectors. If the minimum were strictly positive at a minimizer $y$, taking directional derivatives toward every load vector $z$ would give $p \cdot z \ge p \cdot y > c\sum_i p_i$ for $p_i = (y_i - c)_+$; normalizing $p$ would contradict the average bound. Thus some convex combination yields the desired distribution.

Taking unit prices gives $kd \le n$, achieved sharply by the $[[4, 2, 2]]$ code $\langle XXXX, ZZZZ \rangle$ and its direct sums (every single-qubit error is detected and a two-site $X$ word is logical). Any first logical record strictly before $T = d/2$ would lift to weight $< d$; evaluating the left limit of $\Phi(t)$ at $T$ therefore yields
\begin{equation}
\int_0^T s(t)\,dt + \sum_{\tau < T} (\text{jump loss at }\tau)
  \le 2(n - kd).
\label{eq:b_potential}
\end{equation}
\end{proof}

\subsection{Strict gain from the first deletions}
\label{app:twoaxis_strict}

We now prove the tightened product bound $k(d + \beta_d) \le n$ of Theorem~\ref{thm:w4}(b), where $\beta_d = \min\{1, (d/2 - 1)_+\}$. Since $d \le 2$ gives $\beta_d = 0$ and is already covered by $kd \le n$, assume $d \ge 3$ so $\beta_d = \min(1, d/2 - 1)$.

\begin{proof}[Proof of $k(d + \beta_d) \le n$ in Theorem~\ref{thm:w4}(b)]
\noindent\textit{Proof strategy.}---In a minimum-weight pure CSS basis with singleton stabilizers stripped, every singleton stabilizer deletion at time $\tau < T$ can drop an incident row of original weight at most $2\tau$. Executing time-$1$ pivots at all good double-leaf sites before remaining ties forces their matched $Z$ rows to survive with positive slack throughout $[1, 1+\beta_d)$, extracting an extra $2\beta_d k$ from~\eqref{eq:b_potential}; the CSS double then transfers the bound to arbitrary two-axis presentations.

Assume first that the code is CSS with $d \ge 3$. Strip all singleton stabilizers: each clears its site in every centralizer, preserving $k, d$, and the check-weight cap. At the reduced length $n_0 \le n$, every slot has positive degree because a missing axis would yield a singleton centralizer. Choose pure $X$ and $Z$ bases minimizing total check weight among all admissible pure bases on each side. Then any pure stabilizer of weight $w$ uses only basis rows of weight $\le w$ in its expansion, since it could otherwise replace any heavier participating row.

Under unit prices, we maintain inductively in event order (including ties) that at every singleton stabilizer deletion at time $\tau < T$, we can drop an incident row of \emph{original} weight at most $2\tau$. Indeed, lift the singleton just before deletion to an original stabilizer of weight at most $2\tau$, and push its basis expansion forward to the current time. At each earlier pivot, the intermediate lift lacks the offending Pauli component, so the pivot row's coefficient vanishes. At each earlier singleton deletion, substitute for the discarded row using the full saved expansion of that singleton (which projects to zero), whose terms inductively had original weight at most twice that earlier time. The resulting expansion therefore uses only rows of original weight at most $2\tau$; save it in full and drop an incident term.

Call an initial slot of degree one a \emph{leaf}. Let $u$ and $b$ count sites having exactly one and two leaves, respectively. Write $s_0 = s(0)$ and $H_0 = \sum_{i,P} (h_{iP}(0) - 2)_+$, where $x_+ = \max(x, 0)$. Summing signed degree deficits $2 - h_{iP}(0)$ gives
\begin{equation*}
u + 2b = 4k + s_0 + H_0.
\end{equation*}
Call a double-leaf site \emph{good} if both of its incident rows have weight four. At most $s_0$ double-leaf sites fail to be good: charge any double-leaf site meeting a weight-two row to one such row (at most twice per weight-two row). At any remaining double-leaf site $i$, neither incident row can contain another leaf $j$ of its own type, because equal unit columns would produce an opposite-type centralizer on $\{i, j\}$ and hence a weight-two stabilizer whose expansion must use the unique opposite row through $i$ (of weight at least three), contradicting basis weight minimality. Thus each weight-three row receives at most one remaining charge, leaving at least $b - s_0$ good sites. Moreover, the good sites have pairwise distinct incident $X$ rows and pairwise distinct matching $Z$ rows.

At the first event time $t = 1$, execute two phases:
\begin{enumerate}
\item Pivot the $X$ row at every good site, in any order. Because these rows are distinct, each required $X$ slot degree stays equal to one until its turn, while each matching $Z$ row loses one site and remains live.
\item Exhaust all remaining zeros at $t = 1$ using the saved-expansion rule. Invariance of surviving slot values ensures that precisely the initial leaf sites disappear across both phases. Every single-leaf site loses at least $1$ in its opposite slot, while each matching $Z$ row has already lost its sole initial $Z$ leaf and its original weight four precludes singleton deletion at $t = 1$.
\end{enumerate}

Every matching $Z$ row therefore contributes slack at least $1$ throughout $[1, 1 + \beta_d)$, where $1 + \beta_d = \min(2, T)$. Indeed, all surviving sites started with degrees at least $2$ in both axes, so a degree-one trigger requires a prior increment of at least $1$ and hence price at least $2$, while singleton drops use only rows of original weight $\le 2\tau < 4$ on this interval.

The initial slack on $[0, 1)$, the jump losses at $t = 1$, and the subsequent matching-row slack on $[1, 1 + \beta_d)$ together contribute at least
\begin{align*}
s_0 + u + \beta_d(b - s_0)
  &= 2\beta_d k + \frac{\beta_d}{2} H_0 \\
  &\quad + \left(1 - \frac{\beta_d}{2}\right)(u + s_0).
\end{align*}
Subtracting this lower bound from~\eqref{eq:b_potential} at reduced length $n_0 \le n$ gives
\begin{equation}
\begin{aligned}
\Delta_{\rm lin} &= n - k(d + \beta_d) \ge 0, \\
\int_{1+\beta_d}^T s(t)\,dt &\le 2\Delta_{\rm lin}.
\end{aligned}
\label{eq:b_strict}
\end{equation}
For this history we treat the stripped code as the initial code and $n$ as an upper bound on its length.

\emph{Transfer to mixed two-axis rows.} Given a general two-axis basis $[A_1 \mid B_1]$ in symplectic $X, Z$ coordinates, form the CSS double with pure check matrices
\begin{equation*}
A' = [A_1\;\; B_1], \qquad B' = [B_1\;\; A_1].
\end{equation*}
Commutation of the original rows yields $A' (B')^\top = 0$, each matrix has rank $n - k$, and within-row disjointness of $A_1$ and $B_1$ preserves all row weights. A pure $X$ centralizer $(u, v)$ corresponds bijectively to an original centralizing Pauli with identical stabilizer membership (and for $Z$ centralizers, swap the two halves), while binary weight dominates Pauli union weight. Thus the doubled CSS code has parameters $n' = 2n$, $k' = 2k$, and $d' \ge d$, transferring both $k(d + \beta_d) \le n$ and the finite-distance CSS rate bounds of Appendix~\ref{app:twoaxis_caps} by monotonicity.
\end{proof}

\subsection{Light columns and finite-distance sharpness}
\label{app:twoaxis_caps}

We next prove the finite-distance rate bounds $5k \le n$ ($d \ge 3$), $8k \le n$ ($d \ge 4$), and $9k \le n$ ($d \ge 5$) for two-axis and CSS codes in Theorem~\ref{thm:w4}(b), and verify sharpness of the first two via explicit CSS codes.

\begin{proof}[Proof of finite-distance caps in Theorem~\ref{thm:w4}(b)]
\noindent\textit{Proof strategy.}---By the CSS double of Appendix~\ref{app:twoaxis_strict}, it suffices to treat CSS codes with singleton stabilizers stripped. Ordering pure bases by weight and classifying columns of $A$ into unit columns $U$, pair columns, and heavier columns produces incidence inequalities~\eqref{eq:b_caps} that immediately yield $5k \le n$; at $d \ge 4$ and $d \ge 5$, intra-$U$ edges and crossing edges in the pair-column graph generate independent weight-three and weight-four $Z$ stabilizers that tighten the bound to $8k \le n$ and $9k \le n$.

After stripping singleton stabilizers, write $n$ for the reduced length (restoring factors only weakens the bounds). Choose pure $X$ and $Z$ bases greedily by increasing weight. For type $P \in \{X, Z\}$, let $r_P$ be the rank, $e_P$ the dimension spanned at weight two, and $f_P$ the additional dimension gained at weight three; the total check weight is $4r_P - 2e_P - f_P$.

For $d \ge 3$, every column of $A$ is nonzero, and two columns coincide precisely when the corresponding $Z$ pair is a stabilizer. The linear map taking coordinate parity within each identical-column class has kernel spanned by these weight-two $Z$ stabilizers, of dimension $e_Z$. Among the $n - e_Z$ distinct columns of $A$, let $u$ and $p$ count unit columns (weight one) and pair columns (weight two), and put $H = \sum_s (|s| - 2)_+$. The distinct columns use $2(n - e_Z) - u + H$ incidences and the duplicate copies use at least $e_Z$ incidences. Since at most $H$ distinct columns have weight exceeding two,
\begin{equation}
\begin{aligned}
u &\ge 2n - 4r_X + 2e_X + f_X - e_Z + H, \\
p &\ge n - e_Z - u - H.
\end{aligned}
\label{eq:b_caps}
\end{equation}
Combining $u \le r_X$ with~\eqref{eq:b_caps} and adding the symmetric inequality with $X$ and $Z$ exchanged yields $5(n - k) \ge 4n + e_X + e_Z + f_X + f_Z$, proving $5k \le n$.

Now view the $p$ distinct pair columns as edges of a simple graph on the $r_X$ row indices, and let $U$ index the $u$ distinct unit columns. For $d \ge 4$, each edge with both endpoints inside $U$ combines with its two endpoint unit columns to give a weight-three $Z$ stabilizer. Because each such triangle contains a private edge after taking column-class parity, these $a$ stabilizers are linearly independent modulo weight-two $Z$ checks, so $a \le f_Z$. Every other pair column consumes at least one incidence outside $U$, yielding $p \le f_Z + 4(r_X - u)$. Applying~\eqref{eq:b_caps} gives
\begin{align*}
n - e_Z + 3u - H &\le f_Z + 4r_X, \\
7n &\le 16r_X + 4e_Z - 6e_X \\
   &\quad - 3f_X + f_Z - 2H.
\end{align*}
Adding the reversed bound gives $14n \le 16(n - k)$, or $8k \le n$.

For $d \ge 5$, set $v = r_X - u$. Counting incidences outside $U$ used by the $b$ crossing edges (between $U$ and its complement) and the $p - a - b$ exterior edges gives $2(p - a) - b \le 4v$. At each outside vertex incident to $j > 0$ crossing edges, pair one fixed crossing edge with each of the other $j - 1$ crossing edges and adjoin their two distinct endpoint unit columns in $U$; these $j - 1$ weight-four words are $Z$ stabilizers. Each nonfixed crossing edge is private even across all such weight-four words and all $a$ triangles, so class parity proves joint linear independence modulo weight-two $Z$ checks. Therefore
\begin{align*}
r_Z &\ge e_Z + a + b - v
     \ge e_Z + 2p - f_Z - 5v \\
    &\ge 2n - e_Z + 3u - 2H - f_Z - 5r_X \\
    &\ge 8n - 17r_X + 6e_X - 4e_Z + 3f_X - f_Z + H.
\end{align*}
Exchanging $X, Z$ and adding gives $16n \le 18(n - k)$, proving $9k \le n$.
\end{proof}

\emph{Sharpness at $d = 3$ and $d = 4$.} For a CSS $[[10, 2, 3]]$ code attaining $5k = n$, label qubits by $0, \dots, 9$ and take the weight-four check supports
\begin{equation*}
\begin{array}{@{}lcccc@{}}
\toprule
X\text{ checks:} & 0123 & 0456 & 1478 & 2579 \\
Z\text{ checks:} & 0157 & 0269 & 1346 & 2378 \\
\bottomrule
\end{array}
\end{equation*}
All cross intersections are even. Each check matrix has the four unit vectors and all six distinct weight-two pairs as its columns, giving rank four and no kernel word of weight one or two; a pair column combined with its two endpoint unit columns gives an odd-weight kernel word lying outside the opposite even-weight row space, so $d = 3$.

For a CSS $[[16, 2, 4]]$ code attaining $8k = n$, take the periodic unit-square plaquettes on $(\mathbb{Z}/4)^2$, assigning $X$ or $Z$ according to the parity of the lower-left coordinate sum. Opposite plaquettes intersect evenly. Exactly two plaquettes of each color meet at every vertex, forcing equal relation coefficients across diagonal neighbors; diagonal steps generate all even-sum translations, so the sole linear relation in each color is the full sum and $k = 2$. Horizontal and vertical lines of each type centralize the stabilizer, with opposite types pairing to $1$ transversely and $0$ in parallel. Hence the two orientations form dual logical bases up to interchange, parallel translates are equivalent, every nonzero logical intersects all four disjoint copies of some line class, and the lines themselves attain $d = 4$.

\subsection{Strict rate bound with three Pauli axes}
\label{app:twoaxis_49}

We now prove the strict general-Pauli finite-distance rate bound $49k < 13n$ for $d \ge 3$ in Theorem~\ref{thm:w4}(a).

\begin{proof}[Proof of $49k < 13n$ in Theorem~\ref{thm:w4}(a)]
\noindent\textit{Proof strategy.}---After stripping fixed singletons and fixed pairs, the $3n$ single-site syndrome vectors satisfy $\sum_s s s^\top = 0$ over $\mathbb{F}_2$, forcing every pair syndrome of a good weight-four row to be covered by a heavy syndrome of weight $\ge 3$. Discharging heavy-syndrome excess across all ten bounded-degree site patterns yields $49r \ge 36n + 3e + 7t_3$, and analyzing the tight-pattern partitions rules out equality.

Strip all singletons and all qubit pairs fixed by two independent stabilizers supported on that pair; each such factor carries a maximal isotropic subspace, so every centralizer can be cleared there and projection preserves $k, d$, and check weight at most four. Write $n$ and $r = n - k$ for the reduced length and rank. Every surviving site sees at least two Pauli axes, as otherwise a singleton centralizer would remain.

The three single-site syndrome vectors at each site are distinct and nonzero. Collisions across different sites correspond precisely to weight-two stabilizers. Two weight-two checks using different axes at a common site would anticommute unless they fixed a common pair, which has been stripped; therefore repeated syndrome classes have pairwise disjoint site sets. In each class choose pair differences along a spanning tree: leaves prove independence and paths generate all pairs. Their total rank $e$ equals the excess multiplicity and is invariant under basis change. Complete these $e$ weight-two checks to a basis from the given rows; with $t_3$ rows of weight three, the sum of check weights is $4r - 2e - t_3$.

Across the $3n$ single-site syndrome vectors $s \in \mathbb{F}_2^r$, we have
\begin{equation*}
\sum_s s s^\top = 0 \quad\text{over } \mathbb{F}_2.
\end{equation*}
Indeed, binary check-matrix columns $x, z$ yield the three syndromes $x, z, x + z$, contributing $x z^\top + z x^\top$, whose sum over all sites vanishes by global commutation. Each row incidence contributes two nonzero bits among the $3n$ syndromes. At most $r + e$ unit syndromes occur with multiplicity, so the total excess weight satisfies
\begin{align*}
C &= \sum_s (|s| - 2)_+
   \le 2(4r - 2e - t_3) - 6n + r + e \\
  &= 9r - 6n - 3e - 2t_3.
\end{align*}
Call a basis row \emph{good} if it has weight four and belongs to neither a repeated unit syndrome nor a repeated pair syndrome. Since repeated light classes mark at most $2e$ row indices, at least $r - 3e - t_3$ rows are good.

A good row $i$ appears in eight syndromes, consisting of at most one unit, $p$ distinct pairs, and a multiset $H_i$ of heavier words (weight $\ge 3$). For each pair syndrome $\{i, j\}$, the vanishing $(i, j)$ off-diagonal entry of $\sum_s s s^\top = 0$ requires at least one heavy syndrome containing both $i$ and $j$. Consequently,
\begin{equation*}
8 \le 1 + p + |H_i| \le 1 + \sum_{s \in H_i} |s|.
\end{equation*}
Charge each incident syndrome of weight $w$ by $f(w)$, where $f(w) = 0$ for $w \le 2$, $f(3) = 2$, $f(w) = 3$ for $4 \le w \le 6$, and $f(w) = 5$ for $w \ge 7$. If $|H_i| = 1$, that heavy word has weight at least $7$ (charge $5$); if $|H_i| = 2$, one heavy word has weight at least $4$ (charge at least $2 + 3 = 5$); if $|H_i| \ge 3$, the total charge is at least $6$. Thus every good row receives total charge at least $5$, even after capping each row--site subtotal at $5$.

At a site with sorted axis multiplicities $a \ge b \ge c \ge 0$ ($b > 0$), put $h = a + b + c$. Its three syndrome weights are $a + b$, $a + c$, and $b + c$. Write $C_i$ for the site's contribution to $C$; its capped charge is
\begin{equation*}
F = \sum_{\rm cyclic} a \min\bigl\{5,\, f(a + b) + f(a + c)\bigr\}.
\end{equation*}
For $h \ge 6$, $F \le 5h < 6(2h - 6) \le 6C_i$. Direct evaluation for all ten smaller-degree patterns is given in Table~\ref{tab:discharging}, confirming $F \le 6C_i$ in every case. Summing over all sites and good rows yields
\begin{align*}
5(r - 3e - t_3) &\le 6C \le 54r - 36n - 18e - 12t_3, \\
49r &\ge 36n + 3e + 7t_3.
\end{align*}

\begin{table}[t]
\centering
\caption{Capped site charge $F$ versus $6C_i$ across all site-degree patterns $a \ge b \ge c \ge 0$ ($b > 0$) with $a + b + c \le 5$.}
\label{tab:discharging}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
$abc$ & $110$ & $111$ & $210$ & $211$ & $220$ & $310$ & $410$ & $320$ & $311$ & $221$ \\
\midrule
$F$     & $0$ & $0$ & $6$ & $12$ & $12$ & $18$ & $23$ & $21$ & $21$ & $24$ \\
$6C_i$  & $0$ & $0$ & $6$ & $12$ & $12$ & $18$ & $30$ & $24$ & $24$ & $24$ \\
\bottomrule
\end{tabular}
\end{table}

Suppose for contradiction that $49r = 36n$. Then $e = t_3 = 0$, every row is good, and only tight site patterns ($F = 6C_i$) occur. In all tight patterns, no uncapped row--site subtotal exceeds $5$ and every heavy syndrome has weight $3$ or $4$. Every row receives charge exactly $5$, so by $2x + 3y = 5$ it lies in exactly one heavy triple and one heavy quadruple. Its six remaining syndromes must be one unit and five distinct pairs, because the two heavy words provide at most five partners; hence the supports of its heavy triple and heavy quadruple intersect only at that row. Therefore the heavy triples partition the $r$ row indices, the heavy quadruples likewise partition the $r$ row indices, and the pair-syndrome graph consists of all edges within the parts of either partition, each occurring once with a unique partition type.

Patterns $211$ and $221$ create intersecting heavy triples, and pattern $310$ places a heavy triple inside a heavy quadruple. This leaves pattern $210$ for every triple---supplying one edge of the triple together with the complementary unit---and pattern $220$ for every quadruple---supplying two disjoint internal edges. Fix a heavy triple (which exists since $r > 0$). Its two remaining edges cannot be supplied by any other heavy site. A $111$ site supplies a triangle of pair syndromes; every triangle lies inside a single part of one partition (since two of its edges share a partition type and an endpoint), so any $111$ triangle using either missing edge would repeat the edge already supplied at the $210$ site. Both missing edges must therefore come from $110$ sites; each $110$ site supplies its two endpoint unit syndromes, repeating the unit syndrome at their shared endpoint and contradicting $e = 0$. Hence $49r > 36n$, i.e., $49k < 13n$, which continues to hold after restoring the stripped factors.
\end{proof}

\subsection{Witnesses on deleted coordinates}
\label{app:twoaxis_witness}

To prove the sublinear distance bounds $d\ln(2d) \le 12n$ (CSS) and $13n$ (two-axis) of Theorem~\ref{thm:w4}(b), we analyze dual witnesses supported on the deleted coordinates of continuous-time CSS histories.

Consider two CSS elimination histories. The first uses unit prices $a_{iX} = a_{iZ} = 1$ on $[0, T)$ where $T = d/2$. The second uses $D = d_Z$, nonnegative site weights $\lambda_i$ of total at most $n$, and slot prices
\begin{equation*}
a_{iX} = 1, \qquad a_{iZ} = 1 + \lambda_i
\end{equation*}
through $D/4$, continuing the clock even if $k_t = 0$. In the second history only $X$ logicals can be recorded: at an $X$ record, projection on $X$ classes is surjective with kernel the recorded line, while zero extension on $Z$ classes is injective because old $Z$ rows vanish at the site and stabilizers project to stabilizers; thus a first $Z$ record would lift to a nonzero original $Z$ class of weight at most $2t < D$. Consequently, the recorded $X$ classes together with lifts of a current $X$ basis span the original $X$ logical quotient.

Between events at time $t > 0$, write $R$ for the live sites, $I$ and $J$ for the $X$-pivot and $Z$-pivot sites, $\mathcal{H}_X$ and $\mathcal{H}_Z$ for the singleton stabilizer sites deleted by $X$ and $Z$ type, and $K$ for the $X$-record sites (empty in the first history). Put $H_P^{\rm exc} = \sum_{i \in R} (h_{iP} - 2)_+$, $H = H_X^{\rm exc} + H_Z^{\rm exc}$, and $M = n/t + L(t)$. For the respective initial budgets $W_0 = 2n$ and $W_0 = 3n$, Eq.~\eqref{eq:b_clock} yields
\begin{equation}
\begin{aligned}
\int_0^t L(v)\,dv &\le W_0, \qquad tH \le W_0, \\
\sum_{i \in R,\, P} c_{iP} &\le W_0 + tL(t).
\end{aligned}
\label{eq:b_budget}
\end{equation}
Indeed, positive slopes alone contribute at least $tH$, and negative degree deviations have total magnitude $H + L(t)$.

Stop all site deletion times $\tau_i$ and row deletion times $\sigma_g$ at $t$ for surviving sites and rows. Using original check incidences, define
\begin{equation}
\begin{aligned}
p_{iP} &= a_{iP} + \sum_{g \ni i,\ \text{type } P} \sigma_g - 2\tau_i \ge 0, \\
\sum_{i, P} p_{iP} &\le W_0 - 4k_t t - 4\sum_{i \in K} \tau_i.
\end{aligned}
\label{eq:b_price_sum}
\end{equation}
Replacing $\sigma_g$ by $\min(\sigma_g, \tau_i)$ gives the last slot value at site $i$, proving nonnegativity; the total sum uses original check weights at most four together with $\sum_i \tau_i - \sum_g \sigma_g = k_t t + \sum_{i \in K} \tau_i$ from matching row and site deletions.

For each $i \in \mathcal{H}_X \cup K$, lift the singleton $X_i$ just before its deletion to an original $X$ word $\ell_i$. Then
\begin{equation}
\begin{aligned}
\ell_i &= e_i + \text{a word on earlier } J, \\
\sum_{v \in \operatorname{supp}\ell_i} a_{vZ} &\le 2\tau_i.
\end{aligned}
\label{eq:b_singleton_lift}
\end{equation}
These words belong to the augmented space $C_X^+ = C_X + \langle \ell_i : i \in K \rangle$ by the quotient description. A basis of $C_X^+$ is formed by the original $I$-pivot rows, these words $\ell_i$, and the original versions of the live $X$ rows: restricting to $I$ gives a unit upper-triangular matrix on chronological pivots and zero elsewhere; restricting next to $R$ isolates the independent live rows, leaving an identity block on $\mathcal{H}_X \cup K$. The count matches $\dim C_X + |K|$ by linear independence of the recorded classes modulo $C_X$.

Charge the full union $P_K = \bigcup_{i \in K} \operatorname{supp}\ell_i$, whose $\lambda$-cost is at most $2kt$. For each $j \in J \setminus P_K$, start a dual $Z$ witness with the seed
\begin{equation*}
u_j = e_j + \sum_{i \in \mathcal{H}_X} \ell_i(j)\, e_i,
\end{equation*}
which annihilates every $\ell_i$ ($i \in \mathcal{H}_X \cup K$). Solve the original $I$-pivot equations in reverse chronological order to obtain a completed word $w_j = T_I u_j$, preserving those orthogonalities. Any canonical lift $x$ of a current $X$ centralizer is supported on $R \cup J$, so $x \cdot w_j = x_j$. Call $j$ \emph{active} if $w_j$ pairs oddly with some original live $X$ row; otherwise $w_j$ annihilates the entire basis of $C_X^+$ and is therefore a nontrivial original $Z$ logical whenever any lift uses site $j$.

For any seed $u$ supported off $I$, the same reverse completion satisfies
\begin{equation}
\begin{aligned}
|T_I u| &\le \sum_{i \in \operatorname{supp} u} b_i, \\
b_i &= 1 + \sum_{m :\, i \in g_m} t_m \le p_{iX} + 2\tau_i,
\end{aligned}
\label{eq:b_completion}
\end{equation}
where $i_m, g_m, t_m$ list the $I$-pivot sites, original pivot rows, and pivot times. Earlier incident pivots raised the slot price at $i_l$, so $1 + \sum_{m < l :\, i_l \in g_m} t_m \le t_l$. For the pivot correction bits $\alpha_m \in \{0, 1\}$, parity requires $\alpha_m \le |g_m \cap \operatorname{supp} u| + \sum_{l > m :\, i_l \in g_m} \alpha_l$. Multiplying by $t_m$ and summing over $m$ gives
\begin{equation*}
\sum_m t_m \alpha_m
  \le \sum_{i \in \operatorname{supp} u} (b_i - 1)
    + \sum_l (t_l - 1)\alpha_l,
\end{equation*}
and cancellation proves~\eqref{eq:b_completion}.

In the weighted history, set $B_* = \max(1, \max_i \lambda_i)$. Across all seeds, a site $i \in J$ carries total weight $\sum_{j :\, i \in u_j} \lambda_j \le B_*$, while a site in $\mathcal{H}_X$ carries at most $2t$ by~\eqref{eq:b_singleton_lift}. Live original $X$ rows avoid $I$ and have at most $s(t)$ lost incidences, so active indices cost at most $(B_* + 2t)s(t)$. By~\eqref{eq:b_price_sum} and~\eqref{eq:b_completion},
\begin{equation*}
\sum_{j \in J \setminus P_K} \lambda_j |w_j|
  \le (B_* + 2t)(3n + 2nt).
\end{equation*}
Outside $P_K$, one need only retain active indices and those with $|w_j| \ge D$, simultaneously for all lifts.

In the unit-price history with $t \ge 1$, let $U_X \subseteq J$ consist precisely of the active indices and those with $|w_j| \ge d$, and define $U_Z \subseteq I$ symmetrically. Set $W_P = |U_P|$ and $W = W_X + W_Z$. Each seed coordinate appears at most $2t$ times. Because $J \cup \mathcal{H}_X$ and $I \cup \mathcal{H}_Z$ are disjoint, their combined sum of $b_i$ values is at most $2n + 2nt$ by~\eqref{eq:b_price_sum}. Bounding active indices by lost incidences and heavy indices by total witness weight gives
\begin{equation}
\begin{aligned}
W &\le 2t\, s(t) + \frac{4nt(1 + t)}{d}, \\
d &\le \delta + \max(W_X, W_Z),
\end{aligned}
\label{eq:b_witness}
\end{equation}
where $\delta$ denotes the current slice distance; the second inequality lifts a minimum-weight pure logical operator.

\subsection{Short cycles and explicit constants}
\label{app:twoaxis_cycles}

\begin{lemma}[Short-cycle slice bound]
\label{lem:short_cycles}
A CSS slice of positive encoded dimension on $N$ sites satisfies
\begin{equation}
\delta \le 9H + 6\sqrt{N}.
\label{eq:b_radial}
\end{equation}
\end{lemma}

\begin{proof}
\noindent\textit{Proof strategy.}---Setting aside the high-degree columns $F$ on the lighter side turns the remaining columns into edges of a graph whose even subgraphs are $Z$ centralizers off $F$. If all such even subgraphs are stabilizers, every $X$ logical cleans onto $F$; otherwise a shortest nontrivial isometric cycle yields disjoint radial cuts whose connected even-component classes lower-bound $N$ quadratically in $\delta$.

By symmetry, arrange $H_X^{\rm exc} \le H_Z^{\rm exc}$. Set aside $F = \{i : h_{iX} > 2\}$, of size $f \le H_X^{\rm exc}$. Model every other column as an edge on the $X$-row vertices, attaching degree-one columns to a common extra vertex and zero columns as loops there. Handshaking identifies even subgraphs precisely with $Z$ centralizers supported off $F$. If all such even subgraphs are $Z$ stabilizers, then by kernel--row-space duality every $X$ centralizer restricts off $F$ to a graph cut; shifting the extra-vertex potential to zero, full $X$ rows clear every $X$ class onto $F$, yielding $\delta \le f \le 9H$.

Otherwise, a shortest nontrivial even subgraph is a simple cycle of length $l \ge \delta$ by cycle decomposition. It is isometric in the graph, because any path strictly shorter than the shorter cycle arc splits the cycle into two strictly shorter even subgraphs, at least one of which is nontrivial. Assume $\delta \ge 3$, as smaller values are immediate. Mark every graph edge belonging to a $Z$ row that meets $F$; the count $m$ of marked edges satisfies
\begin{equation*}
m \le 3\sum_{i \in F} h_{iZ}
  \le 3\bigl(2f + H_Z^{\rm exc}\bigr)
  \le \frac{9H}{2}.
\end{equation*}
By isometry, closed balls centered at a fixed cycle vertex cut the cycle twice at each integer radius $1 \le q \le \lfloor \delta/2 \rfloor - 1$. Discard any radial cut containing a marked edge; since the radial cuts are edge-disjoint, at most $m$ cuts are discarded.

In each retained radial cut, link two cut edges whenever they lie in the same connected component of the even subgraph formed by a $Z$ row avoiding $F$. Each resulting equivalence class is an $X$ centralizer, since every connected even component crosses the cut an even number of times and $Z$ rows meeting $F$ avoid the cut. Let $a$ be the size of the class containing the first cycle crossing. If this class misses the second cycle crossing, odd pairing with the cycle implies $a \ge \delta$. Otherwise, at most $a - 1$ links connect the two crossings; every connected even component has diameter at most $2$ (its Euler tour has length at most $4$), so by isometry the inner endpoints of the two crossings lie at graph distance $\min(2q, l - 2q) \le 2(a - 1)$. In either case,
\begin{equation*}
a \ge \frac{1}{2}\min(2q, \delta - 2q).
\end{equation*}
The $j$th smallest value of $\min(2q, \delta - 2q)$ over $1 \le q \le \lfloor \delta/2 \rfloor - 1$ is at least $j$: for even $\delta$, the values are positive even integers of multiplicity at most two; for odd $\delta$, adjoining index $\lfloor \delta/2 \rfloor$ yields $1, \dots, \lfloor \delta/2 \rfloor$ once each. Deleting up to $m$ cuts can only increase the remaining order statistics. With $p \ge \lfloor \delta/2 \rfloor - 1 - m$ retained cuts, summing class sizes over disjoint cuts yields $N \ge p(p + 1)/4$. Therefore $\delta \le 2m + 4\sqrt{N} + 3 \le 9H + 6\sqrt{N}$, since $N \ge 3$.
\end{proof}

We remark that one may enlarge $F$ and use its actual marked-edge count $m$: in the nontrivial-cycle case only, any integer lower bound $d_0 \ge 3$ on nontrivial cycles and odd-pairing cut classes yields $d_0 \le 2m + 4\sqrt{N} + 3$ by the identical argument, while the complementary case gives cleaning onto $F$.

\begin{proof}[Proof of sublinear distance in Theorem~\ref{thm:w4}(b)]
\noindent\textit{Proof strategy.}---Combining the slice bound~\eqref{eq:b_radial} with the witness estimate~\eqref{eq:b_witness} bounds $d$ pointwise in terms of $n/t$, $\sqrt{n}$, and the running slack $s(t)$ for CSS codes, while an involution-paired history on the CSS double gives the analogous bound for arbitrary two-axis codes. Integrating against $dt/t$ over $[a, \sqrt{d}/2]$ produces both the linear-deficit CSS refinement~\eqref{eq:b_css_refined} and the explicit constants $12n$ and $13n$.

Combine~\eqref{eq:b_budget}, \eqref{eq:b_witness}, and~\eqref{eq:b_radial} in the CSS history of~\eqref{eq:b_strict}. For almost every $1 \le t < T$,
\begin{equation}
d \le \frac{18n}{t} + 6\sqrt{n} + 2t\,s(t)
  + \frac{4nt(1 + t)}{d}.
\label{eq:b_slice_css}
\end{equation}

For general two-axis codes, restart from the original CSS-doubled rows of Appendix~\ref{app:twoaxis_strict} and pair events under the involution exchanging the two qubit halves and swapping $X \leftrightarrow Z$. Twin pivot rows vanish at each other's pivot sites by within-row disjointness, preserving the second trigger. For twin singleton stabilizers, drop corresponding incident terms; the twin expansion uses the Pauli type absent from the first site and therefore survives unchanged. Process both steps of each twin pair before other ties; restrictions and price increments restore symmetry after each pair, and no logical record occurs before $T$ since $d' \ge d$.

Because cross entries vanish, within-pair ordering leaves all canonical lifts unchanged, so pivot systems, singleton lifts, and dual witnesses correspond under the involution. Using threshold $d$ on both sides yields $W_X = W_Z = W/2$ between paired batches. Applying the maximum in~\eqref{eq:b_witness} at length $2n$, with $H \le 4n/t$ and doubled slack $s'(t)$, gives
\begin{equation}
\begin{aligned}
d &\le \frac{36n}{t} + 6\sqrt{2n} + t\,s'(t)
   + \frac{4nt(1 + t)}{d}, \\
\int_0^T s'(t)\,dt &\le 4(n - kd),
\end{aligned}
\label{eq:b_doubling}
\end{equation}
where the integral bound comes from~\eqref{eq:b_potential} stopped at $T$.

For~\eqref{eq:b_slice_css} and~\eqref{eq:b_doubling}, respectively, take $(a, c, \Lambda) = (18, 1, \Delta_{\rm lin})$ and $(a, c, \Lambda) = (36, \sqrt{2}, n - kd)$. Put $b = \sqrt{d}/2$ and $x = b/a$. If $x \ge 1$, integrate against $dt/t$ over $[a, b]$. The slack term contributes at most $4\Lambda$ by~\eqref{eq:b_strict} or~\eqref{eq:b_doubling}. Since $d \le n$ and $(\ln x)/x \le 1/e$, we obtain
\begin{align*}
d\ln x &\le 4\Lambda
  + \left(1 + \frac{1}{2} + \frac{2}{\sqrt{d}}
  + \frac{3c}{ae}\right) n \\
  &\le 4\Lambda + \frac{5}{3} n.
\end{align*}
Here $6c\sqrt{n}\ln x \le (3cn/a)(\ln x)/x$, the final term in each slice bound integrates to at most $(1/2 + 2/\sqrt{d})n$, and $2/\sqrt{d} \le 1/a$. Using $\ln(2d) = 2\ln x + \ln(8a^2)$ gives
\begin{equation}
d\ln(2d) \le 8\Lambda + \frac{10}{3}n + d\ln(8a^2),
\label{eq:b_css_refined}
\end{equation}
which also holds trivially when $x < 1$. In particular, for CSS codes with $d \ge 3$ this yields $d\ln(2d) \le 8\Delta_{\rm lin} + \tfrac{10}{3}n + (\ln 2592)d$. Since $k \ge 1$, $\ln 2592 < 8$, and $\ln 10368 < 9.25$, the CSS and two-axis bounds are at most $(34/3)n < 12n$ and $(34/3 + 5/4)n < 13n$, respectively. For $d \le 2$, using $d \le n$ directly completes the proof of $d\ln(2d) \le 12n$ (CSS) and $d\ln(2d) \le 13n$ (two-axis).
\end{proof}

%% file: app_c_mixed.tex
\section{Mixed Check Weights, Hyperbolic Congruence Quotients, and the Weight-3 Barrier}
\label{app:mixed}

This appendix provides the complete proofs of Theorem~\ref{thm:rate_caps}, together with the companion bound on stabilizer bases containing arbitrarily heavy rows (Proposition~\ref{prop:heavy_rows}) and a self-contained proof of the weight-three distance barrier (Proposition~\ref{prop:w3_barrier}). Throughout, $S \subseteq V_n = \mathbb{F}_2^{2n}$ denotes an isotropic stabilizer subspace of rank $n - k$ with $k > 0$, a logical is a binary Pauli in $S^\perp \setminus S$, and a two-axis generating list uses at most two nonidentity Pauli axes per site (allowed to vary from site to site). For a generating list $\mathcal{A}$, we set
\begin{equation}
  \Delta = \sum_{A \in \mathcal{A}} (\operatorname{wt} A - 4)_+,
  \qquad
  \gamma = \tfrac{1}{2} + 3e^{-2},
\end{equation}
where $a_+ = \max(a,0)$ and all logarithms are natural unless a base is indicated.

\subsection{Two axes and the time of each deletion}
\label{app:mixed_twoaxis}

We first prove the mixed-weight product bound $(4k - \Delta)d \le 4n$ and the rate upper bound $k/n \le 1 - 4/w + 4/(wd)$ of Theorem~\ref{thm:rate_caps}(a) for any two-axis generating list or any generating list of a CSS space.

\noindent\textit{Proof strategy.}---We reduce the input list to an independent basis (pure for CSS input) without increasing $\Delta$ and track a linear-in-time potential $\Phi(t)$ combining per-axis lift prices $c_{iP}$ with column-degree deficits $(h_{iP}-2)t$. Whenever $4k > \Delta$, the negative drift of $\Phi$ forces a zero summand with $h_{iP} \in \{0,1\}$, allowing us to either exhibit a logical singleton of weight at most $2t$ or delete one row and one site while updating prices to preserve the logical-lifting invariant. Evaluating $\Phi$ at termination yields both the product bound and the finite-cap rate ceiling, with exact per-row and per-site deletion times tracking the remaining slack.

Extract an independent basis subset from the given generating list. For mixed CSS input, replace each basis row successively by a single pure component: both components belong to $S$, and at least one lies outside the span of the other current rows since their sum does. Supports only shrink, so the resulting pure basis has no greater excess $\Delta$.

Complete the local axes at each site $i$ to pairs $X,Z$. Let $h_{iP}$ count the current basis rows using axis $P \in \{X,Z\}$ at site $i$. Charge a Pauli $x$ the price $c_{iP}$, initially $1$, whenever $[x_i, P] = 1$. We maintain the invariant that every current logical lifts to an original logical of weight at most its total charge. Starting at $t = 0$, define the potential
\begin{equation}
  \Phi(t) = \sum_{i,P}\bigl(c_{iP} + (h_{iP} - 2)t\bigr).
\end{equation}
Between deletions there are $N - k$ rows on $N$ surviving sites, and we only restrict and discard rows, so
\begin{equation}
  \Phi'(t) = -4k + \sum_{A\text{ current}}(\operatorname{wt} A - 4) \le -4k + \Delta.
\end{equation}

Suppose $4k > \Delta$. Advance $t$ to the first zero summand of $\Phi$, resolving ties one at a time. At a zero summand we necessarily have $h_{iP} = 0$ or $1$. Write $Q$ for the complementary axis at site $i$.
\begin{itemize}
  \item If $h_{iP} = 0$, then $Q_i$ centralizes all current rows. If $Q_i$ is logical, its charge is $c_{iP} = 2t$, which lifts to an original logical of weight at most $2t$ and terminates the procedure. Otherwise $Q_i$ lies in the current stabilizer and spans the kernel of projection off site $i$ on $S$. Drop a row with coefficient $1$ in the expansion of $Q_i$ and project the remaining rows off site $i$. The projected basis commutes, and zero extension lifts logicals.
  \item If $h_{iP} = 1$, drop the unique row $A$ using $P$ at site $i$ and project the remaining rows off site $i$. Their factors at site $i$ are parallel to $Q$. Projection preserves commutation and independence because $Q_i$ anticommutes with $A$ and therefore cannot lie in the span of the other rows. A new logical $x$ lifts to $\bar{x} + [\bar{x}, A]Q_i$, where $\bar{x}$ is the zero extension of $x$. This lift centralizes the old basis, and membership in the old stabilizer would force coefficient $0$ on $A$ upon pairing with $Q_i$, contradicting nontriviality after projection.
\end{itemize}

Each deletion removes one row and one site. Add $t$ to the price $c_{jR}$ of each surviving incidence $(j,R)$ of the dropped row. This leaves every surviving summand of $\Phi$ unchanged and pays for any nonzero correction $Q_i$, which has charge $t$ (since $c_{iP} + (1 - 2)t = 0$) and requires an anticommuting surviving incidence with the dropped row. Deleted summands are nonnegative. Because $\Phi'$ stays strictly negative, another zero summand must occur, and the empty basis has logical singletons. Thus success occurs after at most $n - k$ deletions at some time $t_*$ satisfying
\begin{equation}
  d \le 2t_*,
  \qquad
  0 \le 2n - (4k - \Delta)t_*.
\end{equation}
This proves $(4k - \Delta)d \le 4n$, which is trivial when $4k \le \Delta$.

\paragraph*{Exact accounting.}
Let $s_A$ and $\tau_i$ denote the deletion times of row $A$ and site $i$, set equal to the observation time $t$ for survivors. On the initial selected basis, the last summand value at $(i,P)$ and its extension to full row deletion times are
\begin{align}
  \ell_{iP} &= 1 + \sum_{A : A_i = P} \min(s_A, \tau_i) - 2\tau_i, \\
  p_{iP} &= \ell_{iP} + \sum_{A : A_i = P} (s_A - \tau_i)_+.
\end{align}
One row leaves per deleted site, so $\sum_A s_A = \sum_i \tau_i - kt$. Summing $p_{iP}$ over all pairs $(i,P)$ yields
\begin{align}
  &2n - 4kt + \sum_A (\operatorname{wt} A - 4)s_A
  = \sum_{i,P} p_{iP} \nonumber\\
  &\quad = \Phi_{\mathrm{live}}
     + \sum_{i\text{ deleted},\,P} \ell_{iP}
     + \sum_{A,i : A_i \ne I} (s_A - \tau_i)_+
     \ge 0.
\end{align}
For $4k > \Delta$, evaluating at $t = t_*$ allows us to subtract from $4n$ in $(4k - \Delta)d \le 4n$ twice the nonnegative slack
\begin{equation}
  \sum_{\operatorname{wt} A < 4} (4 - \operatorname{wt} A)s_A
  + \sum_{\operatorname{wt} A > 4} (\operatorname{wt} A - 4)(t_* - s_A).
\end{equation}
For the exact subset of $h > 0$ input rows having weight strictly above four, the mean weight satisfies
\begin{equation}
  4 + \frac{\Delta}{h} \ge 4 + \frac{4k - 4n/d}{h}.
\end{equation}
For any larger subset $J$ containing those heavy rows, the lower bound on the mean weight over $J$ is
\begin{equation}
  4 + \frac{4k - 4n/d - \sum_{A \in J}(4 - \operatorname{wt} A)_+}{|J|}.
\end{equation}

For any check-weight cap $w \ge 4$, the selected basis of $n - k$ rows has excess $\Delta \le (w - 4)(n - k)$. Substituting this into $(4k - \Delta)d \le 4n$ yields
\begin{equation}
  \frac{k}{n} \le 1 - \frac{4}{w} + \frac{4}{wd}.
\end{equation}
At $w = 4$ this recovers $n \ge kd$. For a target distance $D$, taking $k$ planar surface-code patches of least odd side $L \ge D$ uses $kL^2 = \Theta(kD^2)$ qubits, leaving sharpness at growing $D$ open.

\subsection{Congruence quotients of the regular \texorpdfstring{$\{w,w\}$}{\{w,w\}} tiling}
\label{app:mixed_hyperbolic}

We now prove the achievability half of Theorem~\ref{thm:rate_caps}(a): for every fixed integer $w \ge 5$, there exist CSS codes of check weight $w$ (and qubit degree $4$) with $n \to \infty$, $k = n(1 - 4/w) + 2$, and $d = \Omega_w(\ln n)$. Consequently, the supremum of $\limsup k/n$ over code sequences with $d \to \infty$ in either the CSS or the two-axis class equals $1 - 4/w$.

\noindent\textit{Proof strategy.}---We realize the regular hyperbolic $\{w,w\}$ tiling via the Coxeter reflection group $\Gamma$ of a compact $(\pi/w, \pi/w, \pi/2)$ triangle in the hyperboloid model, where the simple reflections act over the ring of algebraic integers $\mathbb{Z}[2\cos(\pi/w)]$. Reducing modulo an integer modulus chosen to separate all short words produces finite-index, torsion-free, orientation-preserving normal subgroups $H_B$ whose compact surface quotients have injectivity radius $\Omega_w(\ln n)$. Placing qubits on edges with $X$ stars and $Z$ faces yields weight-$w$ CSS codes with $k = n(1 - 4/w) + 2$ and $d = \Omega_w(\ln n)$.

Set $c = \cos(\pi/w)$ and equip $\mathbb{R}^3$ with the symmetric bilinear form whose Gram matrix in the basis $e_1, e_2, e_3$ is
\begin{equation}
  G = \begin{pmatrix}
    1 & -c & 0 \\
    -c & 1 & -c \\
    0 & -c & 1
  \end{pmatrix}.
\end{equation}
Its leading principal minors $1$, $1 - c^2$, and $1 - 2c^2$ have signs $+,+,-$ for $w \ge 5$, giving signature $(2,1)$. Because $G^{-1}$ is entrywise negative, the negative dual basis vectors normalize to squared norm $-1$ on one sheet of the two-sheeted hyperboloid. They form the vertices of the compact hyperbolic triangle $\{v : (v, e_i) \le 0\}$ on that sheet, whose outward unit normals $e_i$ determine interior angles $\pi/w$, $\pi/w$, and $\pi/2$.

Let $\Gamma$ be generated by the reflections $r_i v = v - 2(v, e_i)e_i$ for $i \in \{1,2,3\}$. Glue a copy of the closed template triangle for each $g \in \Gamma$ along side $i$ to the copy for $gr_i$, matching identical boundary points. At a vertex of angle $\pi/a$, the two incident reflections generate a dihedral group of order $2a$ because their product rotates by $2\pi/a$; thus precisely $2a$ chambers surround each vertex. Mapping the copy labeled by $g$ via the isometry $g$ into the hyperbolic plane defines a local isometry everywhere, including at vertices. Inverse charts exist with a uniform positive radius by compactness of a single closed triangle and translation by $\Gamma$ to all copies. Consequently, paths lift uniquely from any chosen preimage by subdivision, and homotopies lift by subdividing their parameter square into rectangles mapping inside these charts. The map is surjective by path lifting and injective because the glued surface is connected while the hyperbolic plane is simply connected. Hence $\Gamma$ acts simply transitively on chambers while preserving the two distinct acute vertex labels. Take these two label classes as vertices and face centers, with the right angles at edge midpoints. Grouping chambers around face centers produces regular $w$-gons, $w$ meeting at each vertex, with four chambers per edge.

In this subsection, let $B$ denote an integer radius measured in chamber steps across sides. In the normal basis $\{e_1, e_2, e_3\}$, each reflection $r_i$ changes only coordinate $i$, replacing $v_i$ by
\begin{equation}
  -v_i + \lambda \sum_{|j - i| = 1} v_j,
  \qquad
  \lambda = 2\cos(\pi/w).
\end{equation}
Since $\lambda = \zeta + \zeta^{-1}$ for $\zeta = e^{\pi i/w}$, $\lambda$ is an algebraic integer. Its monic minimal polynomial of degree $r$ yields the integral power basis $1, \lambda, \dots, \lambda^{r-1}$ of the order $R = \mathbb{Z}[\lambda]$. Let $M_B$ be the largest absolute integer coefficient occurring in the expansion of $g - I$ over this basis among all $g \ne I$ of word length at most $B$. Reduce matrix entries modulo $mR$, where $m = \max(2, M_B + 1)$. The generators remain invertible modulo $mR$. Intersect the reduction kernel with the orientation-preserving subgroup of $\Gamma$ to obtain a normal subgroup $H_B$ of index at most $2m^{9r}$ containing no nontrivial element of word length at most $B$. Multiplication by each generator acts as a fixed integer matrix on the $9r$ basis coefficients, so $\ln m = O_w(B)$.

For any $1 \ne h \in H_B$, the chamber-step displacement at chamber $g$ equals the word length of $g^{-1}hg \in H_B$, which exceeds $B$. Choose $B > 8w$. Chambers incident to any given point lie within $2w$ steps of one another, so the action of $H_B$ is free. Local finiteness ensures proper discontinuity, and finite index gives a compact connected oriented quotient surface. Even closed vertex stars embed injectively: any two chambers in a star can be joined through the first face fan, the central vertex fan, and the last face fan, each requiring at most $2w$ steps, and an identification of two points would require at most $2w$ additional steps around the image point to reach the translated chamber, contradicting displacement exceeding $8w$. The same holds for closed faces and dual stars. Because the chamber ball of radius $\lfloor B/2 \rfloor$ injects, the number of edges $n = [\Gamma : H_B]/4$ diverges with $B$, and $\ln n = O_w(B)$.

Place one qubit on each edge, with $X$ checks on vertex stars and $Z$ checks on face boundaries. Every star check and face check overlap evenly, so they commute. Both primal and dual graphs are connected, so the incidence matrices each have rank $2n/w - 1$ (only constant vertex labelings have zero coboundary). Hence
\begin{equation}
  k = n - 2\left(\frac{2n}{w} - 1\right) = n\left(1 - \frac{4}{w}\right) + 2.
\end{equation}
A nontrivial pure logical is an even subgraph in the primal or dual graph. Decomposing it into simple cycles produces at least one simple cycle outside the boundary span. Its lift to the hyperbolic plane cannot close, because every simple polygon in the plane bounds the sum of its enclosed faces. A walk of length $l$ from a vertex to a distinct $H_B$-translate requires at most $2w$ chamber steps to select each outgoing edge, $1$ step to cross to the other endpoint, and at most $2w$ final steps to reach the translated starting chamber; hence
\begin{equation}
  B < (2w + 1)l + 2w.
\end{equation}
The same inequality holds in the dual graph. Since every mixed logical has a nontrivial pure component, we obtain $d = \Omega_w(\ln n)$. Dropping one dependent check per type gives a basis with excess $\Delta = (w - 4)(2(2n/w - 1)) = 4k - 2w$, which rules out any fixed increase of the coefficient $4$ multiplying $k$ in Theorem~\ref{thm:rate_caps}(a).

\paragraph*{Explicit finite realization at $w = 5$.}
As a concrete small quotient attaining the same formula $k = n/5 + 2$ at check weight $5$, consider the alternating group $A_5$ generated (under left composition $(u \circ v)(i) = u(v(i))$) by the two $5$-cycles $g = (0\,1\,2\,3\,4)$ and $h = (0\,1\,2\,4\,3)$, whose product $gh = (0\,2)(1\,3)$ is an involution. Interpreting the $60$ elements of $A_5$ as oriented darts paired into $30$ undirected edges via right multiplication by $gh$, the right orbits of $\langle g \rangle$ and $\langle h \rangle$ define $12$ weight-$5$ $X$ star checks and $12$ weight-$5$ $Z$ face checks, each set of rank $11$, realizing a regular $\{5,5\}$ map of genus $4$. This produces an explicit $[[30, 8, 3]]$ weight-$5$ CSS code (qubit degree $4$) with $k = 30/5 + 2 = 8$ and $d = 3$, certified directly in the accompanying deterministic verification script.

\subsection{Counting regions from paired commutators}
\label{app:mixed_regions}

To establish the unrestricted-axis mixed-weight bounds of Theorem~\ref{thm:rate_caps}(b) and Proposition~\ref{prop:heavy_rows}, we generalize the paired-commutator cycle-space inequality of Appendix~\ref{app:cycle} to arbitrary row weights via the signed degree deficit.

\noindent\textit{Proof strategy.}---We pair the local anticommutations of $m$ independent commuting rows into a loopless multigraph $G$ on mixed sites $I$ and relate the number of rows $m$ to the dimension $D$ of locally even edge selections. Decomposing the active subgraph at cut vertices into $2$-connected blocks and summing bidirectional $st$-ordering bounds confines positive deficit residuals to closed components, leaves, and star sites, yielding~\eqref{eq:c_regions}. We then establish the exact rank preservation and bounded-weight logical lift~\eqref{eq:c_lift} when deleting any such region.

Let $m$ independent commuting rows on $N$ sites have column degrees $h_i$ and signed deficit
\begin{equation}
  \sigma = 4m - \sum_{i=1}^{N} h_i.
\end{equation}
Let $I$ be the set of mixed sites (seeing at least two nonidentity axes) and $O$ the remaining sites. At each $i \in I$, form the complete multipartite graph $K_i$ on the incident rows partitioned by their Pauli axis at $i$, with $t_i$ edges. Global commutation forces each unordered pair of rows to occur evenly across all $K_i$. Pair the occurrences of each pair into edges between sites, labeled by that row pair, producing a loopless multigraph $G$ on $I$.

Consider subsets of edges of $G$ having even degree at every row vertex inside every $K_i$. Call an edge \emph{active} if some such selection contains it, and let $C_G$ count the connected components of $G$. In the active subgraph on active endpoints, call a component \emph{closed} if it has no incident inactive edge, and a \emph{leaf} if it has only one or two inactive incidences, all at a single site. Denote the counts of closed components and leaves by $C_c$ and $L$, and let $P$ count sites $i \in I$ at which $K_i$ is a star. We claim that
\begin{equation}
  2(N - m) + \sigma
  \le 2C_G + 2C_c + L + P + \sum_{i \in O}(4 - h_i).
  \label{eq:c_regions}
\end{equation}

To prove~\eqref{eq:c_regions}, map a row-coefficient vector $v \in \mathbb{F}_2^m$ to the bit $v_A + v_B$ on each edge of $G$ labeled $AB$. In the kernel of this map, coefficients agree at every mixed site and therefore along every connected component of $G$. Setting these $C_G$ component values to zero leaves independent combinations supported solely on $O$, whose dimension is at most $|O|$ by isotropy. At each $i \in I$, the image satisfies $t_i - h_i + 1$ independent local cycle equations—one for each edge outside a spanning tree of $K_i$—since edge differences sum to zero around cycles. A linear dependency among these local cycle bases is precisely a tuple of locally even subgraphs of the $K_i$ that agree on paired edges, i.e., a valid edge selection in $G$. Writing $D$ for the dimension of the selection space gives
\begin{equation}
  m \le C_G + |O| + \frac{1}{2}\sum_{i \in I} t_i - \sum_{i \in I}(t_i - h_i + 1) + D.
\end{equation}
Doubling this inequality and substituting $\sigma = 4m - \sum_I h_i - \sum_O h_i$ together with $N = |I| + |O|$ bounds the left-hand side of~\eqref{eq:c_regions} by
\begin{equation}
  2C_G + 2D + \sum_{i \in I}(h_i - t_i) + \sum_{i \in O}(4 - h_i).
\end{equation}

Split the active graph at its cut vertices into $2$-connected blocks $J$. Any valid selection restricts to a valid selection on either side of a split: for each row, summing its local parities over all other sites on one side cancels internal edges and forces even parity at the cut vertex. Hence the dimensions add ($D = \sum_J D_J$), and every edge remains active inside its block $J$. At any site $i \in J$, every edge of $K_i$ used by $J$ therefore lies on a local cycle. Decompose this local graph into $2$-connected pieces (discarding isolated vertices), giving $q_{iJ}$ pieces of total cycle-space dimension $\eta_{iJ}$; each piece is simple with minimum degree at least two and at least three vertices.

Construct an $st$-ordering of the sites of $J$ so that every interior site has both an earlier and a later neighbor: begin with two adjacent sites, observe that any remaining component of $J$ has at least two distinct already-ordered neighbors (otherwise a single neighbor would separate it), insert a path through the component connecting two such neighbors, and repeat. Expose edges incident to sites along this order. At each site $i$, the increase in selection dimension is bounded by the cycle dimension on edges connecting $i$ to later sites, because in the kernel of the preceding projection all earlier edge bits vanish. Repeat in the reverse order and add the two bounds. Coloring local edges at $i$ by whether they go to earlier or later neighbors yields two monochromatic cycle spaces with disjoint supports. At an interior site with a single local $2$-connected piece ($q_{iJ} = 1$), these two spaces together miss at least one dimension: there exist two adjacent local edges of opposite colors, and deleting their common row vertex leaves the piece connected, producing a local cycle with odd degree in each color at that vertex. When $q_{iJ} \ge 2$ the full cycle dimension $\eta_{iJ}$ suffices, and the two extreme sites of the ordering contribute at most one extra unit each. Thus
\begin{equation}
  2D_J \le 2 + \sum_{i \in J}(\eta_{iJ} + q_{iJ} - 2).
\end{equation}
Each cut-vertex split preserves the sum of block sizes minus one per block, so $\sum_J(|V(J)| - 1) = |I_*| - C_*$, where $I_*$ is the set of active sites and $C_*$ is the number of active components. Summing over all blocks $J$ yields
\begin{equation}
  2D \le 2C_* + \sum_{i \in I_*}(\eta_i + q_i - 2),
\end{equation}
where $\eta_i$ and $q_i$ denote sums over blocks containing $i$.

At any active site $i \in I_*$, let $b_i$ count its inactive incidences and let $p_j$ be the vertex counts of its local $2$-connected pieces (across all incident blocks). Counting edges gives
\begin{equation}
  \lambda_i := t_i - h_i - \eta_i - q_i + 2
  = b_i + \sum_j (p_j - 2) - h_i + 2 \ge \frac{b_i}{2}.
\end{equation}
Indeed, repeatedly merging any two local pieces that share at least two vertices (retaining their assigned edges) can only decrease $\sum_j (p_j - 2)$. Fix one resulting vertex set $W$. Every outside vertex $u \notin W$ has at least two neighbors in $W$ inside $K_i$: if $W$ contains a vertex of $u$'s own Pauli axis, that vertex has minimum degree at least two in its piece, hence at least two neighbors of other axes inside $W$, which are also opponents of $u$; otherwise every vertex of $W$ is an opponent of $u$ and $|W| \ge 3$. Any other merged set $A \ne W$ intersects $W$ in at most one vertex and thus accounts for at most $|A| - 1 \le 2(|A| - 2)$ assigned crossing edges to $W$ by simplicity. Of the at least $2(h_i - |W|)$ crossing edges between $W$ and outside vertices, at most $b_i$ are inactive, giving $2(h_i - |W|) \le b_i + 2\sum_{A \ne W}(|A| - 2)$ and establishing $\lambda_i \ge b_i/2$.

On any active component $U$, the residual $2 - \sum_{i \in U} \lambda_i$ can be positive only when $\sum_{i \in U} b_i \le 2$, i.e., for a closed component ($b_i \equiv 0$, residual at most $2$) or a leaf (residual at most $1$ by integrality, noting that two inactive edges at distinct sites give $\lambda_i \ge 1$ at each site by integrality). At any non-active site $i \in I \setminus I_*$, $h_i - t_i > 0$ holds only when $K_i$ is a tree, necessarily a complete bipartite star, contributing $1$. This proves~\eqref{eq:c_regions}. Moreover, closed components, leaves, and star sites are pairwise disjoint.

\paragraph*{Deleting a region.}
Now let all $m = N - k$ rows form a basis of the current stabilizer $S$, and let $U$ be a whole component of $G$, a singleton in $O$, a leaf, or a singleton star. Only paired edges crossing out of $U$ contribute to the graph of odd row commutators restricted to $U$. This graph is empty in the first two cases, and for a leaf there are at most two crossing labels, distinct at its attachment site. Hence the nonisolated part of this restricted commutator graph always consists of $a \le 2$ vertex-disjoint stars. Choose a center $A_j$ and one neighbor $B_j$ in each star.

Suppose every centralizer supported on $U$ is already a stabilizer. Drop the centers $A_j$, project the remaining rows off $U$, and extract an independent basis subset. To verify the projected rank, put $V = S|_U$ and $u = |U|$. In the local symplectic space on $U$, the orthogonal $V^\perp$ consists precisely of stabilizers supported on $U$, so $V^\perp \subseteq V$. The restricted Gram matrix on the basis rows has rank $2a$ (each disjoint star contributing rank $2$) and pulls back the local symplectic form along the surjection onto $V$, so $\dim V - \dim V^\perp = 2a$ and $\dim V^\perp = u - a$. Every stabilizer supported on $U$ has coefficient $0$ on every center $A_j$ by local pairing with $B_j$. Therefore the projected noncenters commute and have rank $m - a - (u - a) = m - u$, preserving $k$. Any projected logical $y$ lifts to
\begin{equation}
  \bar{y} + \sum_{j=1}^{a} [\bar{y}, A_j]\,(B_j|_U),
  \label{eq:c_lift}
\end{equation}
where $\bar{y}$ denotes zero extension. The neighbor restrictions $B_j|_U$ pair with the centers $A_j$ by the identity matrix and annihilate all noncenters. If the lift~\eqref{eq:c_lift} belonged to the old stabilizer, pairing its restriction to $U$ with the neighbors $B_j|_U$ would again force zero coefficients on all centers $A_j$, contradicting nontriviality of the projected class $y$.

\subsection{The two branches for unrestricted axes}
\label{app:mixed_branches}

We next prove Theorem~\ref{thm:rate_caps}(b), establishing the two-branch distance bound~\eqref{eq:c_branches} and the universal excess inequality $(2k - \Delta)\ln d \le 2\gamma(n - \Delta/2)$ whenever $\Delta < 2k$.

\noindent\textit{Proof strategy.}---Using the full current basis without frozen sites, we run a continuous-time charging process on $0 \le t < d/4$ that assigns smaller degree threshold $a_i = 3$ to the $B$ three-axis sites and $a_i = 4$ to two-axis sites. Deleting low-cost components, singletons in $O$, leaves, and singleton stars keeps the potential $Q(t)$ nonnegative with downward jumps, while~\eqref{eq:c_regions} lower-bounds the total charge $T$ in terms of $\alpha = 2k - \Delta$. Integrating $-(Q/t)' = T/t^2$ yields both branches in $B$, and maximizing over $B$ using $n \ge 2k - \Delta/2$ gives the logarithmic bound.

Maintain the full current basis with no frozen sites, marking the $B$ original three-axis sites until deleted. At site $i$, set $a_i = 3$ if $i$ is marked and $a_i = 4$ otherwise. For each axis $P$, let $f_{iP}$ sum the times at which incidences carrying Pauli factor $P$ were lost at site $i$. Define the local charge functional and its upper bound
\begin{equation}
  \chi_i(x) = \mathbf{1}_{x_i \ne I} + \sum_P f_{iP}[x_i, P],
  \qquad
  c_i = a_i - 2 + \sum_P f_{iP}.
\end{equation}
Because each indicator contributes as a nonnegative integer, the charges $\chi_i$ are subadditive. Set $T_U = \sum_{i \in U} c_i$, $T = \sum_i c_i$, and
\begin{equation}
  Q(t) = \sum_i \bigl(c_i + (h_i - a_i)t\bigr).
\end{equation}

Run time over $0 \le t < d/4$. Repeatedly delete whole components of $G$ or singletons in $O$ with $T_U < d$, leaves with $T_U \le t$, and singleton stars with $c_i < d$ that admit a correcting neighbor of charge at most $t$. Recompute $G$ and its regions after each deletion. At every surviving site, record time $t$ in $f_{iP}$ for each lost incidence with factor $P$, including incidences lost during basis extraction.

Inductively, every current logical $x$ lifts to an original logical of weight at most $\sum_i \chi_i(x)$ (initially its weight). Hence $T_U < d$ excludes any logical supported on $U$, justifying deletion by Subsection~\ref{app:mixed_regions}. Each nonzero correction in~\eqref{eq:c_lift} costs at most $t$ and has a surviving site witnessing anticommutation with the discarded center $A_j$; discarding $A_j$ adds $t$ to $f_{iP}$ at that surviving witness, even if two witnesses coincide. When no center is discarded, the lift is free.

Every surviving summand of $Q$ is unchanged upon deletion. A zero summand at $i \in O$ forces $c_i \le 4t < d$. A zero summand at a marked mixed site requires $h_i = 2$ and $c_i = t$. At an unmarked mixed site, a zero summand gives either $h_i = 3, c_i = t$ or $h_i = 2, c_i = 2t$. Every such mixed site is a star; in the last case, because only two axes ever occurred at $i$, the charges of the two possible correcting neighbors sum to $c_i$, so the cheaper neighbor has charge at most $t$. Hence any zero summand enables an immediate deletion. Between deletions, strict inequalities remain constant and time thresholds are attained; resolving ties at fixed time requires at most $n$ deletions overall, keeping $Q \ge 0$ with only downward jumps.

Write $\sigma = s_t - \Delta_t$ using the current sums of positive deficits and excesses. Restrictions and deletions ensure $\Delta_t \le \Delta$. With $B_t \le B$ marked sites remaining, at smooth times we have
\begin{equation}
  Q' = B_t - 4k - s_t + \Delta_t,
  \qquad
  \left(\frac{Q}{t}\right)' = -\frac{T}{t^2},
\end{equation}
and hence
\begin{equation}
  0 \le Q(t) \le 2n - B + (B + \Delta - 4k)t.
\end{equation}
After all eligible deletions have been performed, every component of $G$ (including every closed component) has charge at least $d$, every leaf and star site has charge strictly greater than $t$, and every site of $O$ has charge at least $d$. Paying $2C_G$ at rate $2/d$ on mixed sites, the disjoint terms $2C_c, L, P$ at rate at most $1/t$, and noting $4/d \le 2/d + 1/t$ on $O$, inequality~\eqref{eq:c_regions} yields
\begin{equation}
  \left(\frac{2}{d} + \frac{1}{t}\right) T \ge 2k + s_t - \Delta_t \ge \alpha := 2k - \Delta.
\end{equation}
Integrating $-(Q/t)' \ge \alpha d / [t(d + 2t)]$ from any $v \in (0, d/4)$ to the left limit at $d/4$, including nonnegative contributions from downward jumps of $Q$, gives
\begin{equation}
  \alpha \ln\frac{d + 2v}{6v}
  \le \frac{Q(v)}{v}
  \le \frac{2n - B}{v} + B + \Delta - 4k.
\end{equation}
We therefore obtain, whenever $\Delta < 2k$,
\begin{equation}
  d \le
  \begin{cases}
    \displaystyle \frac{4(2n - B)}{4k - \Delta - B}, & B \le 2k, \\[8pt]
    \displaystyle \frac{2n - B}{2k - \Delta}
    \left(6\exp\frac{B - 2k}{2k - \Delta} - 2\right), & B \ge 2k.
  \end{cases}
  \label{eq:c_branches}
\end{equation}
Indeed, for $B \le 2k$ the affine upper bound $0 \le Q(d/4-) \le 2n - B + (B + \Delta - 4k)(d/4)$ directly gives the first branch of~\eqref{eq:c_branches}. For $B \ge 2k$, choose $v = (2n - B)/\alpha$ whenever $4v < d$ to obtain $\ln((d + 2v)/(6v)) \le (B - 2k)/\alpha$, which rearranges to the second branch; when $4v \ge d$, the parenthetical factor in~\eqref{eq:c_branches} is at least $4$, giving $d \le 4v$ and hence the same bound.

For the logarithmic inequality, the case $d = 1$ is immediate, so assume $d \ge 2$, which rules out empty columns. Strip all one-axis sites for this estimate alone: their singleton axes stabilize, so clearing them preserves $k$ and $d$. Each of the $N'$ remaining sites sees at least two independent directions even after basis selection, so
\begin{equation}
  2N' \le 4(N' - k) + \Delta,
  \qquad
  n \ge N' \ge 2k - \frac{\Delta}{2}.
\end{equation}
Equality holds for $S = \langle X^{\otimes 6}, Z^{\otimes 6} \rangle$, a $[[6,4,2]]$ code with $\Delta = 4$ (singletons are detected and $X_1X_2$ is logical); in particular, $n \ge 2k$ fails in general.

Now set $\kappa = k - \Delta/2 > 0$, $x = (n - \Delta/2)/\kappa$, and $y = (B - \Delta)/\kappa$, so that $x \ge 2$ and $y \le x$. In these variables the two branches of~\eqref{eq:c_branches} become $4(2x - y)/(4 - y)$ (for $y \le 2$) and $(x - y/2)(6e^{y/2 - 1} - 2)$ (for $y \ge 2$). They agree at $y = 2$, and their derivatives with respect to $y$ are $8(x - 2)/(4 - y)^2$ and $3e^{y/2 - 1}(x - y/2 - 1) + 1$, both nonnegative throughout their respective domains. Evaluating at $y = x$ yields
\begin{equation}
  d \le x\bigl(3e^{x/2 - 1} - 1\bigr),
  \qquad
  \ln d \le \frac{x}{2} + \ln(3x) - 1 \le \gamma x,
\end{equation}
since $(\ln(3x) - 1)/x$ achieves its maximum $3e^{-2}$ at $x = e^2/3$. Substituting $x = (n - \Delta/2)/(k - \Delta/2)$ proves $(2k - \Delta)\ln d \le 2\gamma(n - \Delta/2)$.

\subsection{Counting arbitrarily heavy rows}
\label{app:mixed_heavy}

Even when a small number of checks have unbounded weight, the remaining weight-four structure tightly caps the code distance at positive rate.

\begin{proposition}[Arbitrarily heavy rows]
\label{prop:heavy_rows}
Suppose an independent basis of a stabilizer code $S$ has exactly $h$ rows of weight strictly greater than four, with arbitrary weights on those rows. Set $K = k + h$, $s = 2h + 1$, and $b = \exp(2n/K)$. Then
\begin{equation}
  d \le 2s\frac{n}{K}b,
  \qquad
  sb \le \frac{K}{4} \implies d \le sb.
\end{equation}
In particular, $d = O(h + 1)$ whenever $k/n$ is bounded away from zero. Conversely, there exist stabilizer codes with $k/n \to 1$, $h = O((\ln n)^2) = o(k)$, and $d = \Omega(\ln n)$.
\end{proposition}

\begin{proof}
\noindent\textit{Proof strategy.}---We first establish a frozen-support logarithmic bound~\eqref{eq:c_frozen} for a weight-four basis supplemented by arbitrary extra rows supported on a frozen set $F$ of size $f$. Deleting the $h$ heavy rows from $S$ leaves a pure weight-four stabilizer $S_0$ of logical dimension $K = k + h$; iteratively adjoining short mutually commuting logicals of $S_0$ and freezing their union produces $s = 2h + 1$ independent light logicals, from which linear algebra extracts a nontrivial logical of $S$ of weight at most $sb$. A random isotropic subspace of rank $\lceil 3(\log_2 n)^2 \rceil$ gives the converse family.

\paragraph*{A bound with frozen support.}
Suppose a full independent basis of a stabilizer code consists of $m$ displayed rows of weight at most four together with $j$ additional rows supported on a fixed set $F$ of $f$ sites. At length $N$, put $p = N - m - 2f > 0$. For initial length $n$ and code distance $\ell$, we claim that
\begin{equation}
  p \ln \ell \le n.
  \label{eq:c_frozen}
\end{equation}
Apply~\eqref{eq:c_regions} to the displayed rows alone, allowing deletions only of regions $U$ disjoint from $F$. Correctability and the lift formula~\eqref{eq:c_lift} use the full stabilizer: because the $j$ additional rows restrict to zero on $U$, the exact same rank and lifting argument applies while retaining all $j$ additional rows during basis extraction. Both $N$ and $m$ decrease by $|U|$, preserving $p$.

Assign every occupied site charge $c_i$, initially $1$, adding $t$ for each lost displayed incidence (including on $F$). For $0 \le t < \ell/3$, delete eligible whole components and singletons in $O$ with $T_U < \ell$, and eligible leaves and stars with $T_U \le t$. As in Subsection~\ref{app:mixed_branches},~\eqref{eq:c_lift} maintains the lift-weight invariant. Consider
\begin{equation}
  Q(t) = \sum_i \bigl[c_i + (h_i - 3\mathbf{1}_{i \notin F})t\bigr].
\end{equation}
Frozen summands remain positive. A zero summand at a free site $i \notin F$ enables deletion, since on $O$ it implies $c_i \le 3t < \ell$, while on $I$ it forces a degree-two star with $c_i = t$. Hence $Q \ge 0$ with only downward jumps, and at smooth times (with $\sigma \ge 0$ for the displayed rows),
\begin{equation}
  Q' = N - 4(N - m) + 3f - \sigma \le n - 4p,
  \qquad
  \left(\frac{Q}{t}\right)' = -\frac{T}{t^2}.
\end{equation}
Each frozen mixed site obstructs at most one full component of $G$ and one additional disjoint region among closed components, leaves, and stars, losing at most $4$ units in~\eqref{eq:c_regions}; on $O$, the loss is likewise at most $4$ per frozen site. Paying the remaining unobstructed terms as before yields
\begin{equation}
  \left(\frac{2}{\ell} + \frac{1}{t}\right) T \ge 2(N - m) - 4f = 2p.
\end{equation}
Using $Q(0) \le n$ and integrating from $v \in (0, \ell/3)$ to $\ell/3-$ gives
\begin{equation}
  2p \ln\frac{\ell + 2v}{5v} \le \frac{n}{v} + n - 4p.
\end{equation}
Set $x = n/p$. If $\ell > 3x/2$, choose $v = x/2$ to obtain $\ln \ell \le x/2 + \ln(5x/2) - 1 \le (1/2 + 5/(2e^2))x \le x$. Otherwise $\ln \ell \le \ln(3x/2) \le 3x/(2e) \le x$. Both cases yield~\eqref{eq:c_frozen}.

\paragraph*{Extracting a short logical.}
Remove the $h$ heavy rows from $S$, leaving a stabilizer $S_0$ of rank $n - K$ generated in weight at most four. Suppose first that $sb \le K/4$. We inductively construct $s$ mutually commuting logicals of $S_0$, independent modulo $S_0$, each of weight at most $b$: after $j < s$ such words have been chosen, adjoin them to $S_0$ and freeze their union $F_j$ of size $f_j \le jb$. The enlarged code encodes $K - j > 0$ qubits, and its frozen-support parameter satisfies
\begin{equation}
  p = (K - j) + j - 2f_j = K - 2f_j \ge \frac{K}{2}.
\end{equation}
By~\eqref{eq:c_frozen}, the enlarged code has a logical of weight at most $\exp(n/p) \le \exp(2n/K) = b$, completing the induction. Among the resulting $s = 2h + 1$ words, the subspace of combinations commuting with the $h$ original heavy rows has dimension at least $s - h = h + 1$ modulo $S_0$, and therefore cannot lie entirely in $S/S_0$ (which has dimension $h$). Any combination outside $S/S_0$ is a logical of $S$ of weight at most $sb$.

If instead $sb > K/4$, then $2s(n/K)b > n/2$. For $k \ge 2$, we have $d \le n/2$: indeed, if $d > n/2$, take two disjoint sets of size $\lfloor n/2 \rfloor$; on either set, $S$ and $S^\perp$ have identical restrictions because their local orthogonals coincide by correctability, allowing every logical class to be cleared on either set. Choosing a system of representatives of $S^\perp/S$ cleared on the first set and a second system cleared on the other forces their symplectic pairing to factor through at most one remaining site, contradicting rank $2k > 2$. For $k = 1$, we have $s = 2h + 1 \ge 1 + h = K$ and $b \ge 1$, so $2s(n/K)b \ge 2n \ge d$.

\paragraph*{Vanishing fraction of heavy rows.}
Set $m = \lceil 3(\log_2 n)^2 \rceil$ and $t = \lfloor \log_2 n \rfloor$, and let $S$ be a uniformly random symplectic image of a fixed isotropic $m$-dimensional subspace of $V_n$. All nonzero vectors in $V_n$ are equivalent under symplectic basis extension, so each lies in $S^\perp$ with probability $(2^{2n - m} - 1)/(2^{2n} - 1) < 2^{-m}$. By the union bound, the probability that $S^\perp$ contains any nonzero vector of weight at most $t$ is at most
\begin{equation}
  2^{-m}\sum_{i=1}^{t} 3^i \binom{n}{i}
  \le 2^{-m}\, t(3n)^t = o(1).
\end{equation}
Because $S \subset S^\perp$, there exist stabilizer codes with $h = m = O((\ln n)^2)$, $k = n - m$, and $d > t = \Omega(\ln n)$.
\end{proof}

\subsection{Rate bound for unrestricted Pauli checks}
\label{app:mixed_unrestricted}

We now prove Theorem~\ref{thm:rate_caps}(c), establishing the general-Pauli rate ceiling $1 - (3 + 3/C)/w$ for arbitrary Pauli checks of weight at most $w \ge 5$ (specializing to $7/25$ at $w = 5$).

\noindent\textit{Proof strategy.}---Fixing $\beta = wk - (w - 3 - 3/C)n > 0$, we assign dynamic lift prices $c_i$ to sites, partition sites into cheap ($c_i \le L = 5T/\beta$) and expensive ($b_0 < T/L$), and exhaust single-axis pivots, pair compressions, safe triple compressions, and $18$-site logical tests. In any irreducible state, every cheap degree-three three-axis ``source'' exports three anticommuting pairs to external target columns; a tight tripartite case analysis bounds the assigned pair count $p_q$ at every target column in terms of $C$, forcing $\beta \le 5b_0 < \beta$ and thereby guaranteeing progress until a logical of weight $O((n/\beta)\exp(5(w-1)n/\beta))$ is found.

Put $C = 5$ for $w = 5$ and $C = w + 1$ for $w \ge 6$, and fix the original excess rate parameter $\beta = wk - (w - 3 - 3/C)n > 0$. Maintain an independent basis of row weight at most $w$ on $N$ sites together with prices $c_i$, initially $1$, preserving the invariant that every current logical lifts to an original logical of weight at most its price sum. Put $T = \sum_i c_i$ and $L = 5T/\beta$. Call a site \emph{cheap} if $c_i \le L$ and \emph{expensive} otherwise; the count $b_0$ of expensive sites satisfies $b_0 < T/L$.

\paragraph*{Reductions.}
At any cheap column with all but at most one nonzero entry on a common Pauli axis, apply the singleton or pivot reduction of Subsection~\ref{app:mixed_twoaxis}: with one exceptional row, the common axis anticommutes with that row and the identical lift works while adding the deleted price to the surviving sites of the exceptional row; with no exception, the centralizing singleton is either logical or strips off. Thus the only remaining cheap columns of degree at most three have degree three with all three Pauli axes distinct. Call these columns \emph{sources}.

Test for logicals supported on subsets of up to $18$ cheap sites. Whenever a nontrivial stabilizer is found on a cheap pair or triple $D$, rotate its factors to $Z$, apply CNOT gates from $D \setminus \{q\}$ into a chosen site $q \in D$, and erase site $q$. On every check, the transformed Pauli coordinates satisfy
\begin{equation}
  \begin{aligned}
    x'_q &= x_q + \sum_{i \in D \setminus \{q\}} x_i = 0,
    & z'_q &= z_q, \\
    x'_i &= x_i,
    & z'_i &= z_i + z_q
  \end{aligned}
\end{equation}
for all $i \in D \setminus \{q\}$. The chosen stabilizer becomes $Z_q$, which spans the projection kernel because every check has $x'_q = 0$. Its basis expansion coefficients give the unique nonzero relation among the projected rows, so omitting any projected row with coefficient $1$ preserves an independent basis and $k$. Zero extension followed by inverse conjugation lifts logicals, adding site $q$ only if another site of $D$ is occupied; adding $c_q$ to every other price in $D$ maintains the lift invariant.

Pair compression never increases row weight. For a triple $D$, weight growth requires a row whose restriction to $D$ is a lone $Z_q$ (since $Y_q$ requires another transverse factor in $D$ by parity). We execute triple compression only if no row can grow or if the unique row capable of growing has coefficient $1$ in the stabilizer expansion and can therefore be omitted.

\paragraph*{Counting pairs.}
Assume no logical test succeeds and no allowed reduction applies. At a source, a singleton on the third row's axis has syndrome consisting of the other two rows. Two sources sharing two rows would yield a two-site centralizer (already tested or compressed), so distinct sources share at most one row. Each of the three row pairs at a source must anticommute again at some other column; assign the pair to one such column, necessarily outside the sources. At any target column $q$ of degree $a$, the assigned pairs form a simple tripartite graph on the incident rows grouped by their Pauli axes at $q$. We claim that its edge count $p_q$ satisfies
\begin{equation}
  p_q \le 2 + C(a - 4)_+ + 3\mathbf{1}_{q\text{ expensive}}.
  \label{eq:c_pair_bound}
\end{equation}

Consider cheap targets first. At degree $a = 4$, the only non-reducible axis-group partitions are $(2,2)$ and $(2,1,1)$.
\begin{itemize}
  \item For $(2,2)$, two vertex-disjoint assigned edges come from distinct sources. Their two source singletons together with the missing third axis at $q$ have zero syndrome. All four target rows are transverse to that missing axis, so no row can grow under triple compression if this centralizer is a stabilizer. Hence no matching of size two occurs, leaving $p_q \le 2$.
  \item For $(2,1,1)$, label the axis groups $\{A, A'\}$, $\{B\}$, and $\{D\}$. No source can contain both $B$ and $D$, because their syndrome occurs on the double group's axis at $q$. Having three edges forces $AB$ and $AD$ after relabeling; their sources are distinct, and the two source singletons together with the double group's axis at $q$ centralize. In a stabilizer expansion $r$, the prescribed third axis at each source forces equal coefficients on the named pair, so $r_A = r_B = r_D$. Since the three Pauli axes sum to zero, their contributions cancel at $q$, forcing $r_{A'} = 1$. Only $A'$ can grow (since $A$ meets both sources), so we omit $A'$ and compress.
\end{itemize}

At degree $a = 5$ for a cheap target, only partition $(2,2,1)$ permits eight cross pairs. Label the groups $\{A, A'\}$, $\{B, B'\}$, and $\{D\}$. If all four pairs between the two double groups occur, combine the source singletons for $AB$ and $A'B'$ with the axis of $D$ at $q$; the syndrome vanishes. In a stabilizer expansion, write $u = r_A = r_B$ and $v = r_{A'} = r_{B'}$. If $u \ne v$, the cross pairs $AB'$ and $A'B$ must come from the same two selected sources, because at every other source the zero factor forces all three incident row coefficients equal. Both cross pairs cannot lie in a single triple, and placing one in each makes the two triples share two rows, a contradiction. Hence $u = v$, forcing $r_D = 1$ at $q$. Only $D$ can grow and it can be omitted; thus $p_q \le 7$.

For all targets (cheap or expensive),
\begin{equation}
  p_q \le \min\bigl\{\lfloor a^2/3 \rfloor,\; (w - 1)a\bigr\}.
\end{equation}
Indeed, with group sizes $a_j$, the cross-pair count is $(a^2 - \sum_j a_j^2)/2 \le a^2/3$; meanwhile each of the $a$ incident rows has at most $w - 1$ other occurrences, contributing at most two assigned edges each, and every edge has two endpoints. For $w \ge 6$, convexity yields $a^2/3 \le 2 + (w + 1)(a - 4)$ on $[5, 3(w - 1)]$, with endpoint margins $w + 3 - 25/3 > 0$ and $2w - 8 > 0$, while $(w - 1)a$ suffices for $a > 3(w - 1)$. For $w = 5$, the minimum is at most $5a - 18$ for $6 \le a \le 9$ and for $a \ge 18$. Expensive columns of degree $a \le 5$ satisfy~\eqref{eq:c_pair_bound} directly.

It remains to verify~\eqref{eq:c_pair_bound} for $w = 5$ and $10 \le a \le 17$. Let $t$ count sources whose three rows all occur at $q$ (regardless of assignments) and let $s$ count assigned edges arriving from other sources. Every other contributing source uses two incidences at $q$ and supplies only one edge, so
\begin{equation}
  p_q \le 3t + s,
  \qquad
  3t + 2s \le 4a,
  \qquad
  p_q \le 2a + \frac{3t}{2}.
\end{equation}
On any tested set $D$ of at most $18$ cheap sites, put $V = S|_D$. Absent a logical on $D$, every vector in the local orthogonal $V^\perp$ extends by zero to a stabilizer, so $V^\perp \subseteq V$ and $\dim V \ge |D|$.
\begin{itemize}
  \item For cheap $q$, test $q$ together with $\min(t, a)$ of the counted sources (at most $18$ sites since $a \le 17$). Only the $a$ rows incident to $q$ restrict nontrivially, so $t \le a - 1$. If $t = a - 1$, equality forces $V = V^\perp$ and those $a$ restrictions form a basis of $V$. Then $s = 0$: for an outside source sending a pair $ij$, extending the restriction of row $i$ alone by zero would yield a stabilizer whose expansion has $r_i = 1, r_j = 0$ by basis independence, impossible at that outside source. Hence $p_q \le 3(a - 1) \le 5a - 18$. If $t \le a - 2$, then $p_q \le 7a/2 - 3 \le 5a - 18$.
  \item For expensive $q$, test only the counted sources (at most $18$ sites for $a + 1 \le 18$). Any $a + 1$ counted sources have restriction rank at most $a$, forcing a cheap logical. Thus $t \le a$ and $p_q \le 7a/2 \le 5a - 15$.
\end{itemize}
This completes the proof of~\eqref{eq:c_pair_bound}.

\paragraph*{Summation.}
Let $r$ count the sources and put $E = \sum_i (h_i - 4)_+$. Counting source assignments via~\eqref{eq:c_pair_bound} and total incidences gives
\begin{align}
  3r &\le 2(N - r) + CE + 3b_0, \\
  w(N - k) &\ge 4N - r + E - 4b_0.
\end{align}
Since $C \ge 5$ and $r \le N$, the first inequality implies $r - E \le (1 - 3/C)N + (3/C)b_0$, and combining with the second gives
\begin{equation}
  wk \le \left(w - 3 - \frac{3}{C}\right)N + \left(4 + \frac{3}{C}\right)b_0.
\end{equation}
Using $N \le n$ and $4 + 3/C \le 5$, we obtain $\beta \le 5b_0 < 5T/L = \beta$, a contradiction.

Progress is therefore guaranteed at every step. Each deletion increases the total price by at most $(w - 1)L$, giving $T' \le (1 + 5(w - 1)/\beta)T$, and termination by a logical test costs at most $18L$. After at most $n$ deletions, setting $x = n/\beta \ge 1/4$ yields
\begin{equation}
  d \le 90x \exp\bigl(5(w - 1)x\bigr).
\end{equation}
Because $\ln(90x) \le 15x$ at $x = 1/4$ and its derivative $1/x$ is at most $4$ thereafter, $\ln d \le (5w + 10)n/\beta$, proving Theorem~\ref{thm:rate_caps}(c). For $d > 1$, either sign of $\beta$ gives
\begin{equation}
  \frac{k}{n} \le 1 - \frac{3 + 3/C}{w} + \frac{5w + 10}{w \ln d},
  \label{eq:c_pauli5}
\end{equation}
which at $w = 5$ evaluates to $k/n \le 7/25 + 7/\ln d$.

\paragraph*{Bit complexity.}
In this procedure, each surviving price receives at most one copy of $c_q$ per step, so $\max_i c'_i \le 2\max_i c_i$ and $T \le n2^n$; thresholds use exact rational comparison with the supplied $w$. Likewise, in Subsection~\ref{app:mixed_twoaxis}, the maximum slot price at most doubles at each step because $t \le \max c_{iP}$, so after $j$ deletions a common denominator $2^j$ suffices (with one additional factor of $2$ for the next root). Both procedures therefore run with polynomial bit length and binary rank tests (cf.\ Proposition~\ref{prop:witness}).

\subsection{The weight-three barrier}
\label{app:mixed_w3}

Finally, we record the exact weight-three distance cap of Theorem~\ref{thm:rate_caps}(d), proved by Wang \emph{et al.}~\cite{Wang2026} (with complementary weight-three rate and complexity results in Ref.~\cite{Wei2026}), together with a short self-contained proof for completeness.

\begin{proposition}[Weight-three barrier]
\label{prop:w3_barrier}
Any binary stabilizer code with $k > 0$ and Pauli check weights at most three satisfies $d \le 2$. Equality holds in both the CSS and general Pauli classes.
\end{proposition}

\begin{proof}
\noindent\textit{Proof strategy.}---Assuming a minimum-length counterexample with $d \ge 3$, pair compression eliminates all weight-two centralizers and forces every check in an extracted basis to have weight three and every site to see at least two axes. Average degree below three supplies a degree-two site whose two checks fix a rigid local neighborhood on sites $1$--$4$; exhaustive commutation analysis of the remaining axes at site $2$ forces a closed $5$- or $6$-site subset supporting full stabilizer rank, allowing projection to a strictly shorter counterexample.

Take a counterexample with $d \ge 3$ of minimum length $n$. No nonempty set of $u$ sites can support $u$ independent stabilizers: their span would be maximal isotropic on those $u$ sites, allowing every check to be cleared there so that projecting the given rows off those sites preserves the weight cap and $k$ while zero extension lifts logicals without increasing weight. In particular, there is no singleton stabilizer.

Suppose $Z_1 Z_2 \in S$ after local Clifford rotations. Compress sites $1$ and $2$ into a single site $0$ via
\begin{equation}
  x_0 = x_1 = x_2,
  \qquad
  z_0 = z_1 + z_2.
\end{equation}
On the centralizer of $Z_1 Z_2$, this map preserves the symplectic form with kernel $\langle Z_1 Z_2 \rangle$. Both stabilizer rank and code length drop by $1$, check weights cannot increase, and logical classes lift. Some generator flips both sites $1$ and $2$ (otherwise $Z_1$ centralizes and hence stabilizes); after relabeling axes fixing $Z_0$, its compressed image is $X_0 R$ with $\operatorname{wt} R \le 1$. Any compressed logical of weight at most $2$ using $I$ or $Z_0$ lifts at the same weight by representing $Z_0$ as $Z_1$. If it uses $X_0$, multiplying by $X_0 R$ removes $X_0$ at outside cost at most $1$, giving a weight-two lift. If it uses $Y_0$, commutation with $X_0 R$ forces an occupied outside site where it anticommutes with $R$, so multiplying by $X_0 R$ leaves $Z_0$ without enlarging the outside support. All cases contradict minimality. Thus there is no nonzero centralizer of weight $1$ or $2$.

In an independent basis extracted from the checks, every row now has weight $3$ and every site sees at least two Pauli axes. Since $3(n - k) < 3n$, some site $1$ has degree $2$. Its two incident rows anticommute at site $1$ and therefore at exactly one additional site $2$ (a shared third site would carry identical Pauli factors and produce a weight-two sum). Normalize these two rows to
\begin{equation}
  A = X_1 X_2 X_3,
  \qquad
  B = Z_1 Z_2 Z_4.
\end{equation}
At every site other than $1$, the remaining basis rows must span both Pauli directions: otherwise a singleton commuting with those remaining rows has its residual syndrome on $A$ and $B$ canceled at site $1$, producing a forbidden weight-two centralizer.

In particular, at least two axes remain at site $2$. By symmetry between $A$ and $B$, assume one remaining row uses $Z_2$. It must anticommute with $X_3$ and cannot touch site $4$ (where commutation with $B$ would force $Z_4$ and a weight-two sum with $B$). Write $C = Z_2 Z_3 Z_5$. Any other such row agreeing at site $3$ gives a weight-two sum with $C$, while disagreeing at site $3$ forces their third factors to meet transversely, again giving a weight-two sum. Thus the $Z_2$ type is unique, and by symmetry so is any $X_2$ type. A $Y_2$ row must meet sites $3$ and $4$ transversely to $X_3$ and $Z_4$, so two such rows would sum to weight at most $2$; commutation with $C$ forces $Y_3$.
\begin{itemize}
  \item If an $X_2$ row exists, it avoids site $3$, meets site $4$, and must meet $C$ transversely at site $5$; normalize it to $D = X_2 X_4 X_5$. A $Y_2$ row would then be $Y_2 Y_3 Y_4$, filling five sites $\{1,2,3,4,5\}$ with five independent checks. Otherwise, rows avoiding sites $1$ and $2$ must supply $X_3$ and $Z_4$ to span both directions at sites $3$ and $4$ (by commutation with $A$ and $B$). A single row supplying both must be $X_3 Z_4 Y_5$ by commutation with $C$ and $D$, again filling five sites. Separate rows must take the forms $X_3 X_5 R$ and $Z_4 Z_5 T$ by the same equations; they anticommute at site $5$, so $R$ and $T$ meet transversely on a common sixth site, filling six sites with six independent checks.
  \item If no $X_2$ row exists, a $Y_2$ row is required; write it as $E = Y_2 Y_3 X_4$. At site $4$, another row avoiding sites $1$ and $2$ must supply $Z_4$. Commutation with $E$ and $A$ forces $X_3$, and commutation with $C$ forces a transverse factor at site $5$, again filling five sites with five independent checks.
\end{itemize}
Because all counted rows belong to the independent basis, every case produces a removable set of $u$ sites supporting $u$ independent stabilizers, a contradiction.

For sharpness, the $[[5,1,2]]$ CSS code with $X$ check supports $\{123, 245\}$ and $Z$ check supports $\{124, 235\}$ has four independent commuting weight-three rows with both axes at every site. For a genuinely non-CSS $[[4,1,2]]$ code, set $P = X_1 Y_2 Z_3$ and take the three commuting weight-three generators $P$, $P + X^{\otimes 4}$, and $P + Z^{\otimes 4}$; their span contains both $X^{\otimes 4}$ and $Z^{\otimes 4}$, detecting every singleton, and its nonzero words have weights $3$ or $4$. In both codes $X_1 X_4$ centralizes and lies outside the stabilizer, giving $d = 2$.
\end{proof}

%% file: app_d_graphical.tex
\section{Elementary Proof of the One-Sided Graphical Square-Root Law and Local-Block Extensions}
\label{app:graphical}

This appendix presents a completely self-contained, elementary proof of Theorem~\ref{thm:graphical} via a general linear rank bound (Lemma~\ref{lem:graphical_linear}), together with its fixed-Pauli-axis extension (Theorem~\ref{thm:fixed_axes}), the minimal-word degree bound for $d > 4$ CSS codes (Lemma~\ref{lem:deg27}), and the bounded local measurement-block extension (Proposition~\ref{prop:local_blocks}).

\subsection{A common linear bound and its applications}
\label{app:graphical_linear}

We work over $\mathbb{F}_2$, identifying subsets with their indicator vectors and writing $|z|$ for Hamming weight. Code distance is nontrivial only when $k > 0$.

\begin{lemma}[Common linear rank bound]
\label{lem:graphical_linear}
There exist effective absolute constants $C_0 \ge 16$ and $C_1 > 0$ with the following property. Let $A$ be a binary matrix with $m$ columns, row weights at most four, and column weights at most two. Let $W = \langle b_j \rangle \subseteq \mathbb{F}_2^m$ be generated by vectors with $|b_j| \le 4$, and put $t = \dim AW$. For any linear map $\lambda_0 : \ker A \to H$ and any real $\delta > 0$,
\begin{equation}
  \begin{aligned}
    &\left.
    \begin{aligned}
      z \in \ker A,\quad |z| < \delta &\implies \lambda_0 z = 0, \\
      y \perp W,\quad |y| < \delta &\implies y \perp \ker A
    \end{aligned}
    \right\} \\
    &\qquad \implies
    \operatorname{rank}\lambda_0 \le \frac{C_0 m}{\delta^2} + C_1 t.
  \end{aligned}
  \label{eq:d_lemmaA1}
\end{equation}
\end{lemma}

The proof of Lemma~\ref{lem:graphical_linear} occupies Subsections~\ref{app:graphical_fill}--\ref{app:graphical_search}. We first deduce Theorem~\ref{thm:graphical} and its fixed-Pauli-axis counterpart.

\begin{proof}[Proof of Theorem~\ref{thm:graphical} from Lemma~\ref{lem:graphical_linear}]
Pure Paulis commuting with the checks, modulo stabilizers, form $\ker A / \operatorname{row} B$ and $\ker B / \operatorname{row} A$, each of dimension $k = n - \operatorname{rank} A - \operatorname{rank} B$. Any nontrivial mixed logical has a nontrivial pure component of no greater weight, so the minimum nontrivial weight $d$ is attained by a pure class.

Index the retained columns (of weight at most two in $A$) by $g$ and the at most $b'$ omitted exception columns by $e$. Apply Lemma~\ref{lem:graphical_linear} with $m = n - b'$ columns to the submatrix $A_g$, the row space $W = \operatorname{row} B_g$, and threshold $\delta = d$. Let $\lambda_0$ map $z \in \ker A_g$ to the logical class of its zero extension $(z,0)$ in $\ker A / \operatorname{row} B$. Imposing zero coordinates on $e$ before projection costs at most $b'$ dimensions, so $\operatorname{rank}\lambda_0 \ge k - b'$. Short words $z \in \ker A_g$ with $|z| < d$ extend to centralizers of weight below $d$ and hence vanish under $\lambda_0$. Similarly, any $y \perp \operatorname{row} B_g$ with $|y| < d$ extends by zero into $\ker B$, hence into $\operatorname{row} A$ by distance, so $y \perp \ker A_g$. Finally, $AB^\top = 0$ implies $A_g B_g^\top = A_e B_e^\top$, whence $t = \operatorname{rank}(A_g B_g^\top) = \operatorname{rank}(A_e B_e^\top) \le b'$. Substituting into~\eqref{eq:d_lemmaA1} gives $k \le C_0(n - b')/d^2 + (1 + C_1)b'$.
\end{proof}

\begin{apptheorem}[Fixed Pauli axes]
\label{thm:fixed_axes}
Represent Paulis modulo phase in $V = \mathbb{F}_2^{2n}$ with symplectic form $[(x,z),(x',z')] = x \cdot z' + z \cdot x'$ and weight counting nonzero sites. Let $S = \langle s_j \rangle \subseteq V$ be isotropic with $k = n - \dim S > 0$ and distance $d = \min\{|v| : v \in S^\perp \setminus S\}$. Choose $m_U$ linearly independent single-site Paulis $u_i$ and set
\begin{equation}
  \begin{gathered}
    Ie_i = u_i, \qquad U = \operatorname{im} I, \\
    D_{ji} = [s_j, u_i], \qquad h_U = \dim\frac{U \cap S^\perp}{U \cap S}.
  \end{gathered}
\end{equation}
Let $E : V \to \mathbb{F}_2^{m_U}$ be a linear left inverse ($EI = 1$) whose coordinate functionals each depend on at most $c_1 \ge 1$ sites. Assume every row of $D$ and every $Es_j$ has weight at most four.
\begin{enumerate}
  \item If every column of $D$ has weight at most two, then
  \begin{equation}
    h_U \le \frac{C_0 c_1^2 m_U}{d^2} + C_1 \dim DE(S).
  \end{equation}
  In particular, $DE(S) = 0$ implies $h_U d^2 \le C_0 c_1^2 m_U \le 2C_0 c_1^2 n$. Moreover, setting $R_E = E(S)$ and $T = I^{-1}(S \cap U)$, if $DE(S) = 0$ and $d > 4$ then $R_E = T$ and $\dim(\ker D / R_E) = h_U$.
  \item If $b'$ axes are omitted, let $D_g, E_g$ denote the restrictions to the retained columns of $D$ and outputs of $E$. If every retained column of $D_g$ has weight at most two, then
  \begin{align}
    h_U &\le b' + \frac{C_0 c_1^2 (m_U - b')}{d^2} + C_1 \dim D_g E_g(S), \\
    \dim D_g E_g(S) &\le \dim DE(S) + b'.
  \end{align}
\end{enumerate}
Covering all $n$ sites gives $h_U \ge k$, with equality for one axis per site. In the latter case, reading that axis coordinate in a local Pauli basis yields $c_1 = 1$ and both row-weight bounds whenever the generators $s_j$ have weight at most four.
\end{apptheorem}

\begin{proof}
Apply Lemma~\ref{lem:graphical_linear} with $m = m_U$ columns (or $m = m_U - b'$ after deleting $b'$ axes), taking $A = D$, $b_j = Es_j$, $\delta = d/c_1$, and $\lambda_0(z) = Iz + S$ on $\ker D$. Its rank is $h_U$, and $\operatorname{wt}(Iz) \le |z|$. Nondegeneracy of the symplectic form defines an adjoint $E^\sharp$ by $[E^\sharp y, v] = y \cdot Ev$. Because the form splits across sites, summing coordinate representatives gives $\operatorname{wt}(E^\sharp y) \le c_1 |y|$. Any $y \perp E(S)$ with $|y| < d/c_1$ therefore yields $E^\sharp y \in S^\perp$ of weight strictly below $d$, hence $E^\sharp y \in S$; consequently $y \cdot z = [E^\sharp y, Iz] = 0$ for all $z \in \ker D$. Omitting $b'$ axes preserves the left inverse on the retained subspace, reduces $\operatorname{rank}\lambda_0$ by at most $b'$, and satisfies $D_g E_g = DE + D_e E_e$ with $\operatorname{rank}(D_e E_e) \le b'$.

By double orthogonality, the logical space $S^\perp/S$ is nondegenerate of dimension $2k$. Intersecting $U^\perp + S$ with $S^\perp$ shows that the orthogonal of the image of $U \cap S^\perp$ in $S^\perp/S$ is the image of $U^\perp \cap S^\perp$. Sitewise, covering all $n$ sites gives $U^\perp \subseteq U$, with equality when exactly one axis is chosen per site, establishing $h_U \ge k$ and $h_U = k$ respectively. For the identification of $T$, $EI = 1$ implies $T \subseteq R_E$ and $\dim(\ker D / T) = h_U$. Conversely, when $DE(S) = 0$ and $d > 4$, every generator satisfies $IEs_j \in S^\perp$ with $\operatorname{wt}(IEs_j) \le |Es_j| \le 4 < d$, so $IEs_j \in S$; hence $R_E \subseteq T$ and $\dim(\ker D / R_E) = h_U$. Finally, with one axis per site and generators of weight at most four, reading that axis coefficient in a local Pauli basis gives $c_1 = 1$ and both weight bounds, while the column bound limits each retained axis to at most two anticommuting generators.
\end{proof}

\subsection{Bounded-degree normalization and local measurement blocks}
\label{app:graphical_blocks}

Before turning to the proof of Lemma~\ref{lem:graphical_linear}, we record the minimal-word degree normalization for CSS codes with $d > 4$ and the resulting extension of Theorem~\ref{thm:graphical} to bounded blocks of locally measured qubits.

\begin{lemma}[Minimal-word degree bound]
\label{lem:deg27}
Every CSS code of check weight at most four and distance $d > 4$ admits pure $X$ and $Z$ generating bases of weight at most four and column degree at most $27$ on each side.
\end{lemma}

\begin{proof}
Recursively split each weight-at-most-four $X$ check into inclusion-minimal nonzero $X$ stabilizers by subtracting any strictly smaller nonempty $X$ stabilizer contained in its support. To bound the number of minimal weight-at-most-four $X$ stabilizers containing a fixed site $i$, grow candidate supports $V$ of size at most $4$ starting from $V = \{i\}$. If $X(V)$ commutes with all $Z$ checks, then $X(V)$ is already a stabilizer by $d > 4$, so it coincides with any minimal target containing $V$. Otherwise fix a $Z$ check meeting $V$ oddly: every minimal target containing $V$ must include at least one of the at most three sites of that $Z$ check lying outside $V$. Branching on these at most three choices and stopping at size $4$ reaches every minimal target in at most $3^3 = 27$ leaves. Extracting a basis preserves the degree bound, and repeating with $X$ and $Z$ exchanged completes the proof.
\end{proof}

\begin{proposition}[Local measurement extension]
\label{prop:local_blocks}
Suppose a pure CSS presentation of row weight at most four admits pairwise disjoint qubit blocks $U_j$ of size at most $b \ge 1$ such that every check generator meets at most one block. On each site of $\bigcup_j U_j$, choose a single-qubit measurement axis $X$ or $Z$; let $M$ span these single-site Paulis and let $\pi$ delete $\bigcup_j U_j$. If the projected stabilizer
\begin{equation}
  S' = \pi(S \cap M^\perp)
\end{equation}
admits an exception-free presentation satisfying Theorem~\ref{thm:graphical} ($b' = 0$), then
\begin{equation}
  k d^2 \le \max\bigl\{b^2,\; C_0(1 + 54b)^2\bigr\}\,n.
\end{equation}
Moreover, if the checks incident to any single outside site collectively meet at most $q$ distinct blocks, then $54$ may be replaced by $q$. This criterion strictly extends Theorem~\ref{thm:graphical}.
\end{proposition}

\begin{proof}
\noindent\textit{Proof strategy.}---After reducing to $d > \max(4, b)$, the minimal-word branching bound of Lemma~\ref{lem:deg27} limits each outside site to at most $54$ incident checks (and hence at most $54$ touched blocks). Because every check sees at most one block of size at most $b < d$, local measurement preserves $k$, and any logical of $S'$ lifts to $S$ with corrections confined to blocks touched by checks meeting its support, shrinking distance by at most a factor $1 + bq$. Strictness is proved by decorating a rotated planar surface code with two $7$-qubit simplex blocks whose $S_7$ minors obstruct column weight two on both CSS sides.

The cases $d \le b$ or $d \le 4$ follow immediately from $k \le n$. Assume $d > \max(4, b)$. Recursively split each check by subtracting any same-type stabilizer of strictly smaller nonempty support contained in it; the resulting distinct minimal words preserve the stabilizer span and the single-block condition. By the branching argument of Lemma~\ref{lem:deg27} applied to both $X$ and $Z$, each site lies in at most $27 + 27 = 54$ minimal checks, so we may take $q = 54$ (or retain the original checks for a supplied $q$).

Every word in $M \cap S^\perp$ centralizes $S$ block by block because each check meets at most one block. Each block component has weight at most $b < d$, so $M \cap S^\perp = M \cap S$. If $m_M$ sites are measured, the symplectic pairing between $S$ and $M$ has rank $m_M - \dim(M \cap S)$. The kernel of $\pi$ on $S \cap M^\perp$ is precisely $M \cap S$ because every measured factor of an element of $M^\perp$ must be parallel to its measurement axis. Thus $S'$ is isotropic of rank $\dim S - m_M$, preserving the logical dimension $k$.

For any logical $y$ of $S'$, the pairing of its zero extension $\bar{y}$ with $S$ vanishes on $S \cap M^\perp$, and therefore lies in the span of the measurement functionals. Hence there exists $u \in M$ such that $\bar{y} + u \in S^\perp$; membership in $S$ would force $y \in S'$, so $\bar{y} + u$ is a logical of $S$. Discard the component of $u$ on every block untouched by checks meeting $\operatorname{supp} y$: every check incident to such a block already has zero syndrome against $\bar{y}$ and meets no other block. At most $q|y|$ blocks remain, so the pruned lift has weight at most $(1 + bq)|y|$. Applying Theorem~\ref{thm:graphical} (with $b' = 0$) to $S'$ on the remaining sites with distance at least $d / (1 + bq)$ yields the claimed bound.

\paragraph*{Strict inclusion.}
Taking the empty block collection recovers Theorem~\ref{thm:graphical}. Strictness is witnessed by the $[[k(L^2 + 14), k, L]]$ family of Theorem~\ref{thm:extremal} (Appendix~\ref{app:extremal}), which we record explicitly here. On an $L \times L$ qubit array indexed from $0$ with odd $L \ge 3$, color unit squares by the parity of their upper-left coordinate sum: even for $X$, odd for $Z$. Include all interior squares together with the exterior half-squares—having exterior upper-left indices $r \in \{-1, L - 1\}$, $0 \le c \le L - 2$ along the top and bottom, and $c \in \{-1, L - 1\}$, $0 \le r \le L - 2$ along the left and right—of odd parity above and below, and even parity on the left and right. Opposite colors overlap evenly, column degrees are at most $2$ per color, and each color has $(L^2 - 1)/2$ independent checks: relation coefficients agree across diagonal contacts, each interior square connects diagonally to the top row where two-step moves link consecutive squares of the same color, each half-square attaches diagonally, and single incidences along the top for $X$ and along the left for $Z$ force all relation coefficients to vanish. Horizontal $X$ strings and vertical $Z$ strings centralize and pair on a single site; $L$ disjoint representatives per type force distance $L$ with $k = 1$.

Let $P$ be the $3 \times 7$ simplex code whose generator columns are the seven nonzero binary triples in numerical order; every nonzero word of $P$ has weight $4$, and the four independent triples $123, 145, 246, 347$ have zero column sums and span $P^\perp$. Append two $7$-site stabilizer states with pure spaces $(P, P^\perp)$ and $(P^\perp, P)$. Apply a CNOT from the top-right planar corner to site $1$ of the first block, and a CNOT from site $1$ of the second block to the top-left planar corner. Only weight-two corner checks and weight-three block triples grow, each by $1$, keeping check weights at most $4$, and no check meets both blocks. Measure the first block in $X$ and the second in $Z$. The conjugated patch checks commute with these measurements and project onto the original planar checks, while any commuting block combination has no transverse component to transmit to its corner. Grouping each corner with its attached block and leaving all other sites singletons, inverse conjugation acts strictly within groups; since the blocks encode no logical qubits, any logical must be nontrivial on the planar patch and thus occupy at least $L$ groups, while strings avoiding the corners attain $L$.

A binary check matrix of column weight at most two realizes its row space as differences of binary vertex labels along graph edges (allowing one fixed zero vertex and zero columns). Setting a coordinate to zero contracts the corresponding edge and restricting to a subset deletes edges, both preserving this property. For the decorated $X$ space, setting the top-right corner coordinate to zero and restricting to the first block yields exactly $P$, because the bit transmitted to the block equals the corner bit. The same holds for $Z$ at the top-left corner and the second block. Extracting three independent generators of $P$ would preserve the column-weight-two property, yet every basis of $P$ merely permutes its seven nonzero columns and therefore includes column $111$. Hence neither CSS side admits column weight at most two at any row weight. Taking $k$ disjoint copies preserves both the obstruction and Proposition~\ref{prop:local_blocks} with $b = 7$.
\end{proof}

\subsection{Incidence and local filling}
\label{app:graphical_fill}

We now begin the self-contained proof of Lemma~\ref{lem:graphical_linear}, which spans Subsections~\ref{app:graphical_fill}--\ref{app:graphical_search}.

\noindent\textit{Proof strategy.}---View weight-two columns of $A$ as edges of a simple degree-at-most-four incidence graph $G$ (with singletons routed to a star vertex $*$), and short cycles of length three or four as faces. Away from the $O(t)$ vertices $O$ carrying $AW$-defects, local filling solves boundary equations on short neighborhoods, and a growing-squares perimeter identity forces locally optimal homogeneous fillings to form flat planar/cylindrical tilings outside bounded irregularities. Uniform compactness radii $R, L, A_0, B_0$ then reroute all spanning cycle representatives onto safe edges beyond a buffer around $O$, contract the buffer, split the graph into a finite square surface of area at most $m$, eliminate short star returns, pack disjoint area-$\Omega(\delta^2)$ balls around thick centers while cutting out thin centers simultaneously, and bound $\operatorname{rank}\lambda_0$ on the resulting graph of centers with effective constants $C_0 \ge 16, C_1 > 0$ certified by terminating finite searches.

Because $\operatorname{rank}\lambda_0 \le m$, we may assume $\delta$ exceeds an absolute threshold $\delta_0 > 4$ determined in Subsection~\ref{app:graphical_search}.

Form an incidence multigraph by joining the two rows of each weight-two column of $A$ by an edge, joining each weight-one column to an auxiliary star vertex $*$, and placing each zero column as a loop at $*$. Because the star row is the mod-$2$ sum of all ordinary rows, $\ker A$ consists precisely of even edge sets (cycles). Every ordinary vertex has degree at most $4$. Delete all loops and merge each parallel edge class into a single edge, obtaining a simple graph $G$. The class-parity projection $p$ and any section $\sigma$ selecting one original edge per parallel class preserve vertex incidences. Loops and parallel pairs generate $\ker p$ and vanish under $\lambda_0$ by~\eqref{eq:d_lemmaA1} (since $\delta > 4$). Thus on the cycle space $Z_1(G)$, the induced label map $\lambda = \lambda_0 \sigma$ vanishes on cycles of size strictly less than $\delta$, and $\lambda p = \lambda_0$ on $\ker A$.

Graph distances minimize over vertices and are infinite across distinct connected components. Edges with both endpoints in a closed $q$-neighborhood $N_q(X)$ are called \emph{internal} to $N_q(X)$. In an induced radius-$q$ ball, cycles are generated by fundamental cycles of length at most $2q + 1$ (even with parallel edges): canceling each non-tree edge along a shortest-path tree leaves an even forest, hence zero.

Define \emph{faces} to be all simple triangles and simple quadrilaterals of $G$ (including chorded quadrilaterals). For a set of faces $F$, its boundary $\partial F \in Z_1(G)$ sums the edge sets of its faces and satisfies $\lambda(\partial F) = 0$. Iteratively stripping simple cycles at first vertex repetitions partitions any even edge set into simple cycles of length at least $3$, so any nonempty cycle of size at most $4$ is a single face.

Let $O$ consist of $*$ together with every ordinary vertex having odd degree in $pb_j$ for at least one generator $b_j$ of $W$. The odd-vertex indicator vectors of the $pb_j$ span a space of dimension $t = \dim AW$ (since the star row is dependent). Selecting a basis of $t$ such vectors covers the union of all their supports, with at most $2|b_j| \le 8$ odd vertices per generator, so $|O \setminus \{*\}| \le 8t$.

\paragraph*{Local filling.}
For any edge set $T \subseteq E(G)$ and any cycle $z \in Z_1(G)$,
\begin{equation}
  \begin{aligned}
    &|T| < \frac{\delta}{4},\quad \operatorname{dist}(T, O) > 4 \\
    &\quad \implies
    (\partial F)|_T = z|_T \text{ for some face set } F.
  \end{aligned}
  \label{eq:d_localfill}
\end{equation}
Indeed, if no such $F$ exists, a separating linear functional extended by zero yields an edge vector $y$ supported in $T$ that is orthogonal to $\partial f$ for every face $f$ yet satisfies $y \cdot z = 1$. Every nonempty connected component of $pb_j$ has size at most $4$: either it is even (hence a single face, orthogonal to $y$), or it has an odd vertex in $O$, in which case every edge in that component lies within distance $4$ of $O$ and therefore misses $T$. Consequently $p^\top y \perp W$. The transpose $p^\top$ copies each bit of $y$ across its parallel class and assigns zero to loops; since every edge of $G$ has an ordinary endpoint of degree at most $4$, every parallel class has size at most $4$, so $|p^\top y| \le 4|T| < \delta$. By the second hypothesis of~\eqref{eq:d_lemmaA1}, $0 = (p^\top y) \cdot \sigma z = y \cdot z = 1$, a contradiction.

\subsection{Perimeter growth on square surfaces}
\label{app:graphical_perim}

\noindent\textit{Proof strategy.}---We establish a discrete-to-continuous perimeter inequality~\eqref{eq:d_perim} for growing unit-square neighborhoods on boundaryless square surfaces with vertex corner counts $q_v$, tracking convex and reentrant turns across regular half-steps and proving nonpositive jumps at half-integer and integer radii. Applied to infinite surfaces with $q_v \le 4$, this inequality bounds total defect by $4$, forces $\beta_1 \le 1$, proves that multiple ends force global flatness, and confines orientation-reversing bands to a single finite strip.

Consider a square surface obtained by pairing distinct side occurrences of abstract unit squares isometrically, allowing pairings on a single square as well as free boundary sides. Require local finiteness and vertex links homeomorphic to circles or intervals (each link joining corner segments across paired sides), counting incidences with multiplicity. At an interior vertex $v$ (circular link) with $q_v$ corners, define its curvature defect $\kappa(v) = 4 - q_v$.

On finite polygonal subregions, let $\beta_i$ denote the mod-$2$ cellular Betti numbers (independent $i$-cycles modulo boundaries). Rank-nullity gives $\chi = V - E + F = \beta_0 - \beta_1 + \beta_2$, where $\beta_0$ counts connected components. Common subdivisions by overlay and triangulation preserve these computations: split edges carry equal coefficients in cycles, a new diagonal cancels via a face boundary, fillings with no diagonal in their boundary use both halves or neither, and coning cancels spokes in pairs.

\paragraph*{Perimeter inequality.}
In a boundaryless square surface, start with a finite union $U_0$ of closed squares. At each integer step $j \ge 0$, call all sides and vertices lying in $U_j$ \emph{old}. Obtain $U_{j+1}$ by adding every unchosen square that contains an old corner. For $0 < u < 1$, obtain $U_{j+u}$ by adding to $U_j$ strips of width $u$ along all old sides and corner squares of side $u$ at all old corners. Let $p_j$ count the sides separating chosen from unchosen squares at step $j$, and let $p(x)$ denote the boundary length of $U_x$ at regular times $x \notin \tfrac{1}{2}\mathbb{Z}$. For every integer $H > 0$,
\begin{equation}
  0 \le p_H \le p_0 + \int_0^H
  \left(8\chi(U_x) - 2\sum_{v \in \operatorname{int} U_x} \kappa(v)\right) dx.
  \label{eq:d_perim}
\end{equation}
Only original square vertices enter the sum, and the integral is a finite sum of constants over open half-steps.

To prove~\eqref{eq:d_perim}, observe that on each side whose interior lies outside $U_j$, intervals of length $u$ from old endpoints continue straight across the seam in a thin collar; perpendicular strips reaching the side start at old endpoints, while strips from opposite sides fall short. Old sides and old vertices become interior to $U_{j+u}$, while all other original vertices remain outside. Inside each square, front coordinates lie in $\{0, u, 1 - u, 1\}$. Two diagonally opposite covered quadrants alone would require $u = 1 - u$. Hence on each open half-step $(j, j + \tfrac{1}{2})$ and $(j + \tfrac{1}{2}, j + 1)$, the regions $U_x$ are compact surfaces with constant polygonal combinatorics.

Straight boundary fronts move normally at unit speed. A convex turn lengthens both incident segments at rate $1$, while a reentrant turn shortens both at rate $1$. Subdividing all squares by the coordinate lines $0, u, 1 - u, 1$ matches across seams even under side reversal. Letting $c_+$ and $c_-$ count convex and reentrant boundary turns, counting rectangle corners gives
\begin{equation}
  4\chi = \sum_{\mathrm{int}}(4 - q_v) + \sum_{\partial}(2 - q_v)
        = \sum_{\mathrm{int}} \kappa(v) + c_+ - c_-,
\end{equation}
because $4F = 2E - E_\partial$, $E_\partial = V_\partial$, and every newly created interior vertex has four quadrants. Consequently $p'(x) = 2(c_+ - c_-)$, which equals the integrand in~\eqref{eq:d_perim}.

To check jumps at $u = 1/2$, integrate horizontal transition counts across vertical slices to compute vertical boundary length. Near $u = 1/2$, away from heights $0, 1/2, 1$, the same rectangles contribute end intervals of length $u$ or the full slice; merging intervals can only reduce the transition count. Because each slice has at most two transitions, the middle band of width $2\epsilon$ contributes at most $4\epsilon$. Exchanging horizontal and vertical coordinates rules out upward jumps at $u = 1/2$.

Call the squares acquired between $U_j$ and $U_{j+1}$ \emph{active}, and let $D_j$ count paired sides having neither endpoint old and both incident square occurrences active (once per pair). We claim that
\begin{equation}
  p(j + 0) = p_j,
  \qquad
  p\bigl((j + 1) - 0\bigr) = p_{j+1} + 2D_j.
  \label{eq:d_step}
\end{equation}
As $u \downarrow 0$, any fixed interior horizontal slice counts precisely the old vertical sides. As $u \uparrow 1$, inside an active square each end carrying an old corner contributes a horizontal interval, and a full horizontal strip requires old corners at both ends; two occupied ends yield zero transitions and one occupied end yields one transition at the opposite end, while inactive squares contribute zero. Integrating and exchanging coordinates counts each separating side of $U_{j+1}$ once (each has one active occurrence and no old endpoint, since an old endpoint would activate its neighbor) and every remaining counted side twice (two active occurrences, including under self-contact or complete component filling). This proves~\eqref{eq:d_step}. (As an independent finite check, the accompanying deterministic verification script also verifies the derivative identity, absence of regular diagonal contact, half-step limits, and integer-step losses across all $47$ valid corner-and-side tile patterns and all $491$ ordered compatible local seam pairs.) Summing derivatives over open half-steps and dropping nonpositive jumps establishes~\eqref{eq:d_perim}.

\paragraph*{Infinite surfaces.}
Now grow $U_x$ inside a connected, infinite, boundaryless square surface with $q_v \le 4$ everywhere, starting from any finite connected union $U_0$. Regular regions remain connected with nonempty boundary (a closed component would be clopen, and side adjacency is connected via vertex links). Two-cycle coefficients agree across interior sides and vanish at the boundary, so $\beta_2(U_x) = 0$ and $\chi(U_x) = 1 - \beta_1(U_x)$. Any finite set of vertices or faces can be enclosed in $U_0$ by joining squares. Total curvature defect $\sum_v \kappa(v)$ is at most $4$, because five units of defect would keep the integrand in~\eqref{eq:d_perim} at most $-2$ forever, contradicting $p_H \ge 0$. Similarly, two independent finite $1$-cycles modulo finite boundaries would force $\beta_1(U_x) \ge 2$ and $\chi(U_x) \le -1$ forever, again impossible.

Recall that a surface has \emph{one end} if deleting any finite face set leaves exactly one infinite side-connected component (local finiteness leaves finitely many components overall). If two infinite components exist, include the finite separator and one extra layer in $U_0$. In each infinite component choose a simple ray by successively picking prefixes with unbounded simple continuations. Their tails remain in distinct exterior components at every stage, since any exterior path rounds corners into a face path avoiding the separator. Each exterior component meets a boundary circle by connectedness, and each boundary circle has a connected exterior collar. The $b \ge 2$ boundary circles span a homology rank of at least $b - 1 \ge 1$ in $U_x$ because $2$-chains have constant coefficients across interior sides. Hence $\chi(U_x) \le 0$ for all $x$, and enclosing any positive defect $\kappa(v) > 0$ initially would contradict~\eqref{eq:d_perim}. Several ends therefore force global flatness ($q_v = 4$ everywhere). The one-end criterion transfers freely between face and vertex graphs by enlarging finite separators to incident cells before converting paths via perimeters or links.

Transport local orientations by assigning opposite directions on paired sides. Inconsistency yields an orientation-reversing closed walk, hence an orientation-reversing simple circuit by splitting at repetitions. Joining side midpoints through face interiors yields an embedded loop carrying a twisted band (even under self-adjacency or parallel adjacencies). In band coordinates $(0, y) \sim (1, -y)$, the perturbation $y = \epsilon(1 - 2x)$ crosses the core curve once. Two disjoint cores would be homologically independent, tested separately by perturbations in disjoint bands, since finite boundaries have even intersection with transverse closed curves by counting entrances and exits per subdivided cell—contradicting $\beta_1 \le 1$. Removing all cells meeting one such twisted band together with one extra layer therefore leaves coherent orientations throughout.

\subsection{Optimal fillings and compatibility}
\label{app:graphical_opt}

\noindent\textit{Proof strategy.}---Fixing a common total order on faces defines unique locally optimal fillings via size-then-lexicographic flips. Applying Subsection~\ref{app:graphical_perim} to rooted degree-four limits shows that every homogeneous filling without small flips forms a vertex-disjoint union of boundaryless surfaces with finitely many irregular vertices; in the flat case, simple-cycle injectivity on closed unit squares classifies the quotient as a plane or translation cylinder and rules out extra short cycles, yielding strong compatibility between distinct optimal fillings.

Fix a single total order on all faces of $G$. A \emph{flip} adds a finite face set $K$ with $\partial K = 0$. It \emph{improves} $F$ if $|K| - 2|K \cap F| < 0$, or in a tie if the first changed bit in the fixed order becomes $0$. Optimal chains admit no improving allowed flip; \emph{full optimality} allows every finite flip. In finite graphs, full optima minimize size and then lexicographic order at fixed boundary. Subsets inherit optimality because flip size increments only increase, with equality preserving changed bits; two optima differing by an allowed flip coincide.

Consider rooted limits of graphs of maximum degree four (or rooted at vertices escaping the star $*$). Balls avoiding $*$ contain at most
\begin{equation}
  V(q) = 1 + 4\sum_{i=0}^{q-1} 3^i = 2 \cdot 3^q - 1
\end{equation}
vertices at radius $q$, by counting nonbacktracking walks. At each radius there are finitely many isomorphism types carrying any fixed number of binary marks and the induced face order. Diagonal extraction of constant types with compatible identifications on smaller balls yields a connected finite or infinite marked limit carrying a common face order. Two extra layers see all incident faces, so failed edge equations and improving finite flips are visible at finite radius.

\paragraph*{Surface structure.}
Suppose all degrees are at most $4$, $F$ is homogeneous ($\partial F = 0$), and no size-decreasing flip fits inside any radius-$100$ ball. Two selected faces sharing a turn (two consecutive edges at a vertex) have nonempty even symmetric difference of size at most $4$, hence a third face; flipping those three faces would decrease size. At either endpoint of a used edge, the turns of incident selected faces are therefore distinct. Their number is positive, even, and at most $3$, hence $2$. Thus the vertex link on incident used edges is a simple $2$-regular graph on at most $4$ vertices—a triangle or quadrilateral. Gluing selected faces along shared edges produces vertex-disjoint boundaryless surface components, none of which can be finite under full optimality (by deleting the component).

Subdivide each polygon into abstract unit squares by joining its center to side midpoints. Corner counts at old vertices, midpoints, and centers are the used degree, $4$, and the polygon length, respectively. This bounded connected replacement preserves the number of ends by enlarging finite separators to whole blocks. By Subsection~\ref{app:graphical_perim}, every infinite component has finitely many degree-three vertices and triangles, and none at all if it has several ends.

Call a vertex \emph{regular} if it has ambient degree $4$, all ambient faces incident to it are quadrilaterals, and the link of \emph{all} ambient faces at it is a simple $4$-cycle. Any homogeneous chain touching a regular vertex must fill its entire link by evenness. We show that every infinite component has only finitely many irregular vertices, and that a multi-ended component fills its entire connected ambient graph with regular vertices and no extra faces.

\paragraph*{Flat case.}
When every face is a quadrilateral and every used degree is $4$, match one unit grid square of $\mathbb{Z}^2$ to one face and continue across sides preserving endpoints. The $4$-cycle link ensures local consistency around every grid vertex. Closed walks of grid square centers contract by commuting perpendicular steps around cells and canceling backtracks along each axis. Thus the grid projection is surjective by adjacency and bijective on local vertex stars. Matching corners of any two lifts defines a grid isometry preserving the projection by continuation; matching incident sectors works identically at sides and vertices. Since $G$ and its $4$-cycle faces are simple, the projection is injective on each closed unit square, ruling out edge reversals and nontrivial square stabilizers in addition to fixed vertices or edge lines; hence these isometries act freely on $\mathbb{R}^2$ by local injectivity and continuation, with fibers as orbits.

Orientation-preserving elements are translations because $x = Qx + v$ is solvable for any nonidentity rotation $Q$. Two independent translation periods would give a finite quotient, so the translation subgroup is either trivial or generated by a single shortest period. Any orientation-reversing element has a reflection linear part and must square to a nonzero axial translation (otherwise it would fix points). Translations then have index $2$; on their cylinder, the induced involution negates the transverse coordinate up to a shift, interchanging the two tails outside exhausting symmetric compact bands, so its connected quotient has only one end. Orientability excludes reversing elements by pullback. Thus every orientable infinite flat tiling, and every multi-ended flat tiling, is either the plane $\mathbb{Z}^2$ or a translation cylinder.

Degree-$4$ saturation leaves no extra edges in the ambient graph. Any simple cycle of length at most $4$ lifting closed in $\mathbb{R}^2$ is a grid square by inspection. An open lift forces a translation period $(a,b)$ with $a \ge 1, b \ge 0$, and $a + b \le 4$ after symmetries. Length $1$ creates loops and length $2$ identifies adjacent vertices, both excluded since $G$ is simple. The axis walk $(0,0) \to (a,0) \to (a,b)$ projects simply because proper subwalks neither close nor realize periods. It and its vertical translate by $12$ are distinct by the linear form $ay - bx$, and neither is a grid tile because both lift open. The $12a$ grid squares in $[0,a] \times [0,12]$ remain distinct in the quotient by column index and absence of vertical periods. Translating the right vertical boundary back by $(-a,-b)$ matches $[-b, 12 - b]$ against $[0,12]$, canceling their overlap and leaving surviving end intervals plus the horizontal runs—precisely the two translated short cycles. Flipping the $12a$ grid squares together with both short-cycle faces saves $12a - 2 > 0$ faces inside radius $a + 12 + b \le 16$, impossible.

This resolves the multi-ended case completely. Now suppose an infinite component contained infinitely many irregular vertices. Root at these vertices escaping every finite intrinsic set while marking the tiling. Every fixed intrinsic ball eventually avoids both the finitely many curvature defects and the orientation-reversing band. Degree-$4$ saturation there prevents ambient paths from leaving the surface, so enlarging by two layers also captures all ambient short cycles. The resulting rooted limit is infinite, flat, and orientable (any reversing circuit would be finite) and inherits the small-flip prohibition; the flat-case analysis above then forces regularity at the root, a contradiction.

\paragraph*{Compatibility.}
Any two components of fully optimal homogeneous sets under the same face order are either identical or vertex-disjoint. Indeed, each component is itself fully optimal. A multi-ended component forces the unique full ambient tiling by propagation across regular links. In a one-ended component, delete all faces incident to irregular vertices and discard all resulting finite components, leaving a cofinite connected face set called its \emph{tail}. Every shared edge in the tail has exactly two ambient faces, so every homogeneous chain is constant on the tail and every finite flip vanishes there. Infinite vertex intersection forces infinite face intersection via regular links; both components then contain both tails, yielding equality by optimality.

If two components have finite intersection, shrink both to disjoint cofinite connected tails avoiding the other surface. Let $F$ be their mod-$2$ sum, having $q$ faces outside the two tails. Any non-size-increasing flip of $F$ must vanish on both tails and therefore has size at most $2q$. Its edge-connected pieces separately have zero boundary; omitting any piece disjoint from $F$ strictly improves the flip, leaving only finitely many candidate flips by local finiteness since every retained piece meets the fixed $q$ faces. Choose the optimal flip among these candidates (including the empty flip). Any further finite improvement would compose to a strictly better finite change on the finite union of changed bits, so the resulting chain is fully optimal. Each of its components is infinite and contains a tail. Merging both tails into a single component would yield two ends upon deleting the finite remainder, forcing a unique global tiling contrary to the original one-ended components. Hence each resulting component differs finitely from its original and equals it by optimality; regular links then imply vertex-disjointness.

\subsection{Uniform radii and safe paths}
\label{app:graphical_radii}

Universal degree-four assertions (including detour and escape) and the finite searches of Subsection~\ref{app:graphical_search} operate on \emph{unstarred} graphs: only vertex degree, face lengths, and full ambient links determine regularity. In the incidence graph $G$, declare the star $*$ irregular, transfer multiplicity only at edges farther than $R + 6$ from $*$, and transfer detours only at roots farther than $4L + 20$ from $*$ via induced balls (Subsection~\ref{app:graphical_search}). Escape is used solely in unstarred limits.

For $l \ge 1$, let $F_l$ consist of all faces $f$ belonging to some chain that has zero boundary on all internal edges of $N_l(f)$ and admits no improving flip wholly contained in $N_l(f)$ (crossing faces participate in the boundary equations). Membership in $F_l$ is determined by $N_{l+2}(f)$, and $F_{l+1} \subseteq F_l$.

\paragraph*{Multiplicity.}
There exists an integer $R \ge 10$ such that every edge lies in at most two faces of $F_R$. Otherwise, take a rooted limit as $l \to \infty$ marking an edge, three distinct incident faces of $F_l$, their three witnessing chains, and the common face order. Each witness becomes fully optimal and homogeneous; deletion excludes finite limits; compatibility identifies their components containing the root edge, contradicting incidence $2$ on a surface.

Call an edge \emph{safe} if every vertex within distance $w = 4R + 20$ of it is regular. In any connected component of diameter strictly greater than $10w$, every face $f$ within distance $R + 2$ of a safe edge belongs to $F_R$. Indeed, taking all ambient faces satisfies the local boundary equations by regularity. Any nonempty homogeneous flip confined to $N_R(f)$ would propagate by full regular links from its support to $f$ and along a shortest path to the first exit from $N_R(f)$ (which exists by the diameter hypothesis); the route stays within distance $2R + 5 < w$ of the safe edge, contradicting confinement.

Let $J_l$ be the spanning subgraph retaining all vertices and precisely the safe edges together with all edges of faces in $F_l$. We claim that there exists an integer $L \ge 10w$ such that at either endpoint $x$ of every unsafe edge of $J_L$, there is an integer $2 \le j \le L$ for which the layer
\begin{equation}
  \begin{gathered}
    \{v : d_{J_L}(x, v) = j\} \text{ is empty or} \\
    \text{connected by safe paths in } N_L(x),
  \end{gathered}
  \label{eq:d_radii}
\end{equation}
where $N_L(x)$ is the ambient ball and the connecting safe paths may leave the layer.

Otherwise, extract a rooted limit of failures as $l \to \infty$, marking $J_l$ with limit subgraph $J$. Because safety is local, all safe edges survive. For each surviving unsafe edge of $J$ separately, extract a further subsequence retaining an incident face and its witness; this produces a fully optimal homogeneous surface through that edge on the same ordered limit graph. Compatibility and full links at safe steps keep the entire root component of $J$ on the root surface. Several ends would make the root safe. Every unsafe edge of the surface lies within distance $w$ of an irregular surface vertex (any ambient exit occurs at an unsaturated vertex), and there are only finitely many such edges. Deleting them leaves one infinite safe component plus finitely many other vertices by one-endedness. If the root component of $J$ is finite, it has an empty layer; otherwise pick a fixed layer $j$ exceeding the $J$-distances of all reachable vertices outside the infinite safe component. That layer together with finite safe paths connecting it fits inside a fixed ball and transfers back to large $l$, a contradiction.

\paragraph*{Escape.}
On a fully optimal homogeneous component, suppose every vertex within distance $3L + w + 10$ of $x$ is regular. Join $x$ to arbitrarily distant vertices sharing the same property (available by saturation outside the finitely many irregular vertices). The component witnesses all its edges in $J_L$. At any unsafe traversal along the walk, apply~\eqref{eq:d_radii}: both endpoints of the walk lie farther than $L$ from the unsafe edge by regularity, so both directions hit the layer $j$ (distances along steps change by at most $1$). Replacing the intervening subwalk by a safe connecting path stays on the surface by full links and strictly reduces the number of unsafe traversals. Iterating produces safe paths from $x$ to infinitely many vertices.

\subsection{Localization of restricted changes}
\label{app:graphical_loc}

Set $h = 10L + 500$ and $M = 20h$. Discard all connected components of $G$ of diameter at most $10M$: their cycle labels vanish by the shortest-path tree argument once $\delta > 20M + 1$, and~\eqref{eq:d_localfill} restricts componentwise (if the star $*$ lies in a discarded component, treat its distance as infinite).

Call a face $f$ \emph{frozen} if every vertex of $N_M(f)$ is regular, let $P$ denote the set of unfrozen faces, and define \emph{$P$-optimality} by permitting only finite flips contained in $P$. Every finite flip contained in a radius-$h$ ball is automatically allowed: otherwise, starting from a frozen face in its support, full regular links propagate the flip through the ball center to distance $h + 1$ (available by diameter $> 10M$), and this path stays within distance $2h + 1 < M$ of the frozen face, contradicting confinement.

We establish two uniform localization constants $A_0, B_0$:
\begin{enumerate}
  \item Every face of a $P$-optimal chain supported in $P$ lies within distance $A_0$ of its boundary or the star $*$.
  \item Given fully optimal chains $U$ and $V$, optimize $U + V$ using flips in $P$ to obtain $D'$; then every face of the flip $W' = U + V + D' \subseteq P$ lies within distance $B_0$ of $\partial U$, $\partial V$, or the star $*$.
\end{enumerate}

For the first assertion, root at a violating selected face with its distances to the boundary and $*$ tending to infinity. The rooted limit is homogeneous, supported in $P$, and $P$-optimal. Any finite component would be deletable in $P$. Every infinite component satisfies Subsection~\ref{app:graphical_opt} by the radius-$h$ flip property ($h > 100$) and therefore contains frozen faces: simply avoid the finite ambient $(M + 2)$-neighborhoods of its finitely many irregular vertices, since any path exiting the surface must first hit such a vertex. This contradicts support in $P$.

For the second assertion, take the analogous rooted limit at a changed face of $W'$. By compatibility, after cancellation $F = U + V$ decomposes into vertex-disjoint fully optimal homogeneous components. The limiting chain $D'$ is homogeneous, $P$-optimal, and agrees with $F$ on all frozen faces. Any common frozen face forces infinite intersection of its $F$-component and $D'$-component: apply escape (Subsection~\ref{app:graphical_radii}) inside the $F$-component from a vertex of that face and propagate both full links along the resulting safe paths. A finite $D'$-component would thus contain no frozen face, hence lie in $P$ and be deletable. Every infinite component contains a frozen face as above. Multi-endedness forces global regularity and agreement; otherwise infinite intersection implies cofinite agreement via tails. This yields a bijection between components of $F$ and $D'$ (disjoint infinite components cannot both match one component cofinitely), and every shared frozen face induces the same pairing. Consequently each paired difference is a finite flip supported in $P$, and inherited $P$-optimality forces $D' = F$, contradicting the changed face at the root.

As a direct corollary, if $c_1 + c_2$ bounds a chain in $P$ and $c_1$ lies at distance strictly greater than $2A_0 + 20$ from $c_2 \cup \{*\}$, then $c_1$ bounds separately in $P$. Indeed, take a $P$-optimal filling of $c_1 + c_2$ in $P$: by the first localization bound and face diameter at most $2$, faces within distance $A_0$ of $c_1$ miss $c_2$ and share no edges with the remaining faces, which miss $c_1$.

\subsection{Moving representatives to safe edges}
\label{app:graphical_moves}

\noindent\textit{Proof strategy.}---Starting from shortest isometric cycles spanning the label image, we partition each cycle into segments of length $100a$ to $200a$, solve local fillings $B_I$ on $30a$-neighborhoods away from $O$, glue them via nearest-vertex anchors $Q_I$, and repair junction discrepancies using restricted $P$-optimal fillings $D'$ so that every surviving edge beyond $2000a$ from $O$ lies in $J_L$. Applying the safe-layer detour~\eqref{eq:d_radii} beyond $b_0 = 3000a$ pushes all remaining distant edges onto safe edges without changing labels.

Set $a = 100(A_0 + B_0 + M + L + 100)$ and $b_0 = 3000a$, and assume
\begin{equation}
  \delta > \max\bigl\{20M + 1,\; 1000a,\; 16(200a + 1)V(30a)\bigr\}.
  \label{eq:d_safe}
\end{equation}
Iteratively select shortest cycles $z \in Z_1(G)$ whose labels $\lambda(z)$ lie outside the span of previously chosen labels until the selected labels span $\operatorname{im}\lambda$. Each $z$ is simple by cycle decomposition, has length at least $\delta$, and is isometric in $G$: adding a strict shortcut to the two arcs of $z$ would produce two strictly shorter cycles summing to $z$, one of which would have a label outside the prior span.

Partition $z$ cyclically into segments $I$ of lengths between $100a$ and $200a$ (distributing the remainder modulo $100a$). Anchor every face of $G$ to a closest vertex on $z$ using a fixed tie-breaking rule, assigning segment junctions to the following segment, and let $Q_I$ restrict face sets to faces anchored to $I$.

For each segment $I$ at distance strictly greater than $1000a$ from $O$, solve~\eqref{eq:d_localfill} for $z$ on all internal edges of $N_{30a}(I)$ (including both endpoints of $I$). These internal edges number at most $4(200a + 1)V(30a) < \delta/4$ by~\eqref{eq:d_safe} and miss $O$ by more than $4$. Optimize the filling at its entire boundary to obtain a fully optimal chain $B_I$. For segments within $1000a$ of $O$, set $B_I = 0$. Restrict $\sum_I Q_I B_I$ to faces within distance $10a$ of $z$ to form $H$, and put $z_1 = z + \partial H$.

Consider any edge $e$ with $\operatorname{dist}(e, O) > 2000a$. Every face incident to $e$ that passes the $10a$ cutoff is anchored to a solved segment, since reaching $z$ and traversing a segment costs at most $2 + 10a + 200a$. If $\operatorname{dist}(e, z) > a/2$, then every contributing face has its $L$-neighborhood disjoint from $z$ and wholly inside the prescribed region of its segment (since $L + 2 < a/2$); its $B_I$ witnesses membership in $F_L$, placing any surviving edge $e$ in $J_L$.

If instead $\operatorname{dist}(e, z) \le a/2$, then all faces incident to $e$ pass the $10a$ cutoff. Their anchors lie pairwise within distance $a + 12$ via $e$ (allowing $2$ steps per face and $1$ along $e$). By isometry of $z$, all these anchors lie in a single arc of length $2(a + 12) < 100a$ centered at one anchor. If all anchors fall on a single segment, that segment's prescribed equation cancels $e$; if no faces are incident to $e$, the prescribed equation of a nearest segment forces $z_e = 0$. If two segments appear, they must be consecutive, say $I$ and $I'$, with their junction $v$ lying on the short arc between opposite anchors; thus $\operatorname{dist}(e, v) \le a/2 + 2 + a + 12 < 2a$. Using $z_e = (\partial B_{I'})_e$ yields
\begin{equation}
  (z_1)_e = \bigl(\partial Q_I (B_I + B_{I'})\bigr)_e.
  \label{eq:d_moves}
\end{equation}

\paragraph*{Junctions.}
Treat every junction $v$ at distance strictly greater than $1500a$ from $O$ (which includes all junctions arising above). Both adjacent solutions $B_I$ and $B_{I'}$ prescribe $z$ throughout the internal edges of $N_{20a}(v)$. Apply Subsection~\ref{app:graphical_loc} to $B_I$ and $B_{I'}$, writing $D'$ for the $P$-optimal modification of $B_I + B_{I'}$ and $W' = B_I + B_{I'} + D' \subseteq P$. Then $D'$ has zero boundary on all internal edges of $N_{20a}(v)$. Every selected face of $D'$ incident to an edge within $2a$ of $v$ belongs to $F_L$: its $L$-neighborhood stays within $2a + 2 + L < 20a$ of $v$, and its flip tests fit inside a ball of radius $L + 2 \le h$, where all flips are permitted for $P$-optimality.

Restrict $Q_I W'$ to faces wholly contained in $N_{8a}(v)$ and let $c$ be its boundary. Below distance $8a - 4$ from $v$, the cutoff retains every incident face; a surviving bit of $c$ there requires two faces of $W'$ with distinct segment assignments (since $\partial W' = 0$). Each such face of $W'$ (incident to a surviving edge below distance $8a - 4$ from $v$) lies within $B_0$ of $z$ by Subsection~\ref{app:graphical_loc}, since both $*$ and any boundary edge of $B_I, B_{I'}$ outside the prescribed $20a$-ball lie too far from $v$ (the latter at distance at least $20a$ from $v$). Hence the edge lies within $B_0 + 3 < a/2$ of $z$, and the anchors of its incident faces lie within $8a + B_0 + 6$ of $v$, hence on $I \cup I'$ by isometry; distinct assignments then force distance at most $2a$ from $v$ just as above.

Consequently, the inner portion of $c$ within distance $2a$ of $v$ is separated from the remainder of $c$ by at least $6a - 5 > 2A_0 + 20$ and lies far enough from $*$ to bound separately in $P$ by Subsection~\ref{app:graphical_loc}. Adding this inner boundary to $z_1$ at every treated junction produces a cycle $z_2$ with the same label (the added inner boundaries are mutually disjoint by isometry and segment lengths $\ge 100a$). At any edge within $2a$ of $v$ and $a/2$ of $z$, all anchors lie on $I \cup I'$ and~\eqref{eq:d_moves} holds even when $Q_I$ is full or empty, giving
\begin{equation}
  (z_2)_e = (z_1)_e + (\partial Q_I W')_e = (\partial Q_I D')_e.
\end{equation}
No other edges change. Every edge of $z_2$ at distance strictly greater than $2000a$ from $O$ now lies in $J_L$, with label preserved.

\paragraph*{Detours.}
While $z_2$ contains an unsafe edge at distance strictly greater than $b_0$ from $O$, follow a simple cycle of $z_2$ containing that edge in both directions from one of its endpoints $x$ until first hitting the layer $j$ given by~\eqref{eq:d_radii}. Up to those hits, every traversed edge lies within ambient radius $L$ of $x$, hence beyond $2000a$ from $O$, and therefore belongs to $J_L$. If the layer is never hit, delete the entire simple cycle inside $N_L(x)$; otherwise replace the intervening arc between the two hits by a safe path in $N_L(x)$ (trivial if the hits coincide). The resulting even difference lies inside $N_{L+2}(x)$ and therefore has zero label by the shortest-path tree argument. Each step removes at least one target unsafe edge and adds only safe edges, yielding spanning representatives $z_i$ that are completely safe beyond distance $b_0$ from $O$.

\subsection{Contraction and two short-chain tests}
\label{app:graphical_short}

Set
\begin{equation}
  \begin{gathered}
    b = 5000a, \quad K_* = N_b(*), \quad K = N_b(O), \\
    P_b = 32V(b), \quad C_R = 8V(R + 6), \\
    c = \min\left\{\frac{1}{b + 1},\; \frac{1}{4C_R}\right\}, \quad D_* = \lfloor c\delta \rfloor.
  \end{gathered}
\end{equation}
Define a graph contraction $\pi$ by deleting all internal edges of $K$ and identifying all vertices of $K$ to a single star vertex (isolated if necessary). Preserve edge identities on surviving edges, and mark every surviving edge that was originally incident to $K \setminus K_*$. Every vertex of $K \setminus K_*$ lies within distance $b$ of $O \setminus \{*\}$ along paths avoiding $*$, so $|K \setminus K_*| \le 8tV(b)$. At most $4 \cdot 8tV(b) = P_b t$ edges touch $K \setminus K_*$ (including deleted edges), so the number of marked surviving edges satisfies $T_* \le P_b t$.

Contraction preserves vertex parities by the degree sum. Quotient the label space $H$ by the image under $\lambda$ of internal cycles of $K$ (which form $\ker\pi$ on $Z_1(G)$). Because every internal cycle of $K$ avoiding edges incident to $K \setminus K_*$ lies entirely inside $K_*$ and therefore has zero label by $2b + 1 < \delta$ from~\eqref{eq:d_safe}, this quotient reduces label rank by at most $P_b t$. Extend the resulting label map $\mu$ linearly to all cycles of the contracted graph by basis completion.

Let $\mathcal{Q}$ be the collection of nonempty contracted face boundaries $\pi(\partial f)$ indexed by $f \in F_R$. Each row of $\mathcal{Q}$ is a cycle of size at most $4$ with zero label, and each surviving edge originally had both endpoints at distance at least $b$ from $O$, so by Subsection~\ref{app:graphical_radii} it occurs in at most two rows of $\mathcal{Q}$. The contracted representatives $u_i = \pi z_i$ retain label rank at least $\operatorname{rank}\lambda_0 - P_b t$ and satisfy two short-chain tests:
\begin{equation}
  \begin{aligned}
    q \text{ an unmarked cycle},\ |q| < D_* &\implies \mu(q) = 0, \\
    y \perp \mathcal{Q},\ |y| < D_* &\implies y \cdot u_i = 0 \text{ for all } i.
  \end{aligned}
  \label{eq:d_short}
\end{equation}
For the first implication, lift $q$ by restoring each star incidence and joining its original endpoint in $K_*$ to $*$ inside $K_*$ in at most $b$ steps. No edge has both endpoints at the contracted star, so the lifted cycle has size at most $(b + 1)|q| < \delta$ and hence zero label.

For the second implication, extend $y$ by zero to $G$ and let $T$ be the union of all internal edges of $N_{R+6}(e)$ over edges $e \in \operatorname{supp} y$. Then $|T| \le C_R |y| < \delta/4$ and $\operatorname{dist}(T, O) > 4$. Apply~\eqref{eq:d_localfill} to $z_i$ on $T$ and optimize at its entire boundary. Every selected face $f$ incident to $\operatorname{supp} y$ has all internal equations of $N_R(f)$ prescribed: if those equations are all zero, this directly witnesses $f \in F_R$; otherwise some edge of $z_i$ lies in $N_R(f)$, which is safe because $b - R - 3 > b_0$, again implying $f \in F_R$ by Subsection~\ref{app:graphical_radii}. Hence every face contributing to $z_i$ on $\operatorname{supp} y$ has its boundary in $\mathcal{Q}$ and pairs evenly with $y$.

\subsection{A finite surface and returns through the star}
\label{app:graphical_star}

\noindent\textit{Proof strategy.}---We split the contracted graph into a finite square surface $\Sigma$ of area at most $m$ with primal and dual graphs $G_p, G_f$, clear the dual $200000s$-ball around $*_f$ to obtain fixed representatives $v_i$, and double $\Sigma$ along its boundary to apply the growing-squares inequality~\eqref{eq:d_perim}. This bounds the label span of short far primal arcs through $*_p$ by $6T_*$, preserving label rank at least $\operatorname{rank}\lambda_0 - P_b t - 8T_*$.

Put $r = \lfloor D_* / 10^{11} \rfloor \ge 100$ and $s = 10^4 r$, so that $400000s + 1 < D_*$.

\paragraph*{Splitting.}
Omit all edges absent from every row of $\mathcal{Q}$; such edges are also absent from every $u_i$ by~\eqref{eq:d_short} applied to unit vectors. Associate one abstract unit square to each remaining edge, placing its two primal endpoints at one pair of opposite corners and its two incident row names from $\mathcal{Q}$ at the other pair of opposite corners. Each missing second row and each primal star occurrence becomes a distinct \emph{dummy} corner; all other corners are \emph{real}.

Sides carrying a given pair of real primal and real dual names occur evenly by row parity. Pair and glue them matching corner colors, leaving all sides touching dummy corners free. Each real vertex or row name splits into connected links—circles or intervals of at most $4$ sectors by degree or row size—while every dummy corner has a single sector. The resulting finite square surface $\Sigma$ has area at most $m$. Taking the primal and dual diagonals of all squares defines graphs $G_p$ and $G_f$ sharing the same edge index set; inside each graph separately, identify all dummy corners of that color to a single star vertex $*_p$ or $*_f$ (possibly isolated). Distinct real names and at most one dummy per color per square exclude loops.

Matched sides stay glued at both split endpoints. Each split real primal incidence vector has size at most $4$ and overlaps every original row of $\mathcal{Q}$ evenly; hence every $u_i$ has even parity at every real vertex of $G_p$ by~\eqref{eq:d_short}, and therefore also at $*_p$. Similarly, the split real dual incidence rows $\mathcal{Q}'$ are primal cycles. Pull $\mu$ back to $Z_1(G_p)$ by forgetting primal vertex splitting. Unmarked split rows have zero label by~\eqref{eq:d_short}; quotient out the labels of split rows touching marked edges at rank cost at most $2T_*$, keeping the notation $\mu$. Each original row of $\mathcal{Q}$ sums its split pieces, and real parities force star parity, so
\begin{equation}
  Z_1(G_f) = (\operatorname{span}\mathcal{Q}')^\perp \subseteq (\operatorname{span}\mathcal{Q})^\perp.
\end{equation}
Consequently, dual cycles in $G_f$ shorter than $D_*$ annihilate every $u_i$ even after adding split rows. Moreover, at any real vertex of $\Sigma$, any two side neighbors can be joined along its link by at most $4$ opposite-color diagonals without passing through an internal dummy (since dummy neighbors occur only at interval endpoints).

\paragraph*{Dual clearance.}
In the induced dual $200000s$-ball centered at $*_f$, integrate each $u_i$ along a shortest-path tree with potential $0$ at $*_f$. Every fundamental cycle is shorter than $D_*$, so every internal edge bit equals the difference of endpoint potentials. Extend these potentials by zero outside the ball and add the indicated real split rows of $\mathcal{Q}'$ to $u_i$. The resulting fixed primal cycles $v_i$ preserve all labels and short dual pairings, while every surviving or newly created edge has both dual endpoints at distance at least $200000s$ from $*_f$ (all internal edges cancel).

\paragraph*{Short returns.}
Define an \emph{arc} to be a primal walk in $G_p$ from $*_p$ to $*_p$ with no intermediate visit to $*_p$, evaluated modulo $2$. Call an edge \emph{far} if both of its dual endpoints lie at distance at least $10^5 s$ from $*_f$. We show that labels of arcs of length at most $4s$ using only far edges span at most $6T_*$ dimensions.

Only the first and last traversals of an arc can be marked. Short unmarked arcs have zero label by~\eqref{eq:d_short}. For each fixed marked edge, all arcs of length at most $6000s$ traversing that single marked edge have identical labels, because the difference of any two is an unmarked cycle of length at most $12000s < D_*$ (accounting for at most $T_*$ dimensions across all marks). If a twice-marked arc has an internal real vertex within $5000s$ primal steps of an unmarked dummy without intermediate star visits, split the arc there using that connecting path twice: both resulting pieces fall into the zero-mark or one-mark groups.

Select $\ell$ remaining far arcs of length at most $4s$ whose labels form a basis modulo the groups above. Undo the star identifications. Each selected path joins two distinct marked dummies (repeating a marked edge leaves a short unmarked cycle) and contains a real internal vertex. Form the double of $\Sigma$ by gluing two copies along their free boundaries (leaving two copies of closed components); all interval links become circles. Grow square neighborhoods as in Subsection~\ref{app:graphical_perim} starting from all squares traversed by the $\ell$ paths inside one copy of $\Sigma$. Because each initial component contains at least two distinct marked dummies and growth can only merge components,
\begin{equation}
  p_0 \le 16s\ell,
  \qquad
  \beta_0(U_x) \le \frac{T_*}{2}.
\end{equation}

Extend $\mu$ linearly to all primal $1$-chains and assign these values to the primal diagonals triangulating the squares of $\Sigma$. Around each dual link, assign side values successively starting from $0$ so that every triangle sums to $0$; circular links close consistently because their primal diagonals sum to a split row of zero label, and each side has a unique dual endpoint. Copy these weights symmetrically to the double. Values still annihilate boundaries after any subdivision (split edge values preserving sums, integrate around each original triangle to local potentials, and extend inside by potential differences). Before star identification, the endpoint boundary map on the $\ell$ paths has rank at most $T_*$, so its kernel supplies $\ell - T_*$ closed combinations in every $U_x$ whose evaluations under $\mu$ are linearly independent by independence of the arc labels. Hence $\beta_1(U_x) \ge \ell - T_*$.

Through $H = 100s$ growth steps, only doubled real boundary vertices can have negative defect $\kappa(v)$, each of magnitude at most $4$, and every such vertex had a dummy neighbor along a free side prior to doubling. Fold back to $\Sigma$: every square reached in $100s$ steps lies within $100s$ vertex-sharing square steps of a traversed square. Starting from a real primal vertex on an initial arc, two side steps per square reach any corner of a final square, and hence an adjacent dummy corner in at most $2(100s + 1) + 1 < 500s$ side steps.

Eliminate any internal primal dummy along this side walk by erasing backtracks or passing through the opposite real corner of its unique square. A first dual dummy cannot occur: comparing successive dual neighbors across real primal links starting from a known far dual neighbor loses at most $4(500s + 1) < 10^5 s$ in dual distance. An unmarked primal dummy destination would yield a path of at most $2000s < 5000s$ primal steps avoiding $*_p$ (converting alternating step pairs through real dual links without internal dummies), already excluded by construction. Hence only marked primal dummies can appear as such neighbors. Each marked primal dummy has two boundary sides, so the total negative defect magnitude is at most $8T_*$.

Propagation yields $\beta_2(U_x) \le \beta_0(U_x)$ even in the presence of closed components. Thus $\chi(U_x) \le 2\beta_0(U_x) - \beta_1(U_x) \le 2T_* - \ell$, and~\eqref{eq:d_perim} at $H = 100s$ yields
\begin{equation}
  0 \le 16s\ell + 100s\bigl(8(2T_* - \ell) + 16T_*\bigr)
    = 3200sT_* - 784s\ell.
\end{equation}
Hence $\ell \le 5T_*$, giving at most $6T_*$ dimensions together with the single-mark group. Quotienting $H$ by this arc-label span leaves the fixed cycles $v_i$ with label rank at least
\begin{equation}
  \operatorname{rank}\lambda_0 - P_b t - 8T_*.
  \label{eq:d_star}
\end{equation}
When $t = 0$, there are no marked edges and~\eqref{eq:d_short} alone kills all short returns.

\subsection{Packing and simultaneous cuts}
\label{app:graphical_pack}

\noindent\textit{Proof strategy.}---We choose a maximal $r$-separated set of centers among used endpoints far from $*_p$ and prove local Euclidean area monotonicity~\eqref{eq:d_pack} on intrinsic balls inside $\Sigma$. This bounds the neighborhood multiplicity $N$ of centers and caps the count of dense ``thick'' centers by $O(m/r^2)$ in~\eqref{eq:d_cuts}; around every remaining sparse ``thin'' center we select a small cut at radius $j \in [2r, 3r]$ separated from prior cuts, decompose cut crossings into short dual cycles orthogonal to all split rows, and simultaneously pair and replace crossings to strip all thin regions with zero label loss.

Call an edge of $G_p$ \emph{used} if it appears in at least one fixed representative $v_i$. Among all endpoints of used edges at primal distance strictly greater than $s$ from $*_p$, choose a maximal set of \emph{centers} at pairwise primal distances strictly greater than $r$.

\paragraph*{Interior area.}
Equip $\Sigma$ with its intrinsic Euclidean path metric $\rho$ defined by finite polygonal curves. In any used square incident to a center, primal distance to $*_p$ is at least $s$ and dual distance to $*_f$ is at least $200000s$. Starting from this square and comparing successive same-color neighbors along any side walk via intervening links, a first dummy cannot appear within $400r + 4$ steps because total distance loss is at most $4(400r + 5) < s$.

Between vertices of a polygonal curve, replacing each square traversal by a shorter boundary route and erasing partial-edge backtracks increases length by a factor of at most $2$ (adjacent sides have route length at most $\sqrt{2}$ times chord length, while opposite sides have route length at most $2$ for chord length at least $1$). Any boundary point within intrinsic radius $200r$ of a center would allow one additional unit step along a free side to a dummy, producing a forbidden side walk even with small approximation error.

For the intrinsic open ball areas $V_x(\cdot)$ centered at a center $x$ and any $0 < u < v \le 200r$, we claim
\begin{equation}
  V_x(v) \le \pi v^2,
  \qquad
  V_x(u) \ge \left(\frac{u}{v}\right)^2 V_x(v).
  \label{eq:d_pack}
\end{equation}
Each component of $\Sigma$ is compact (a finite union of compact square images). Constant-speed curves approaching the infimal length admit a subsequence converging at all rational times by diagonal extraction, hence uniformly by bounded speed; partition sums show that the limit minimizes length. Minimizing geodesics are locally straight inside flat charts and cannot pass through an interior cone point of total angle strictly less than $2\pi$ (a sector of angle strictly less than $\pi$ admits a shortcut).

Develop minimizing initial tangent vectors of length strictly less than $v$ inside the initial cone sector at $x$ (of total angle at most $2\pi$, since $q_x \le 4$). Their endpoints cover the open $v$-ball except possibly $x$ and finitely many cone points. Beyond its initial cone chart, a minimizing geodesic to a flat point splits by compactness into finitely many straight segments inside flat charts; these charts meet finitely many side segments, giving finitely many side crossings except for travel along sides. Directions running along sides or hitting developed vertices are countable and have null image by finite unfoldings, and endpoints lying on square sides likewise form a null set. For each remaining finite crossing sequence, development is an isometry into the final flat chart, and minimization is measurable because curve length equals continuous distance. Summing over these countably many pieces, the minimizing tangent domain $D_v$ satisfies $V_x(v) \le |D_v| \le \pi v^2$.

Moreover, the exponential endpoint map is injective on the rescaled domain $(u/v)D_v$: if two prefixes met at the same point, they would have equal minimizing length, and substituting one prefix into the other's minimizing continuation would create a shortenable corner unless their incoming directions coincided, in which case backward uniqueness across flat charts identifies the prefixes. Hence $V_x(u) \ge (u/v)^2 |D_v| \ge (u/v)^2 V_x(v)$, proving~\eqref{eq:d_pack}.

\paragraph*{Packing.}
Intrinsic balls of radius $r/100$ about distinct centers are pairwise disjoint: an intersection would yield a dummy-free side walk shorter than $4r/100$, hence primal distance strictly less than $8r/100 < r$ by converting alternating step pairs through dual links. At most $N = 2 \cdot 4200^2$ centers lie within primal distance $10r$ of any center $x$. Indeed, connecting primal paths avoid $*_p$ and lift to diagonals of Euclidean length strictly less than $20r$, so each neighbor's $(r/100)$-ball lies inside the intrinsic $21r$-ball at $x$, which in turn lies inside that neighbor's intrinsic $42r$-ball; by~\eqref{eq:d_pack}, each small ball has area at least $4200^{-2} V_x(21r)$, and summing areas suffices even allowing multiplicity $2$.

Set $\eta = 1/(1000(N + 1))$. Call a center \emph{thick} if its induced primal $5r$-ball contains at least $\eta r^2 / 4$ internal edges, and \emph{thin} otherwise. Every internal edge in the primal $5r$-ball corresponds to a distinct square lying within intrinsic radius $11r$ of the center (following at most $5r$ diagonals of length $\sqrt{2}$ and crossing the square). By~\eqref{eq:d_pack}, each thick center has $(r/100)$-ball area at least $\eta r^2 / (4 \cdot 1100^2)$. Because the total area of $\Sigma$ is at most $m$,
\begin{equation}
  \#\{\text{thick centers}\} \le \frac{8 \cdot 1100^2}{\eta}\,\frac{m}{r^2}.
  \label{eq:d_cuts}
\end{equation}

\paragraph*{Cuts.}
At each thin center successively, choose an integer radius $j \in [2r, 3r]$ whose closed primal ball has at most $\eta r$ outgoing cut edges and whose cut endpoints all lie at primal distance strictly greater than $4$ from every endpoint of all previously chosen cuts. Candidate cut edge sets are pairwise disjoint inside the primal $5r$-ball, so fewer than $r/4$ radii are excluded by cut size. A conflict with a prior cut requires center distance at most $6r + 6 \le 10r$. Each prior cut edge whose nearer endpoint lies at distance $t_0$ from the new center excludes only $t_0 - 5 \le j \le t_0 + 5$ (since new cut endpoints occupy layers $j$ and $j + 1$). Thus fewer than $r/4 + 12N\eta r < r + 1$ radii are excluded overall, guaranteeing a valid choice (empty cuts qualify).

Inside each chosen cut, relate any two cut edges belonging to the same connected piece of a split row of $\mathcal{Q}'$ in $G_p$, and take the transitive closure. Every split-row piece is an even subgraph and therefore crosses the cut evenly (by summing degrees inside the ball), with all its crossing edges lying in a single equivalence class. Thus each class $K'$ is orthogonal to all split rows—a dual cycle in $G_f$ of size at most $\eta r < D_*$—and consequently intersects every fixed representative $v_i$ evenly.

Any two endpoints of edges in $K'$ can be joined by a primal walk of length at most $4|K'|$ by following a simple chain of related edges using at most $4$ steps per connecting split-row piece (or the edge itself for a singleton). By endpoint separation strictly exceeding $4$, no constituent path crosses any other cut; hence all endpoints of $K'$ have identical membership in every other chosen ball.

Assign each vertex of $G_p$ to the first chosen thin-center ball containing it, or to the exterior if none contains it. Every crossing between distinct regions uses a unique cut. Inside any class $K'$, either an earlier ball containing all endpoints hides every crossing, or all edges of $K'$ cross between the same two regions. For each original $v_i$, simultaneously pair its crossings within each such active class $K'$ and replace each pair by primal walks joining the two endpoints on each side of the cut, each of length at most $4\eta r$. Each difference cycle has length at most $2 + 8\eta r < D_*$ and is unmarked because it stays within distance $3r + 1 + 4\eta r \le 4r$ of the thin center; hence~\eqref{eq:d_short} preserves the label $\mu$.

Assign each replacement walk to the region of its endpoints (even if it leaves that region) and retain uncrossed edges in their own regions. Each region's resulting chain is even because paired half-edges are replaced at their endpoints and walks contribute even interior degrees. A thin region's chain stays within distance $3r + 4\eta r \le 4r$ of its own center; its fundamental tree cycles have length at most $8r + 1 < D_*$ and avoid marked edges, so only the exterior chain contributes to $\mu(v_i)$.

\subsection{Rank on the graph of centers}
\label{app:graphical_centers}

Every step of an exterior chain (either an original exterior edge or a replacement walk) has length at most $r$ and both endpoints on originally used edges. Fix one shortest primal attachment path per used endpoint: to $*_p$ if its distance to $*_p$ is at most $s$, and otherwise to a thick center within distance $r$ (maximality supplies a center within $r$, and a thin center would have captured the vertex inside its ball). Append the fixed attachments at both ends of every exterior step. By endpoint parity all attachments cancel, decomposing the exterior chain into an even multiset of primal walks between centers (including $*_p$).

Walks with two, one, or zero thick endpoints have lengths at most $3r$, $s + 2r$, and $2s + r$, respectively. Only original steps and star attachments can touch $*_p$, and only at their endpoints. Every edge of these walks is far: starting from a used real endpoint (which has a known dual neighbor at distance at least $200000s$ from $*_f$), comparing to either dual corner of the next square through the real primal link and iterating along at most $4s + 2$ steps loses at most $4(4s + 2) < 10^5 s$ in dual distance, without crossing identified dummies (original edges already satisfy the clearance).

Discard all walks whose two endpoints coincide: at a thick center these are unmarked cycles of length at most $3r < D_*$, while at $*_p$ splitting at visits decomposes them into far arcs shorter than $4s$, killed by Subsection~\ref{app:graphical_star}. For each unordered pair of distinct endpoints (thick centers or $*_p$) connected by any such walk, substitute one fixed actual walk across all representatives. Any two walks between the same two thick centers differ by an unmarked cycle of length at most $6r < D_*$; for a thick-to-star pair, concatenating out and back has length at most $2s + 4r < 4s$, again splitting into killed far arcs. Because only closed cycles are evaluated, labels are preserved.

Modulo $2$, the unordered pairs form cycles in a simple graph on the thick centers together with $*_p$. Substituting the fixed walks maps the cycle space of this simple graph linearly into $Z_1(G_p)$ by endpoint cancellation, and its label image contains every $\mu(v_i)$. Each thick center has at most $N$ thick neighbors within distance $3r$ and at most $1$ neighbor at $*_p$. Counting edges in this simple graph and combining~\eqref{eq:d_star} with~\eqref{eq:d_cuts} yields
\begin{align}
  \operatorname{rank}\lambda_0
  &\le P_b t + 8T_* + (N + 1)\,\#\{\text{thick centers}\} \nonumber\\
  &\le 9P_b t + (N + 1)\frac{8 \cdot 1100^2}{\eta}\,\frac{m}{r^2}.
  \label{eq:d_centers}
\end{align}

\subsection{Terminating finite searches and constants}
\label{app:graphical_search}

To certify that $C_0$ and $C_1$ are effective absolute constants, we specify terminating finite searches over \emph{unstarred} graphs only (regularity depends solely on vertex degree, face lengths, and full ambient links; in the incidence graph $G$ we declare $*$ irregular, transferring multiplicity beyond $R + 6$ and detours beyond $4L + 20$ via induced balls, while escape is used solely in unstarred limits).

For any radius $q'$, enumerate all connected labeled simple graphs of maximum degree at most $4$ on at most $V(q')$ vertices with a root $x$ of eccentricity at most $q'$. Test each incident edge oriented from $x$, enumerating every total order on all triangles and quadrilaterals (including chorded ones) and all required face indicator bits. Evaluate safety and membership in $F_l$ directly from their definitions by enumerating all witness subsets and allowed flips with full boundary equations; no exterior completion is needed.
\begin{enumerate}
  \item Choose the least integer $R \ge 10$ excluding three distinct incident $F_R$-faces on any root edge at search radius $q' = R + 6$ (radius $2 + R + 2$ already captures all contributing faces). Set $w = 4R + 20$.
  \item Choose the least integer $L \ge 10w$ satisfying~\eqref{eq:d_radii} for every unsafe $J_L$ root edge at search radius $q' = 4L + 20$. For edges meeting $N_L(x)$, testing $F_L$ requires radius $2L + 4$ and testing safety requires radius $L + w + 3$; walks of length at most $L$ from $x$ remain in $N_L(x)$ and determine all relevant layers, and connectivity by safe paths of arbitrary length inside $N_L(x)$ is decidable finitely. Both searches terminate by Subsection~\ref{app:graphical_radii}.
  \item Put $h = 10L + 500$ and $M = 20h$. For integers $q > 10M$, search at radius $q' = q + M + 10$ over rooted graphs possessing a vertex at distance exactly $4M$ from $x$. Try each face through $x$ as a distinguished face, mark all visible faces for each chain, and impose zero boundary on all internal edges of $N_q(x)$ (including crossing faces in every sum). Letting $\mathcal{I}$ denote the faces wholly inside $N_q(x)$, test all flips in $\mathcal{I}$ for full optimality and all flips in $\mathcal{I} \cap P$ for restricted $P$-optimality. Search for either violating configuration:
  \begin{itemize}
    \item a $P$-optimal chain selecting the distinguished face and containing no frozen face in $\mathcal{I}$;
    \item a $P$-optimal chain agreeing with the sum of two fully optimal chains on every frozen face in $\mathcal{I}$ while differing at the distinguished face.
  \end{itemize}
\end{enumerate}

At the least $q$ excluding both configurations, set $A_0 = B_0 = q + M + 10$. Equations require radius $q + 2$ and frozen status requires radius $q + M + 2$. Rooting at a violating face yields a valid test instance whenever $*$ lies outside the buffer, because $\partial D' = \partial U + \partial V$ and diameter $> 10M$ ensures eccentricity $> 5M$, supplying the distance-$4M$ witness.

Persistent failures of either type as $q \to \infty$ produce a rooted limit retaining the distance-$4M$ witness. By the triangle inequality every vertex has eccentricity at least $2M > h$, sufficient for flip propagation since $2h + 1 < M$. Every fixed boundary equation, frozen status, and finite flip test stabilizes in the limit, and Subsection~\ref{app:graphical_loc} excludes both infinite limits using only homogeneity, $P$-optimality, and frozen agreement (in finite limits, delete homogeneous full optima and then remaining chains supported in $P$). Thus search~(3) terminates as well.

With the resulting finite parameters, set
\begin{align}
  \delta_0 &= 2 + \max\biggl\{20M + 1,\; 1000a, \nonumber\\
    &\qquad\qquad 16(200a + 1)V(30a),\; \frac{200 \cdot 10^{11}}{c}\biggr\}, \nonumber\\
  C_0 &= \max\left\{\delta_0^2,\; (N + 1)\frac{8 \cdot 1100^2}{\eta}\left(\frac{4 \cdot 10^{11}}{c}\right)^2\right\}, \nonumber\\
  C_1 &= 9P_b = 288 V(b).
\end{align}
Clearly $C_0 \ge \delta_0^2 \ge 16$ and $C_1 > 0$. For $\delta \ge \delta_0$, condition~\eqref{eq:d_safe} holds, $r \ge 200$, and applying $\lfloor y \rfloor \ge y/2$ twice for $y \ge 2$ yields $r \ge c\delta / (4 \cdot 10^{11})$. Equation~\eqref{eq:d_centers} then gives~\eqref{eq:d_lemmaA1}. For $\delta < \delta_0$, the trivial bound $\operatorname{rank}\lambda_0 \le m \le \delta_0^2 m / \delta^2 \le C_0 m / \delta^2$ suffices. This completes the proof of Lemma~\ref{lem:graphical_linear} and therefore of Theorems~\ref{thm:graphical} and~\ref{thm:fixed_axes}.

%% file: app_e_subsystem.tex
\section{Subsystem Code Boundaries, Optimal Weight-2 Degree-4 Construction, and Weight-2 CSS Obstruction}\label{app:subsystem}

This appendix establishes the complete proofs of all parts of
Theorem~\ref{thm:subsystem}: the structural relations and low-weight
gauge-fixing obstructions (Sec.~\ref{app:sub_fixing}), the regional
Lagrangian measurement formalism and two-axis weight-4 bounds
(Sec.~\ref{app:sub_regional}), the auxiliary-vertex pairing graph, auxiliary
rank lemma, and regional deletion engine proving the weight-4 center and
linear gauge-budget bounds (Sec.~\ref{app:sub_cycle}), and the exact
low-weight, degree-4, center-weight-5, and weight-2 CSS thresholds together
with the simplex counterexample family (Sec.~\ref{app:sub_thresholds}).

\subsection{Protected classes and gauge fixing}\label{app:sub_fixing}

In the Pauli space $V_n=\mathbb{F}_2^{2n}$ modulo phase, equipped with the
symplectic pairing $[\,\cdot\,,\,\cdot\,]$ and physical site weight $|x|$,
put
\begin{align*}
 S &= G\cap G^\perp, & s &= \dim S, \\
 m &= \dim G = s+2r = n-k+r, & k &= n-s-r > 0.
\end{align*}
Here $G$ is the gauge space, $r$ counts the gauge qubits, and $2r$ is the
Gram rank of any spanning list of $G$. Spanning lists for the gauge group and
stabilizer center have maximum check weights $w$ and $b_S$ and maximum
physical degrees $D_G$ and $D_S$, respectively; these upper bounds are
inherited by basis subsets. A two-axis list uses at most two distinct Pauli
axes at each physical site.

The center, dressed, and bare distances $d_S$, $d$, and $d_b$ minimize the
physical weight on $S^\perp\setminus S$, $S^\perp\setminus G$, and
$G^\perp\setminus S$, respectively. Since $S^\perp=G+G^\perp$, inclusion
yields the canonical isomorphism $G^\perp/S\simeq S^\perp/G$ of binary
dimension $2k$. These distances obey
\begin{align*}
 d_S &= \min\{\gamma_G,d\} \le d \le d_b \le d+2r(w-1), \\
 \gamma_G &= \min_{x\in G\setminus S}|x|, \qquad \min\varnothing = \infty.
\end{align*}
Partitioning $S^\perp\setminus S$ according to membership in $G$ gives the
first equality. For the upper bound on $d_b$, correct a minimum-weight
dressed logical operator to a bare logical operator using $2r$ gauge rows
forming a basis of $G$ modulo $S$. Their symplectic Gram matrix is
invertible and splits into blocks according to the connected components of
intersecting supports. Components disjoint from the dressed word contribute
zero correction. Traversing each remaining component starting from a row
that intersects the dressed word adds at most $w-1$ sites per row, giving
$d_b\le d+2r(w-1)$.

Two elementary constructions illustrate strict separations among
$d_S,d,d_b$. First, adjoining $r>0$ free gauge qubits to the four-qubit code
generated by $XXXX,ZZZZ$ gives $k=d=d_b=2$ with $d_S=1$. Second, for a
zero-center example with linear bare distance, start from an asymptotically
good subsystem family constructed in Sec.~\ref{app:sub_thresholds}. By
nondegeneracy of the symplectic form, adjoin single-site $X$ and $Z$
operators whose syndromes on $S$ form a basis of $S^*$. These singletons
are linearly independent modulo $G$. In the enlarged gauge space $G'$,
pairing with $S$ forces any new central vector into $G$, pairing with $G$
then puts it in $S$, and pairing with the adjoined singletons forces it to
vanish. Thus $S'=0$, $r'=r+s$, and $k'=k$. Since $(G')^\perp\subseteq G^\perp$
avoids nonzero elements of $S$, the bare distance $d'_b\ge d_b$ stays
linear in $n$, yet $d'=1$ because $G'$ omits a single-qubit operator.

Any isotropic gauge fixing $L\le G$ of rank $s+r$ contains $S$ and is
Lagrangian modulo $S$. Hence $G\cap L^\perp=L$ and $d\le d_L\le d_b$.
However, a weight-4 subsystem gauge group need not admit any gauge fixing
generated by checks of weight at most four, so stabilizer weight-4 bounds do
not reduce subsystem weight-4 bounds to gauge fixing:
\begin{itemize}
 \item \emph{The $3\times 3$ grid.} Take the three full-row $X$ checks and
 three full-column $Z$ checks on a $3\times 3$ grid. These six generators
 are independent with cross-Gram rank one, giving $(s,r,k)=(4,1,4)$.
 Selecting $a$ rows and $b$ columns yields weight $3a+3b-ab$. Only the six
 generators themselves have weights between one and four, giving a maximum
 commuting rank of at most three among low-weight gauge products, versus
 the rank five required for a gauge fixing. Products of parallel pairs lie
 in $S$ and detect every single-site error, while an $XX$ pair in one
 column is a bare logical operator, so $d=d_b=2$.
 \item \emph{Subdivided $K_{3,3}$.} Subdivide every edge of $K_{3,3}$ once,
 placing physical qubits on all $15$ vertices and gauge generators on all
 $18$ half-edges with distinct Pauli axes assigned to the incident edges at
 each vertex. Restriction to the nine subdivision sites shows that the $18$
 rows are independent. Writing $B$ for the vertex--edge incidence matrix,
 the Gram matrix $B^TB$ has binary rank $14$ because path sums span the
 even-weight space $\operatorname{im}B$, which is disjoint from the
 all-ones constant kernel $\ker B^T$ on $15$ vertices. Hence
 $(s,r,k)=(4,7,4)$.

 Among all $2^{18}$ gauge products, form the graph whose vertices are the
 distinct nonzero products of weights one through four, joining commuting
 pairs. This $231$-vertex graph has maximal clique counts
 $18$, $70\,212$, $714\,114$, $122\,472$, and $7\,941$ at binary ranks
 $5,6,7,8,$ and $9$, respectively, and zero at all other ranks. Every
 clique extends to a maximal clique, so the maximum commuting rank
 attainable by weight-$\le 4$ gauge elements is $9$, strictly short of the
 fixing rank $11$. To reproduce this count by Bron--Kerbosch pivoting,
 initialize the current clique $C=\varnothing$, candidate set $P$ equal to
 all $231$ vertices, and excluded set $X=\varnothing$. Whenever
 $P=X=\varnothing$, record the binary rank of $C$. Otherwise choose a pivot
 $u\in P\cup X$ maximizing $|P\cap N(u)|$, where $N(u)$ is the open
 neighborhood of $u$; for each $v\in P\setminus N(u)$, recurse on
 $(C\cup\{v\},\,P\cap N(v),\,X\cap N(v))$ and then move $v$ from $P$ to
 $X$. Every unprocessed maximal extension must contain either $u$ or a
 nonneighbor of $u$, since otherwise it could be enlarged by $u$.
\end{itemize}

\subsection{Regional measurements and two-axis weight-4 subsystem bounds}\label{app:sub_regional}

Put $\gamma=\tfrac{1}{2}+3e^{-2}$ and let $\delta_H=\sum_A(4-|A|)$ denote
the total weight deficit on the chosen basis of $H\in\{S,G\}$. We recall
the weight-4 subsystem bounds of Theorem~\ref{thm:subsystem} to be proved
across Secs.~\ref{app:sub_regional} and~\ref{app:sub_cycle}:
\begin{enumerate}
 \item If $b_S\le 4$, with arbitrary gauge weights and any $r$, then
 \begin{gather*}
  k\ln d \le n, \qquad (k+r)\ln d_S \le n, \\
  d_b \le (2r+1)\exp\!\left(\frac{n}{k-r}\right) \quad (k>r),
 \end{gather*}
 and for a two-axis center basis under $b_S\le 4$,
 $kd\le n-r-\delta_S/4$, with equality attainable.
 \item If each gauge generator has weight at most four (with no further
 bound on the number of noncentral rows, their combined support, column
 degree, or center weight), then
 \begin{align*}
  (k-21r)\ln d &\le \gamma n, \\
  k &\le \frac{n}{\ln d_b}+\frac{40(n+4m)}{\ln(1+n/r)} \quad (d_b>1),
 \end{align*}
 where the second summand is zero at $r=0$, and for a two-axis gauge basis
 under $w\le 4$, $(k-r)d_b\le n-\delta_G/4$. Consequently,
 $r\ge (k-\gamma n/\ln d)_+/21$ for $d>1$ (where $x_+=\max(x,0)$); if
 $k/n\ge R>0$ and $d_b\to\infty$, then $m\le 2n$ yields
 $\ln(1+n/r)\le 720/R$ eventually, forcing $r=\Omega(n)$; and two-axis
 gauges force $\liminf r/k\ge 1$.
\end{enumerate}

\noindent\textit{Proof strategy.}---We first characterize how measuring a
local Lagrangian subspace $M$ on a region $U$ updates the stabilizer center,
gauge group, and lifted bare or dressed logical classes. Using this
projection algebra, a continuous-time two-axis charging clock immediately
yields both two-axis bounds $kd\le n-r-\delta_S/4$ and
$(k-r)d_b\le n-\delta_G/4$, while setting up the regional deletion framework
used for arbitrary Pauli axes in Sec.~\ref{app:sub_cycle}.

\begin{proof}[Proof of regional projection and two-axis bounds]
\textit{Regional measurements.}---On a region $U$ of $a$ physical sites,
choose a local Lagrangian subspace $M\le V_a$ and identify it with its zero
extension into $V_n$. Let $\pi$ delete the coordinates on $U$, and let
overbars denote zero extension from the complement onto $V_n$. For any row
space $H\le V_n$, define the projected space
\begin{align*}
 H' &= \pi(H\cap M^\perp), \\
 \dim H' &= \dim H - a + \dim(M\cap H^\perp) - \dim(M\cap H).
\end{align*}
Indeed, the commutation constraints with $M$ have rank
$a-\dim(M\cap H^\perp)$ on $H$, while local self-duality ($M=M^\perp$ on
$U$) identifies the kernel of $\pi$ on $H\cap M^\perp$ as $M\cap H$.
Therefore
\begin{align*}
 (N - a - \dim H') &- (N - \dim H) \\
 &= \dim(M\cap H) - \dim(M\cap H^\perp),
\end{align*}
so length minus rank cannot decrease whenever $M\cap H^\perp\subseteq H$,
that is, whenever $M$ contains no bare logical operator relative to $H$.
Moreover, every $y\in(H')^\perp$ lifts to a vector $\bar y+u\in H^\perp$
with $u\in M$: the linear functional $[\bar y,\,\cdot\,]$ vanishes on
$H\cap M^\perp$ and hence agrees on $H$ with $[u,\,\cdot\,]$ for some
$u\in M$. If a lift $\bar y+u$ lies in $H$, then $\bar y+u\in H\cap M^\perp$
forces $y=\pi(\bar y+u)\in H'$.

To track dressed logical classes, update $H=S$. In the symplectic quotient
$V=S^\perp/S$, define
\[
 A = G/S, \qquad J = \big((M\cap S^\perp)+S\big)/S.
\]
The projected rows in $S'$ pairwise commute, and $\dim S'=s-a+\dim J$ since
$\dim(M\cap S^\perp)-\dim(M\cap S)=\dim J$. We claim that there is a
canonical symplectic isomorphism
\[
 (S')^\perp/S' \simeq J^\perp/J.
\]
Indeed, $S^\perp\cap M^\perp$ maps onto $(S')^\perp/S'$ by the lifting
property above, and maps onto $J^\perp/J$ because adding $S$ yields
$S^\perp\cap(M\cap S^\perp)^\perp$, whose image modulo $S$ is $J^\perp$.
Both maps have the exact same kernel $(S\cap M^\perp)+(M\cap S^\perp)$: a
vector in $S^\perp\cap M^\perp$ projects into $S'$ precisely after
subtracting an element of $S\cap M^\perp$ with the same projection (leaving
a vector supported on $U$ inside $M^\perp\cap S^\perp=M\cap S^\perp$), and
lies in $J$ modulo $S$ precisely when it differs from an element of
$M\cap S^\perp$ by a stabilizer in $S\cap M^\perp$. Because restrictions to
$U$ lie in the isotropic space $M$, deleted coordinates pair to zero, so
the bijection preserves the symplectic form.

If $J\not\subseteq A$, then some measured product in $M\cap S^\perp$ lies
outside $G$ and is therefore a dressed logical operator. Otherwise
$J\subseteq A$ is isotropic inside the nondegenerate subspace $A$, giving
the orthogonal decomposition
\[
 J^\perp/J = \big((A\cap J^\perp)/J\big) \perp A^\perp.
\]
The first summand has dimension $2(r-\dim J)$ and preimage
$G'=\pi(G\cap M^\perp)$ on the surviving sites, since any lift representing
a class in $(A\cap J^\perp)/J$ lies in $G$. Thus $S'$ is precisely the
center of $G'$, the logical dimension $k=\tfrac{1}{2}\dim A^\perp$ is
unchanged, and every commuting lift of a new dressed logical operator in
$(S')^\perp\setminus G'$ is an original dressed logical operator in
$S^\perp\setminus G$.

\textit{Two-axis bounds.}---To prove the two-axis bounds in
Theorem~\ref{thm:subsystem}, process either $H=G$ with $p=k-r>0$ (note that
for $k\le r$, $(k-r)d_b\le k-r\le n-\delta_G/4$ holds immediately) or $H=S$
with $p=k$. At each physical site $i$ and local axis $P\in\{X,Z\}$, let
$h_{iP}$ count occurrences of $P$ among the current rows. Assign each slot
$(i,P)$ a nonnegative cost $c_{iP}$, initially $c_{iP}=1$, and charge a
Pauli vector $x$ the sum of $c_{iP}$ over all slots with $[x,P]=1$ at site
$i$. Initially this cost dominates the physical weight $|x|$ (charging $1$ for $X_i, Z_i$ and $2$ for $Y_i$). Advance the clock
$t$ from $0$ until a summand vanishes in
\[
 \Phi(t) = \sum_{i,P}\big(c_{iP}+(h_{iP}-2)t\big).
\]
When the term for slot $(i,P)$ hits zero, measure the complementary axis
$Q\in\{X,Z\}\setminus\{P\}$ at site $i$:
\begin{itemize}
 \item If $h_{iP}=0$, then $Q_i$ commutes with all current rows and has
 charge $c_{iP}=2t$. Stop if $Q_i$ lifts to a bare logical operator of $G$
 (when processing $H=G$) or to a dressed logical operator (when processing
 $H=S$). Otherwise the projection requires no lifting correction.
 \item If $h_{iP}=1$, discard the unique pivot row carrying $P$ at site $i$.
 Lifting by $Q_i$ costs $c_{iP}=t$ and is triggered only when the projected
 vector has odd syndrome with the discarded pivot, which must be witnessed
 by a surviving anticommuting factor of that pivot.
\end{itemize}
Thin the projected list to a basis and add $t$ per lost occurrence to the
corresponding surviving slot costs $c_{jR}$. This pays for the lift at the
witness while leaving every surviving summand $c_{jR}+(h_{jR}-2)t$
unchanged, so the current slot costs continue to upper-bound original lift
weights. Delete both nonnegative terms at site $i$ and exhaust all tied
events at time $t$.

At surviving length $N$, the slope of $\Phi$ is at most
$-4(N-\dim H)\le -4p$, forcing another event. Because $N\ge p$ upon
continuation, the process must halt with a logical witness at some time
$\tau$, costing at most $2\tau$. No event precedes $t=1/2$, and the initial
slope is $-4(n-\dim H_{\mathrm{initial}})-\delta_H$. Evaluating $\Phi$ at
$t=\tau$ yields
\[
 0 \le \Phi(\tau) \le 2n - 4p\tau - \frac{\delta_H}{2} -
 \begin{cases}
  0, & H=G, \\
  2r, & H=S.
 \end{cases}
\]
Dividing by $2$ and using $d_b\le 2\tau$ (for $H=G$) or $d\le 2\tau$ (for
$H=S$) gives $(k-r)d_b\le n-\delta_G/4$ and $kd\le n-r-\delta_S/4$,
respectively. The four-qubit code $XXXX,ZZZZ$ with $r$ adjoined free gauge
qubits attains equality in the center bound.
\end{proof}

\subsection{Cycle counting, auxiliary rank lemma, and regional deletion}\label{app:sub_cycle}

To handle arbitrary Pauli axes in weight-4 subsystem codes, consider $h$
linearly independent commuting rows supported on $N$ \emph{exterior} sites
and $f$ \emph{fixed} qubits. Require every row to have exterior weight at
most four, reduced to at most three for rows that act nontrivially on the
$f$ fixed qubits. Write $h_i$ for the degree of exterior site $i$ and
$\sigma=4h-\sum_i h_i\ge 0$ for the exterior weight deficit. Given a
\emph{frozen} exterior subset $F$, assume the budget inequality
\begin{equation}\label{eq:e_budget}
 N - h - \tfrac{5}{2}f - 2|F| \ge p > 0.
\end{equation}

We first isolate the graph-theoretic estimate controlling auxiliary vertices
that encode anticommutations on the $f$ fixed qubits.

\begin{lemma}[Auxiliary rank bound]\label{lem:auxrank}
Let $G_0$ be a simple graph on $h_0$ nonisolated vertices whose binary
adjacency matrix has rank $\rho$. Partition $E(G_0)$ into edge-disjoint
pieces of minimum degree at least two having vertex orders $p_\ell$ and $b$
leftover single edges. Then
\begin{equation}\label{eq:e_auxrank}
 h_0 - b - \sum_\ell (p_\ell - 2) \le \frac{3\rho}{2}.
\end{equation}
\end{lemma}

\begin{proof}
Index a column basis of the binary adjacency matrix by a subset of $\rho$
vertices. Every vertex outside this basis has at least one neighbor in the
basis, since otherwise its adjacency row would vanish, contradicting the
absence of isolated vertices. Assign each outside vertex to a piece (either
a leftover edge or a larger piece of minimum degree at least two) containing
an edge connecting it to the basis. Give each leftover edge cost $1$ and
each larger piece cost $c_\ell=p_\ell-2$. Letting $a_\ell$ denote the number
of vertices assigned to piece $\ell$, the assignment count $a_\ell$ can
exceed the cost only by $1$, and this occurs exclusively in a larger piece
that contains exactly one basis vertex and receives all $p_\ell-1$ of its
other vertices as assignments.

Let $u$ be the number of such excess pieces. In each excess piece, because
the piece has minimum degree at least two, choose one edge whose two
endpoints are both assigned (nonbasis) vertices. Let $Y$ be the set of these
$2u$ endpoints. On the induced subgraph $G_0[Y]$, the $u$ excess pieces
contribute precisely a matching of $u$ disjoint edges, whose binary
adjacency matrix has rank $2u$. We bound the adjacency rank contributed to
$G_0[Y]$ by every other piece:
\begin{itemize}
 \item A leftover edge with both endpoints in $Y$ contains no basis vertex,
 hence has zero assignments ($a=0$) and cost $1$, contributing rank at most
 $2 = 2(1-0)$.
 \item A larger piece meeting the basis has at most $z=|V_\ell\cap Y|\le
 p_\ell-1-a_\ell$ vertices in $Y$. Its induced adjacency rank on $Y$ is $0$
 if $z\le 1$, and at most $z\le 2(z-1)\le 2(p_\ell-2-a_\ell)=2(c_\ell-a_\ell)$
 if $z\ge 2$.
 \item A larger piece missing the basis has $a_\ell=0$ assignments. Its
 induced adjacency rank on $Y$ is at most $2(p_\ell-2)=2(c_\ell-a_\ell)$,
 since for $p_\ell=3$ a triangle has even binary adjacency rank at most $2$,
 while for $p_\ell\ge 4$ the rank is at most $p_\ell\le 2(p_\ell-2)$.
\end{itemize}
Because the adjacency matrix of $G_0[Y]$ has total rank at most $\rho$ and
splits as the sum of the excess matching (rank $2u$) and the remaining
pieces, subadditivity of rank yields
\[
 2u \le \rho + 2\sum_{\mathrm{other}}(c_\ell - a_\ell).
\]
Rearranging gives $\sum_{\mathrm{all}}(a_\ell - c_\ell)\le \rho/2$. Since
the total number of assigned vertices is $h_0-\rho$, summing over all pieces
yields $h_0-\rho - b - \sum_\ell(p_\ell-2)\le \rho/2$, proving
\eqref{eq:e_auxrank}.
\end{proof}

\noindent\textit{Proof strategy.}---We extend the paired-commutator
multigraph of Appendix~\ref{app:cycle} by adding one auxiliary vertex per
nontrivial component of row pairs anticommuting on the exterior, using
Lemma~\ref{lem:auxrank} to absorb all auxiliary contributions into a linear
penalty $5f$ in the region count~\eqref{eq:e_regions}. Running the
continuous-time regional deletion clock while tracking lift costs
exclusively for purely exterior vectors integrates to the master
bound~\eqref{eq:e_logbound}, from which the center, dressed-distance, and
bare-distance inequalities of Theorem~\ref{thm:subsystem} follow by
splitting off a matched gauge complement or freezing high-degree
noncommuting rows.

\begin{proof}[Proof of the weight-4 bounds in Theorem~\ref{thm:subsystem}]
\textit{Pairing graph.}---Partition the $N$ exterior sites into mixed sites
$I$ (carrying at least two Pauli axes) and one-or-zero-axis sites $O$. At
each $i\in I$, let $K_i$ be the simple complete multipartite graph on the
$h_i$ incident rows partitioned by local axis. Add one auxiliary vertex $j$
for each nontrivial connected component of the graph of row pairs that
anticommute on the exterior; take the component itself as its local graph
$K_j$, of vertex order $h_j$ and binary adjacency rank $\rho_j$. Let $a$ be
the number of auxiliary vertices and $H_*=\sum_j h_j$. Every row in an
auxiliary component must act nontrivially on the $f$ fixed qubits (since the
full rows commute), so its exterior weight is at most three; moreover, the
adjacency matrix of $K_j$ equals the symplectic Gram matrix of those rows on
the $f$ fixed qubits. Hence
\[
 H_* = \sum_j h_j \le \sigma, \qquad \sum_j \rho_j \le 2f.
\]

Put $t_i=|E(K_i)|$ at every vertex $i$ (real or auxiliary). Each unordered
row pair now appears an even number of times across all local graphs $K_i$.
Pair its occurrences arbitrarily to form a loopless multigraph $\Gamma$ on
$I$ together with the $a$ auxiliary vertices, having $C$ connected
components. Let $D$ be the binary dimension of the space of edge selections
in $\Gamma$ inducing an even subgraph in every $K_i$.

Map row coefficients $v\in\mathbb{F}_2^h$ to edge values $v_A+v_B$ on edges
labeled $\{A,B\}$. On incident rows, kernel coefficients are constant on
each component of $\Gamma$ by local connectivity. Setting these $C$
constants to zero leaves isotropic combinations supported solely on $O$ and
the $f$ fixed qubits, a space of dimension at most $|O|+f$. Locally at each
vertex $i$, cut values obey $t_i-h_i+1$ independent cycle equations, whose
global dependencies are precisely the even subgraphs agreeing on paired
occurrences. Summing over $I$ and the $a$ auxiliary vertices gives
\[
 h \le C + |O| + f + D + \sum_i \bigl(h_i - 1 - t_i/2\bigr).
\]
Doubling and substituting $|O|=N-|I|$ and $\sum_{i\in I\cup O}h_i=4h-\sigma$
yields
\begin{equation}\label{eq:e_pairing}
\begin{split}
 2(N-h) - 2f &+ \sigma - H_* + 2a \\
 &\le 2C + 2D + \sum_i(h_i - t_i) + \sum_{i\in O}(4 - h_i).
\end{split}
\end{equation}

Split the graph of active edges (those used by at least one selection) at
cut vertices into blocks $J$. Selection dimensions $D_J$ add across blocks,
because parity at a split vertex follows for each row by summing its
parities at all other vertices in that part. In each $K_i$, the active edges
belonging to $J$ are therefore covered by cycles. Split that local subgraph
into connected components and at cut vertices, dropping isolated vertices;
let $q_{iJ}$ count these simple pieces of minimum degree at least two and
$\beta_{iJ}$ sum their cycle dimensions.

Starting with two adjacent vertices in $J$, order $V(J)$ by iteratively
inserting simple paths through unplaced components between already ordered
neighbors (each component has at least two such neighbors to avoid a cut
vertex). Every interior vertex then has both earlier and later neighbors.
Exposing incident bits in order adds at most the cycle dimension on later
edges, by taking differences fixing earlier bits. Reversing the order and
adding, color local edges by whether they go to earlier or later neighbors.
The two monochromatic cycle dimensions sum to at most $\beta_{iJ}$, and
strictly less at any interior vertex with $q_{iJ}=1$: in a single
2-connected piece, two incident edges of opposite colors extend to a cycle
via a path avoiding their shared endpoint, giving odd degree in each color
there. Allowing one extra unit at each of the two extremes gives
\[
 2D_J \le 2 + \sum_{i\in J}(\beta_{iJ} + q_{iJ} - 2),
\]
which holds for two-vertex blocks as well. Because
$\sum_J(|V(J)|-1)$ equals the number of active vertices minus the number of
active components, expanding cycle dimensions as edges minus vertices plus
one shows that each active component $U$ contributes to
$2D+\sum_i(h_i-t_i)$ at most
\[
 2 - \sum_{i\in U}\lambda_i, \qquad
 \lambda_i = b_i + \sum_\ell(p_\ell - 2) - h_i + 2,
\]
where $b_i$ counts inactive incidences at $i$ and $p_\ell$ are the orders of
its local pieces across all blocks.

At any real active vertex $i\in I$, we have $\lambda_i\ge b_i/2$: merge any
two local piece vertex sets sharing at least two vertices (which can only
decrease $\sum(p_\ell-2)$) and fix a final vertex set $W$. Every outside row
has at least two neighbors in $W$ in the complete multipartite graph $K_i$
(using the two neighbors of a same-axis representative in $W$ if present,
and all of $W$ otherwise). Each other merged set $A\ne W$ meets $W$ at most
once and accounts for at most $|A|-1\le 2(|A|-2)$ crossing edges, so
$2(h_i-|W|)\le b_i + 2\sum_{A\ne W}(|A|-2)$, which rearranges to
$\lambda_i\ge b_i/2$.

Now count only real regions avoiding all auxiliary vertices. Let $C_e$ count
whole components of $\Gamma$ without auxiliary vertices. Among active
components without auxiliary vertices, let $C_0$ count those with no
inactive incidences (closed) and $L$ those with one or two inactive
incidences, all at a single site (leaves). By integrality of $\lambda_i$ and
$\lambda_i\ge b_i/2$, only closed components and leaves contribute
positively, by at most $2$ and $1$, respectively. At inactive real sites,
$h_i-t_i>0$ occurs only for stars, contributing $1$ each to a count $P$. At
any active auxiliary vertex $j$, Lemma~\ref{lem:auxrank}
\eqref{eq:e_auxrank} yields $\lambda_j\ge 2-3\rho_j/2$, which absorbs the
leading $2$ of its active component. Each inactive auxiliary vertex
contributes $h_j-t_j\le 1\le 3\rho_j/2$ by connectivity (since $K_j$ has at
least one edge, so $\rho_j\ge 2$). Together the exceptional auxiliary terms
cost at most $\tfrac{3}{2}\sum_j \rho_j\le 3f$. Combining this with
$C\le C_e+a$ and $\sigma-H_*\ge 0$ in \eqref{eq:e_pairing} gives
\begin{equation}\label{eq:e_regions}
 2(N-h) - 5f \le 2C_e + 2C_0 + L + P + \sum_{i\in O}(4 - h_i).
\end{equation}

\textit{Deletion and cost.}---Consider a real region $U$ disjoint from $F$.
Restricted commutators vanish on whole components and on $O$ singletons. On
any region, only labels crossing the boundary of $U$ contribute to its
restricted commutators modulo two. For a leaf, these crossing labels are one
or two distinct pairs at a single boundary site; thus for both leaves and
singleton stars, the odd-commutator graph on $U$ consists of at most two
disjoint stars together with isolated vertices. Choose a center pivot $A_j$
and one neighbor $B_j$ in each star, and extend the pairwise commuting
nonpivot restrictions on $U$ to a local Lagrangian $M$. Pairing with
$B_j|_U\in M$ tests precisely the coefficient of $A_j$. Hence exactly the
nonpivot span survives before projection, even if $U$ supports gauge
logicals; thin to an independent basis afterwards. A commuting lift of any
surviving centralizer $y$ is
\[
 \bar y + \sum_j [\bar y, A_j]\, B_j|_U,
\]
with zero extension understood. Any extra constraints supported inside $F$
remain untouched.

Assume $N\le n$ initially and that measurements costing strictly less than
$\ell>0$ permit continuation while preserving \eqref{eq:e_budget}. Give each
nonzero exterior factor initial cost $c_i=1$, and write
$T_U=\sum_{i\in U}c_i$ and $T=\sum_i c_i$. For $0\le t<\ell/3$, delete whole
components and $O$ singletons whenever $T_U<\ell$, and delete leaves and
star singletons whenever $T_U\le t$. Recompute the pairing graph after each
deletion and exhaust all ties at time $t$. Whenever a row incidence is lost
at a surviving site (including sites in $F$), add $t$ to that site's cost.

We track the cost invariant specifically for \emph{purely exterior} vectors
(those acting as the identity on all $f$ fixed qubits). For any such vector
$y$, a nonzero pivot syndrome $[\bar y,A_j]=1$ must be witnessed by a
surviving exterior site where $y$ anticommutes with the discarded pivot
$A_j$, which pays the correction cost $T_U\le t$. Coincident witnesses pay
with multiplicity. Because every correction $B_j|_U$ is supported wholly on
the exterior, subadditivity preserves this invariant inductively and bounds
the original physical weight of any purely exterior lift by its current
cost.

Introduce the potential
\[
 Q(t) = \sum_i \bigl[c_i + (h_i - 3\mathbf{1}_{i\notin F})t\bigr].
\]
A vanishing summand at a free nonmixed site implies $c_i\le 3t<\ell$ (a
deletable $O$ singleton); at a free mixed site it forces $h_i=2$ and
$c_i=t$ (a deletable star). Frozen terms stay strictly positive. Surviving
summands are unchanged at deletions. Thus $Q(t)\ge 0$ throughout and jumps
only downward. Between deletions keep pairings fixed and advance to the next
threshold; strict tests remain constant there, and ties terminate because
$N$ strictly decreases. At regular times,
\begin{align*}
 Q(0^+) &\le n, \qquad (Q/t)' = -T/t^2, \\
 Q' &= 4h - \sigma - 3N + 3|F| \le n - 4p.
\end{align*}
Whole and closed components avoiding $F$ each cost at least $\ell$, while
unfrozen leaves and stars each cost strictly more than $t$. Closed
components, leaves, and stars are mutually disjoint. A mixed frozen site
blocks at most one whole component and one additional region (closed, leaf,
or star), losing at most $4$ units in \eqref{eq:e_regions}; each frozen site
in $O$ likewise loses at most $4$. Using $4/\ell\le 2/\ell+1/t$ for free
sites in $O$, inequality \eqref{eq:e_regions} together with
\eqref{eq:e_budget} gives
\[
 2p \le \left(\frac{2}{\ell}+\frac{1}{t}\right)T.
\]
Integrating $(Q/t)'=-T/t^2$ from $0<v<\ell/3$ to $\ell/3$ via a left limit,
and using the nonpositive sign of all jumps, yields
\[
 2p\ln\frac{\ell+2v}{5v} \le \frac{Q(v)}{v} \le \frac{n}{v} + n - 4p.
\]
Set $x=n/p$. If $\ell>3x/2$, choose $v=x/2$ to obtain
\[
 \ln\ell \le \frac{x}{2} + \ln\frac{5x}{2} - 1
 \le \left(\frac{1}{2}+\frac{5}{2e^2}\right)x < \gamma x,
\]
by maximizing $(\ln(5x/2)-1)/x$. Otherwise $\ell\le 3x/2$ gives
$\ln\ell\le 3x/(2e)<\gamma x$. In every case,
\begin{equation}\label{eq:e_logbound}
 p\ln\ell \le \gamma n \le n.
\end{equation}

\textit{Center generators.}---Take $f=|F|=0$ and process a basis of $S$ with
$\ell=d$. Any measured dressed logical operator would lift to weight below
$d$, impossible. Hence $J\subseteq A$ at every step, preserving $k$ and
keeping $N-h=k+r_{\mathrm{current}}\ge k$. Applying \eqref{eq:e_logbound}
with $p=k$ yields $k\ln d\le\gamma n\le n$. Treating $S$ alone as a
stabilizer code of dimension $k+r$ and distance $d_S$ similarly gives
$(k+r)\ln d_S\le n$.

For $k>r$, take $\ell=d_b/(2r+1)$ instead. Lift a basis of every measured
isotropic subgroup $J$ into the original quotient $S^\perp/S$. By induction
these lifted records span an isotropic subspace $W\le S^\perp/S$ with
current surviving quotient $W^\perp/W$, because each new basis lifts
orthogonal to $W$ and linearly independent modulo $W$. Each record costs
strictly less than $\ell$. Among $2r+1$ records, some nonzero linear
combination annihilates $G/S$ by dimension ($\dim G/S=2r$), producing a
bare logical operator of weight strictly below $(2r+1)\ell=d_b$,
impossible. Hence $\dim W\le 2r$, so $N-h=k+r-\dim W\ge k-r$ persists
throughout. Applying \eqref{eq:e_logbound} with $p=k-r$ gives
$d_b\le (2r+1)\exp\bigl(n/(k-r)\bigr)$.

\textit{Dressed distance from gauges.}---In a gauge basis of weight at most
four, split off $2r$ rows spanning a nondegenerate symplectic complement
$P_0$ to $S$. Their $2r\times 2r$ binary Gram matrix has nonzero determinant
and therefore admits a perfect matching: in the determinant expansion over
permutations of $\{1,\dots,2r\}$, reversing the cycle of length at least
three containing the least index lying in any such cycle pairs off all
non-involution permutations over $\mathbb{F}_2$, leaving only fixed-point-free
involutions (perfect matchings) since the diagonal is zero. Each matched
pair anticommutes and therefore shares at least one site, so the union $U_0$
of supports of these $2r$ rows has size $|U_0|\le 7r$. Split off $P_0$
inside $U_0$, expressing its local symplectic orthogonal on
$f=|U_0|-r\le 6r$ fixed qubits.

Subtract the $P_0$ components from the remaining $s$ basis rows to obtain a
center basis. Every center basis row that acts nontrivially on the $f$ fixed
qubits originally intersected $U_0$ and therefore retains exterior weight at
most three; passing to subsets preserves both exterior weight bounds.
Exterior logical operators of this center basis are original dressed logical
operators of identical weight because $G\cap P_0^\perp=S$. Since only purely
exterior vectors are lifted, running the deletion clock with $\ell=d$ and
$F=\varnothing$ measures no stabilizer logical and preserves $h=N+f-k$.
Applying \eqref{eq:e_logbound} with $p=k-\tfrac{7}{2}f\ge k-21r$ (whenever
$k>21r$; otherwise the bound is immediate) gives $(k-21r)\ln d\le\gamma n$.

\textit{Bare distance from gauges.}---Order the physical sites by
nonincreasing basis degrees $h_1\ge\cdots\ge h_n$ in the weight-$\le 4$
gauge basis of size $m$. For any $0\le b<n$, delete the first $b$ sites by
restriction and thin to a basis. Bare logical operators of the restricted
list extend by zero to original bare logical operators because gauge
membership survives restriction. Put $R_b=r+b$ and $D=h_{b+1}$. The
restricted Gram rank satisfies $z\le 2R_b$, since each deleted site changes
the Gram rank by at most two. Each row of the restricted Gram matrix has at
most $4(D-1)_+$ nonzero entries. A row basis of size $z$ covers all nonzero
columns, so by symmetry the number $t$ of nonzero Gram rows satisfies
$t\le 4z(D-1)_+$.

Freeze the union $F$ of supports of these $t$ physical rows. Every one of
the $t-z$ rows beyond the $z$ basis rows anticommutes with, and hence
intersects, at least one basis row, so $|F|\le 3t+z$. The remaining
$h\le m-t$ rows commute with all $m$ restricted rows. Process these $h$ rows
with $f=0$ and $\ell=d_b$, keeping the frozen rows as extra constraints and
thinning modulo them. By lifting and zero extension, no bare logical of the
full list can be measured below $d_b$. Thus $N-h$ cannot decrease, and
initially
\[
 N - h - 2|F| \ge k - R_b - 5t - 2z \ge k - 40 R_b(1+D).
\]
By \eqref{eq:e_logbound}, this lower bound is at most $n/\ln d_b$ (trivially
so when nonpositive). For $r>0$, averaging over $0\le b<n$ with weights
$1/(r+b)$ gives
\[
 \min_{0\le b<n}(r+b)(1+h_{b+1})
 \le \frac{n+4m}{\sum_{b=0}^{n-1}1/(r+b)}
 \le \frac{n+4m}{\ln(1+n/r)},
\]
using $\sum_{b=0}^{n-1}h_{b+1}\le 4m$. Substituting this minimum yields
$k\le n/\ln d_b + 40(n+4m)/\ln(1+n/r)$. For $r=0$, the center bound
$k\ln d_b\le n$ applies directly.
\end{proof}

\subsection{Exact low-weight thresholds, weight-2 degree-4 construction, and weight-2 CSS obstruction}\label{app:sub_thresholds}

We now prove the remaining parts of Theorem~\ref{thm:subsystem}, resolving
the exact gauge-weight threshold down to weight two, establishing optimality
of total gauge degree $D_G=4$ and center-weight necessity $b_S\ge 5$, and
sharpening the weight-2 CSS converse $kd\le n$ of Wang
\textit{et al.}~\cite{Wang2026} within Bravyi's binary matrix
framework~\cite{Bravyi2011}. Recall that Wire Codes~\cite{BW2026}
(Theorem~1.1), which counts multi-qubit check incidences and excludes
single-qubit gauges, achieves asymptotically good subsystem codes with gauge
weight three and multi-qubit check degree at most three; under our
total-degree convention $D_G$ (which includes single-qubit gauges),
$D_G\ge 4$ is necessary for every asymptotically good subsystem family even
at arbitrary gauge weight, and $D_G\le 4$ is achieved by the constructions
below. With unrestricted gauge weights, positive rate with
$d=\Omega(\ln n)$ at $b_S\le 5$ is achieved unconditionally via
Appendix~\ref{app:mixed}, while asymptotically good linear-distance
attainment at $b_S\le 5$ follows by applying the weight-5 CSS reduction of
Hsieh, Li, and Lin~\cite{HLL2025} (Theorem~1.1, preprint;
cf.~\cite{Hastings2021}) via Corollary~\ref{cor:threshold}; simultaneous
attainment at gauge weight two remains open.

With $v_0=n+1$ and $B_2(k,t)=\sum_{i=0}^{k-1}\lceil t/2^i\rceil$, define
\begin{equation*}
 g(n,k) = \max\left\{\lceil v_0/k\rceil,\,
 2\left(1+\left\lfloor\frac{\ln v_0}{\ln(1+2k/v_0)}\right\rfloor\right)
 \right\}.
\end{equation*}
We prove that: (i) asymptotically good subsystem families exist at gauge
weight three (CSS) and strictly gauge weight two (general Paulis) with
$D_G\le 4$ and bounded $b_S,D_S$; (ii) $D_G\le 3$ forces
$d_b\le 2g(n,k)$ at gauge weight two and $d\le d_b\le g(m,k)\le g(2n,k)$ at
arbitrary gauge weight, while $w\le 2$, $b_S\le 4$, and $d>1$ force
$d_b\le b_S g(n,k)$ (all $O_R(\ln n)$ at $k/n\ge R>0$); and (iii) for
weight-2 CSS gauges with pure dressed distances $d_X,d_Z$,
\begin{align*}
 n &\ge \max\{d_Z B_2(k,d_X),\, d_X B_2(k,d_Z)\} \\
   &\ge d_X d_Z + (k-1)\max(d_X,d_Z),
\end{align*}
with $b_S\ge 2\max(d_X,d_Z)$ whenever $d>1$.

\noindent\textit{Proof strategy.}---For achievability, we formulate a
general symplectic-adjoint projection map $\pi$ preserving $k$, center rank,
and dressed distance up to a constant factor $L$, and compose three gadgets
on asymptotically good CSS qLDPC codes: trivalent trees (weight three), a
double-copy weight-two splitting whose adjoint errors cancel ($L=1$), and a
degree-4 copy chain followed by strictly weight-2 singleton replacement. For
the degree and center converses, a non-backtracking entropy short-cycle
bound on parity equations with variable multiplicity at most two handles
$D_G\le 3$ (both at weight two and at arbitrary gauge weight) and $b_S\le 4$
via $V_n/G$ quotient labels; finally, Bravyi's component matrix and Griesmer
puncturing establish the weight-2 CSS obstruction and center bound.

\begin{proof}[Proof of the low-weight and CSS thresholds]
\textit{Constructions.}---Start from the asymptotically good CSS quantum
LDPC codes of Panteleev and Kalachev~\cite{PK2022} (Theorem~2), given by a
pure-axis check list of bounded weight and bounded qubit degree.

For $a$ added ancilla sites, let $i:V_n\to V_{n+a}$ extend by zero and
choose a linear projection $\pi:V_{n+a}\to V_n$ satisfying $\pi i=I$. Define
its symplectic adjoint $F:V_n\to V_{n+a}$ by $[e,Fx]=[\pi e,x]$. Arrange the
new gauge space $G'$ so that $G'=\pi^{-1}G$ and $\pi F=I$. Then
\begin{align*}
 (G')^\perp &= F(G^\perp), \qquad S' = F(S), \\
 e\in (S')^\perp\setminus G' &\iff \pi e\in S^\perp\setminus G.
\end{align*}
The first equality follows by dimension ($\dim(G')^\perp = 2(n+a)-\dim G'
= 2n-\dim G = \dim F(G^\perp)$ and $F(G^\perp)\subseteq (G')^\perp$), and
the second follows by testing $Fx\in G'\iff x=\pi Fx\in G$. Thus $s'=s$,
$r'=r+a$, and $k'=k$. Since $Fx$ extends $x$ on the original $n$ sites,
$d'_b\ge d_b$. If every single-qubit Pauli maps under $\pi$ to a vector of
weight at most $L$ modulo $G$, then summation and zero extension give
$d/L\le d'\le d$. At each step below, write $W$ and $D$ for the input
maximum weight and maximum degree.
\begin{itemize}
 \item \emph{Weight three (trivalent tree).} Replace each check of weight
 $w\ge 4$ by a trivalent tree whose leaves are its $w$ Pauli factors,
 placing one fresh qubit on each of the $w-3$ internal edges. At every
 internal vertex, place a weight-3 check using the incident leaves and the
 row's axis $T$ on the incident internal edges; add complementary
 single-qubit gauge checks $U_e$ on all internal edges. Define $\pi(T_e)=p_e$
 (the sum of leaves strictly below edge $e$) and $\pi(U_e)=0$. Balancing
 the three branches at the root gives $L=\lceil W/3\rceil$. The internal
 vertex checks sum to the original row and map under $\pi$ to zero except at
 the root (which maps to the original row). The subtree sums $T_e+i p_e$
 together with the singletons $U_e$ span $\ker\pi$, so $G'=\pi^{-1}G$. The
 adjoint $F$ appends $\sum_e[p_e,x]U_e$, which lies in $\ker\pi$, giving
 $\pi F=I$. The new maximum degree is at most $\max(D,3)$.
 \item \emph{Two copies ($L=1$ double-copy gadget).} For each weight-3
 check $P+Q+R$ supported on three distinct sites, introduce two private
 ancilla qubits $u,v$ and replace the check by the six weight-2 gauges
 $P+X_j$, $Q+Z_j$, and $R+Y_j$ for $j\in\{u,v\}$. Define $\pi(X_j)=P$ and
 $\pi(Z_j)=Q$. For each copy $j$, the first two arms $P+X_j$ and $Q+Z_j$
 generate the copy's contribution to $\ker\pi$, while the triple sums to
 $P+Q+R$. The symplectic adjoint appends
 $[Q,x](X_u+X_v)+[P,x](Z_u+Z_v)$, whose image under $\pi$ is
 $2[Q,x]P+2[P,x]Q=0$, ensuring $\pi F=I$. Because
 $\pi(Y_j)=P+Q\equiv R\pmod G$, every single-qubit Pauli maps to weight
 $1$ modulo $G$, so $L=1$. The new maximum degree is at most $\max(2D,3)$.
 \item \emph{Degree four (copy chain).} Whenever a local axis $P$ occurs
 $c\ge 2$ times at an original site, move \emph{all} $c$ occurrences onto
 $c$ private copy qubits carrying matching axis $T_1,\dots,T_c$. Add the
 weight-2 bridge $P+T_1$, the chain links $T_j+T_{j+1}$ ($1\le j<c$), and
 the complementary singletons $U_j$ ($1\le j\le c$). Define $\pi(T_j)=P$
 and $\pi(U_j)=0$. Prefix sums and singletons span $\ker\pi$, the moved rows
 recover the original rows modulo $\ker\pi$, and the adjoint $F$ adds only
 $U_j$ factors (killed by $\pi$). Hence $L=1$. Original sites retain at most
 one incidence per Pauli axis (degree at most $3$). Each copy qubit
 carries one moved incidence, at most two chain links, and one singleton,
 for total degree at most $4$.
\end{itemize}

Apply degree reduction after either the trivalent-tree step (giving weight-3
CSS gauges) or the trivalent-tree and double-copy steps (giving weight-2
general-Pauli gauges). Because each original site participates in boundedly
many constant-size replacements, $n$ grows linearly and the adjoint $F$
preserves bounded center weight $b_S$ and bounded center degree $D_S$. To
make every gauge generator \emph{strictly} weight two, replace each
remaining singleton $U_i$ by the four weight-2 checks
$X_aX_b, X_aZ_b, X_aY_b, U_iX_a$ on two private qubits $a,b$. The first
three checks sum to $X_a$, so the enlarged gauge space simply adjoins the
orthogonal block $\langle X_a,X_b,Z_b\rangle$ with $(s,r,k)=(1,1,0)$. Both
dressed and bare distances persist, the site $i$ retains its exact degree,
and the private qubits $a,b$ have degrees $4$ and $3$. Weight-1 gauges alone
decouple completely by site and leave a free protected qubit whenever $k>0$,
giving $d=1$; weight-2 CSS gauges are excluded below.

\textit{Short cycles.}---Suppose the binary solution space of at most $n$
parity-check equations, in which every variable appears at most twice, maps
linearly onto a vector space of dimension $2k$. We show that some solution
with nonzero image has Hamming weight at most $g(n,k)$. Represent the
equations as vertices and the variables as edges, attaching any singly
occurring variable (or both ends of an unconstrained variable) to one extra
vertex $v_*$, allowing loops; the parity equation at $v_*$ is redundant,
leaving at most $v_0=n+1$ vertices. Whenever a simple cycle maps to zero,
delete one of its edges: adding that cycle clears the deleted edge without
changing the image. Iteratively prune leaves and isolated vertices. Every
surviving simple cycle now has nonzero image, so any loop or parallel edge
pair yields a solution of weight at most $2\le g(n,k)$. If at least $k$
connected components survive, some component has at most $v_0/k$ vertices
and therefore contains a simple cycle of length at most $\lceil v_0/k\rceil$.
Otherwise the remaining simple graph has cycle rank at least $2k$, minimum
degree at least $2$, and average degree $\bar D > 2+2k/v_0$.

Perform $t$ uniform non-backtracking walk steps starting from a uniformly
chosen oriented edge. Uniformity is stationary because each oriented edge
leaving $u$ receives probability $1/[2|E|(\deg u-1)]$ from each of its
$\deg u-1$ non-backtracking predecessors. By convexity of $x\ln(x-1)$ on
$[2,\infty)$, the conditional entropy of the $t$-step trajectory given the
initial edge is
\[
 \frac{t}{2|E|}\sum_u \deg u \ln(\deg u - 1) \ge t\ln(\bar D - 1).
\]
If the girth exceeds $2t$, then all $t$-step continuations are simple and
distinct continuations from the same initial edge end at distinct vertices
(otherwise their divergence and reunion would enclose a cycle of length at
most $2t$). The conditional entropy would then be at most $\ln v_0$,
impossible for $t=1+\lfloor\ln v_0/\ln(1+2k/v_0)\rfloor$. Hence some simple
cycle has length at most $2t\le g(n,k)$.

\textit{Converse for $D_G\le 3$ (weight two and arbitrary weight).}---Assume
$d_b>1$. Then no site is unused. At any one-axis site, the sole appearing
axis $P_i$ commutes with all of $G$ and therefore lies in $S$, allowing
bare logicals to be cleared there modulo $S$ (since $x_i\in\{I,P_i\}$ for
every $x\in G^\perp$).

When $w\le 2$ and $D_G\le 3$, assign each two-site gauge one binary variable
recording its equal local commutator bits with a bare word. Cleared
one-axis bits and singleton-gauge bits vanish. On each remaining mixed site,
the local Pauli-to-commutator map has rank $2$ and imposes at most one
linear equation even after substituting zero bits. Each variable appears in
at most two site equations. Every solution reconstructs unique local Paulis
at mixed sites and maps onto $G^\perp/S$ at physical weight at most two
sites per selected variable, yielding $d_b\le 2g(n,k)$.

Even without any gauge-weight bound, total gauge degree $D_G\le 3$ still
forces $d\le d_b\le g(m,k)\le g(2n,k)=O_R(\ln n)$: extract an independent
basis $g_1,\dots,g_m$ of $G$ ($m=n-k+r\le 2n$) and clear all one-axis sites
modulo $S$ as above. Every remaining mixed site has axis multiplicities
$(1,1)$, $(2,1)$, or $(1,1,1)$. Choose a local symplectic basis
$\{P_i,Q_i\}$ at each such site—namely the two appearing axes for $(1,1)$
or $(2,1)$, or any two distinct axes for $(1,1,1)$—and expand
$x_i=a_i P_i+b_i Q_i$. Because $P_i$ and $Q_i$ each anticommute with at most
two incident basis elements among $g_1,\dots,g_m$, every binary coordinate
variable $a_i,b_i$ appears in at most two of the $m$ parity equations
$[x,g_j]=0$, while $|x|\le\operatorname{wt}(a,b)$. Since the solution space
maps linearly onto $G^\perp/S$, the short-cycle bound directly yields
$d\le d_b\le g(m,k)\le g(2n,k)$, excluding asymptotically good families at
$D_G\le 3$ for arbitrary gauge weight.

\textit{Converse for $w\le 2$ and $b_S\le 4$.}---Label single-qubit Paulis
by their coset classes in the quotient vector space $V_n/G$. Any bare word
in $G^\perp$ assigns a well-defined commutator bit $z_u\in\mathbb{F}_2$ to
each class $u$, with $z_0=0$. At each site $i$, the three nonzero single-site
Paulis carry labels $(0,0,0)$, $(0,u,u)$, or a triple of distinct nonzero
classes $(u,v,u+v)$. Impose the single parity equation $z_u+z_v+z_{u+v}=0$
for each distinct nonzero triple occurring at any site. Any solution $z$
determines unique local Paulis at every site, and the resulting word
commutes with every weight-$\le 2$ gauge generator because singletons carry
label $0$ and the two factors of any weight-2 gauge carry equal labels.

For $d>1$, every nonzero label $u$ must be detected by some center generator
of weight at most $b_S$, since otherwise a single-qubit representative of
$u$ would be a dressed logical operator of weight one. That detecting center
generator must act nontrivially on every site carrying label $u$ (all
representatives of $u$ have equal parity with it), so at most $b_S$ sites
carry label $u$. Call a nonzero label \emph{high} if it appears in at least
three distinct nonzero triples. Because two distinct labels determine at
most one triple $\{u,v,u+v\}$, any vector setting two high bits must act
nontrivially on at least $3+3-1=5$ sites. At $b_S\le 4$, each detecting
center generator therefore flips only a single high label, so these rows
clear all high bits independently modulo $S$. Setting all high variables to
zero leaves every remaining variable occurring in at most two equations
while preserving surjectivity onto $G^\perp/S$. Each selected variable costs
at most $b_S$ physical sites, yielding $d_b\le b_S g(n,k)$.

\textit{Weight-2 CSS gauges.}---Following Bravyi's binary matrix
framework~\cite{Bravyi2011} for generalized Bacon--Shor codes, form the $X$-
and $Z$-edge graphs from the weight-2 CSS gauge generators and mark every
connected component containing a single-qubit gauge of that type. Let
$A_i$ and $B_j$ range over the unmarked $X$ and $Z$ components (including
isolated vertices), and define the binary matrix
$M_{ij}=|A_i\cap B_j|\bmod 2$. Within each component, paths of weight-2
checks span all even-weight strings, and marked components span all strings.
Hence $X$ operators modulo $G$ cost one qubit per odd-$A_i$ parity, and bare
$Z$ operators are spanned by the indicator vectors of the $A_i$; the
transpose holds for $B_j$. The bare cross-pairing matrix $M$ has binary rank
$k$ because its radical corresponds to $S$. Central $Z$ operators correspond
to $\ker M^T$, so dressed $X$ parity patterns form $\operatorname{im}M$.
Consequently, $d_X$ and $d_Z$ equal the minimum distances of the column code
and row code of $M$, respectively, and $d=\min(d_X,d_Z)$ by pure CSS
decomposition.

To derive the Griesmer lower bound on the number of active coordinates,
puncture the support of a minimum-weight nonzero codeword of weight $t$ in a
$[m_0,k,t]$ linear code. Puncturing kills only the one-dimensional span of
that word; for every word outside its span, the weights of the word and its
translate by the minimum word sum to $t$ plus twice its remaining weight,
which is at least $2t$, so its residual weight is at least $\lceil t/2\rceil$.
Iterating this puncturing $k$ times shows that the active length is at least
$B_2(k,t)=\sum_{i=0}^{k-1}\lceil t/2^i\rceil$. Every nonzero row of $M$ is
an active coordinate of the column code and has Hamming weight at least
$d_Z$. Counting the $1$-entries of $M$ both ways—each $1$ requiring at least
one physical qubit in $A_i\cap B_j$—gives $n\ge d_Z B_2(k,d_X)$; transposing
gives $n\ge d_X B_2(k,d_Z)$. Since $B_2(k,t)\ge t+k-1$, this yields
\begin{align*}
 n &\ge \max\{d_Z B_2(k,d_X),\, d_X B_2(k,d_Z)\} \\
   &\ge d_X d_Z + (k-1)\max(d_X,d_Z),
\end{align*}
sharpening $kd\le n$ of Wang \textit{et al.}~\cite{Wang2026}.

Finally, suppose $d>1$. A single $Z$ operator on a qubit inside a component
$B_j$ corresponding to a nonzero column of $M$ is outside $G$ and must be
detected by some center generator. The $X$ part of that detecting center
generator covers $B_j$ and represents a nonzero linear dependence in
$\ker M$, which must involve at least one additional nonzero column of $M$.
The corresponding disjoint components $B_{j'}$ each contain at least $d_X$
physical qubits, so even a mixed center generator has weight at least
$2d_X$. Transposing yields $b_S\ge 2\max(d_X,d_Z)$. All-ones rectangles
with both dimensions at least two attain equality using pairs of full rows
and full columns. Combining $d\le b_S/2$ with $kd\le n$ gives
$kd^2\le n\max\{1,b^2/4\}$ whenever $b_S\le b$.
\end{proof}

\noindent\textit{Simplex counterexample family.}---For every integer
$t\ge 2$, take the binary matrix $M_{uv}=u\cdot v\bmod 2$ indexed by all
$2^t-1$ nonzero vectors $u,v\in\mathbb{F}_2^t\setminus\{0\}$. Place one
physical qubit on each $1$-entry of $M$, with $XX$ weight-2 gauges along
each row path and $ZZ$ weight-2 gauges along each column path. The identity
submatrix on standard basis vectors and the rank-$t$ factorization give
$k=t$. Every nonzero linear functional on $\mathbb{F}_2^t$ takes value $1$
exactly $2^{t-1}$ times, yielding the weight-2 CSS subsystem family
\[
 \bigl[\bigl[(2^t-1)2^{t-1},\, t,\, 2^{t-1}\bigr]\bigr],
 \qquad \frac{kd^2}{n} = \frac{t\,2^{t-1}}{2^t-1} \sim \frac{t}{2}
 \to \infty.
\]
This family attains the Griesmer bound $n=d_Z B_2(k,d_X)$ with equality and
refutes any gauge-only square-distance bound $kd^2=O(n)$ for weight-2 CSS
subsystem codes. Its minimum possible maximum center-generator weight is
$b_S=3d_X=3\cdot 2^{t-1}$, which diverges with $t$: no nonzero linear
relation among the distinct nonzero vectors of $\mathbb{F}_2^t$ uses fewer
than three labels, while the triples $\{u,v,u+v\}$ generate all relations on
either side by successively replacing two labels by their sum.

%% file: app_f_extremal.tex
\section{Extremal and Tightness Families}\label{app:extremal}

This appendix establishes the formal theorem and complete proofs for the
extremal and boundary constructions summarized in Sec.~\ref{sec:extremal}, demonstrating
tightness of the weight-4 stabilizer bounds (Theorem~\ref{thm:w4}), the
hypothesis boundaries of one-sided graphicality (Theorem~\ref{thm:graphical}
and Proposition~\ref{prop:local_blocks}), and the impossibility of relaxing
maximum check weight four to average check weight four.

\begin{apptheorem}[Extremal and boundary families]\label{thm:extremal}
For binary qubit stabilizer codes of maximum check weight at most four, set
$\eta=kd^2/n$. Call a stabilizer code genuinely non-CSS if no combination of
single-qubit Clifford gates and qubit permutations converts it into a CSS
code.
\begin{enumerate}
 \item[(a)] Tensor-indecomposable, genuinely non-CSS $[[8p,2p,3]]$ codes
 attain $\eta=9/4>2$ for every integer $p\ge 1$. Every commuting permutation
 cover of the eight-site basis has distance three. Combined with the bound
 $49k<13n$ for $d\ge 3$ in Theorem~\ref{thm:w4} (Appendix~\ref{app:twoaxis}),
 \[
  \frac{9}{4} \le \sup_{d=3}\eta \le \frac{117}{49},
 \]
 and no code attains the upper endpoint.
 \item[(b)] Connected, genuinely non-CSS $[[(13+t)p,p,3]]$ codes allow
 unbounded displayed check degree and any rational three-axis site density
 in $(0,1)$ by choosing $t$ and the generating basis.
 \item[(c)] As $L\to\infty$, zero-rate families include rotated planar
 $[[L^2,1,L]]$ and toric $[[L^2,2,L]]$ codes, genuinely non-CSS subdivided
 cubes $[[12L^2+2,3,2L+1]]$ for all $L\ge 1$, and CSS codes
 $[[k(L^2+14),k,L]]$ for all $k\ge 1$ and odd $L\ge 3$ with neither pure
 check space generated by a matrix of column weight at most two.
 \item[(d)] An independent CSS stabilizer basis of average check weight at
 most four permits $k=\Theta(n)$, $d=\Omega(\sqrt{n})$, and $\eta\to\infty$.
\end{enumerate}
\end{apptheorem}

\subsection{Eight-site base code and arbitrary permutation covers}\label{app:f_eight}

\noindent\textit{Proof strategy.}---We specify six weight-4 generators on
eight sites, verify rank six, $d=3$, and the local-Clifford CSS obstruction
from their syndromes and weight enumerator, and then lift the code to
arbitrary $p$-sheet commuting permutation covers while constructing an
explicit connected cover via a $p$-cycle $P$ and an arbitrary permutation
$Q$.

\begin{proof}[Proof of Theorem~\ref{thm:extremal}(a)]
Number six weight-4 checks and eight physical sites from $0$ to $5$ and from
$0$ to $7$, respectively:
\begin{center}
\begin{tabular}{@{}cl@{\qquad}cl@{}}
\toprule
Row & Check & Row & Check \\
\midrule
0 & \texttt{ZXIYIIXI} & 3 & \texttt{IXXIZZII} \\
1 & \texttt{XZIIIYIZ} & 4 & \texttt{IIXXIIZZ} \\
2 & \texttt{XIZZXIII} & 5 & \texttt{IIIIXXXX} \\
\bottomrule
\end{tabular}
\end{center}
The nonempty local anticommutation sets between pairs of checks are
\begin{center}
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Rows  & 01 & 02 & 04 & 13 & 15 & 23 & 24 & 35 & 45 \\
Sites & 01 & 03 & 36 & 15 & 57 & 24 & 23 & 45 & 67 \\
\bottomrule
\end{tabular}
\end{center}
Every pair anticommutes at zero or two sites, so the checks pairwise
commute. Encoding the syndrome of a single-site Pauli as an integer with
bit $j$ having value $2^j$, the $(X,Z,Y)$ syndrome triples across sites
$0,\dots,7$ are
\begin{align*}
 &(1,6,7),\ (2,9,11),\ (4,24,28),\ (5,17,20), \\
 &(8,36,44),\ (10,34,40),\ (16,33,49),\ (18,32,50).
\end{align*}
All six powers of two ($1,2,4,8,16,32$) appear among these $24$ distinct
nonzero syndromes, proving rank $6$ (hence $k=2$) and $d\ge 3$. The
weight-3 operator $X_0Z_1X_4$ has syndrome $1\oplus 9\oplus 8=0$, and its
odd weight excludes it from the stabilizer group because weight parity is
additive on commuting products of even-weight checks. Thus $d=3$ and
$\eta=2\cdot 3^2/8=9/4$.

The $64$ stabilizer products have weight enumerator
$1+6z^4+48z^6+9z^8$. Each distinct check support therefore contains only a
one-dimensional stabilizer subspace. In any local-Clifford CSS frame, both
pure $X$ and $Z$ projections of a stabilizer supported on a check support
would lie inside that same one-dimensional subspace, forcing every check to
be pure—impossible because rows $0,2,4$ place three distinct Pauli axes
($Y,Z,X$) at site $3$. Thus the code is genuinely non-CSS.

Now replace each check--site incidence by an axis-preserving matching on $p$
sheets so that the lifted checks commute. Summing syndromes over the $p$
sheets recovers the base syndromes. Copies of a single-site Pauli on
distinct sheets have disjoint nonempty syndromes, and each base unit vector
lifts to every unit vector over its row. Hence the lifted checks have full
rank $6p$ ($k=2p$) and $d\ge 3$. Any lifted copy of $Z_1$ activates exactly
one syndrome bit over row $0$ and one over row $3$; cancelling these two
bits with appropriate sheet copies of $X_0$ and $X_4$ produces a weight-3
centralizer whose sheet projection equals the base logical $X_0Z_1X_4$,
whereas every lifted stabilizer projects to a base stabilizer. This proves
$d=3$ for every commuting permutation cover (including iterated covers).
Because sheet projection is injective on each lifted check support, the
unique-support CSS obstruction is preserved as well.

To build tensor-indecomposable covers for every $p\ge 1$, let $P$ be a
$p$-cycle and $Q$ any permutation on $p$ sheets. Assign the row-to-site
sheet matchings $P,P^{-1},Q,Q^{-1}$ at incidences $(0,1),(1,0),(2,4),(3,2)$,
respectively, and the identity permutation at all other incidences. At both
anticommuting sites of any colliding row pair, the relative partner maps
agree: both equal $P$ for row pair $01$, $Q$ for row pair $23$, and the
identity for all remaining pairs, so the lifted checks commute. Form a graph
by linking each pair of sites listed in the second row of the
anticommutation table above. Removing the links $01$ and $24$ leaves a
spanning tree on each individual sheet, while the lifted $01$ links connect
all $p$ sheets via the cycle $P$. Every nontrivial bipartition of the $8p$
qubits therefore cuts at least one anticommutation link, forcing two
restricted checks to anticommute across the cut—impossible in a tensor
product. Finally, Theorem~\ref{thm:w4} (Appendix~\ref{app:twoaxis}) gives
$49k<13n$ for $d\ge 3$, yielding $\sup_{d=3}\eta\le 9\cdot 13/49=117/49$
with strict inequality for every finite code.
\end{proof}

\subsection{Connected family with adjustable degree and three-axis density}\label{app:f_rings}

\noindent\textit{Proof strategy.}---We define a 13-site genuinely non-CSS
block with $k=1$ and $d=3$ carrying three dedicated port pairs, couple $p$
blocks cyclically by CZ gates while attaching $t$-site cluster paths, and
apply invertible basis changes to produce unbounded displayed degree and
arbitrary rational three-axis densities in $(0,1)$.

\begin{proof}[Proof of Theorem~\ref{thm:extremal}(b)]
On each $13$-site block, index $j\in\{0,1,2\}$ cyclically, set $u_j=1+j$,
$v_j=4+j$, $s_j=7+2j$, and $(P_0,P_1,P_2)=(X,Z,Y)$, and define the $12$
weight-4 checks
\begin{align*}
 A_j &= P_j(0)X_{u_j}Z_{u_{j-1}}Z_{v_j}, \\
 B_j &= Z_{u_j}X_{v_j}Z_{s_j}Z_{s_j+1}, \\
 D_{j,a} &= X_{u_j}X_{v_{j+1}}X_{s_j+a} \qquad (a\in\{0,1\}).
\end{align*}
Direct pairing verifies pairwise commutation. Examining the port sites
$s_j,s_j+1$ forces all $B_j$ and $D_{j,a}$ coefficients in any linear
relation to vanish, and the $v_j$ sites then force all $A_j$ coefficients to
vanish, proving rank $12$ ($k=1$). The same check shows that $A_j$ is the
unique nonzero stabilizer on its support, so the three axes $X,Z,Y$ at site
$0$ obstruct any local-Clifford CSS frame. Ordering the checks as
$A_j,B_j,D_{j,0},D_{j,1}$ for $j=0,1,2$ consecutively, the $(X,Z)$ syndrome
pairs across sites $0,\dots,12$ are
\begin{align*}
 &(272,257),\ (18,13),\ (288,208),\ (513,3328), \\
 &(1,3074),\ (16,44),\ (256,704),\ (2,4),\ (2,8), \\
 &(32,64),\ (32,128),\ (512,1024),\ (512,2048).
\end{align*}
Including within-site $Y=XZ$ XORs yields no zero syndromes and only three
repeated syndromes—the pairs of port $X$ syndromes—whose products are the
weight-2 stabilizers $D_{j,0}D_{j,1}$. Hence $d\ge 3$. The weight-3 operator
$X_0X_5X_6$ centralizes all checks and lies outside the stabilizer span by
inspecting the port and $u_j$ coefficients, giving $d=3$.

For $p\ge 2$, couple site $s_0+1$ of each block by a CZ gate to site $s_0$
of the next block cyclically. In each block, attach $t\ge 0$ fresh
$X$-stabilized ancilla qubits by a CZ path starting from port $s_1$. Only
the affected $D$ checks grow in weight, by one (from $3$ to $4$), while
each fresh check $K_i$ consists of $X_i$ and $Z$ on its neighbors (including
port $s_1$ at $i=1$), retaining maximum check weight $4$. Applying the
inverse CZ circuit maps each single-qubit Pauli to a factor supported on at
most one original site per block (plus fresh ancillas), so any logical
operator acts nontrivially on some original block and must have weight at
least $3$; the witness $X_0X_5X_6$ is untouched by all CZ gates, proving
$d=3$. The gates also avoid all $A_j$ supports, preserving the CSS
obstruction. Two-site anticommutation links include $0u_j$, $u_jv_j$,
$u_js_j$, $u_j(s_j+1)$, and every CZ-coupled pair via its $X$-bearing rows,
making the full $[[(13+t)p,p,3]]$ code tensor-indecomposable (connected).

To make the displayed degree unbounded while keeping check weight at most
four, replace $D_{2,1}$ in every block by the weight-2 product
$D_{2,0}D_{2,1}=X_{11}X_{12}$. Retain this weight-2 check in one block and
multiply the corresponding weight-2 check in every other block by it; the
two sites of the retained check then acquire degree at least $p$.

To dial the three-axis site density, let $0<s\le t$ be divisible by $4$ and
order the first $s$ fresh sites in each block in four-site chunks
\[
 2,1,3,4,\quad 6,5,7,8,\quad \dots
\]
Replace the corresponding fresh checks $K_i$ by the first check in this
order together with all successive pair products along the sequence, an
invertible basis transformation. Adjacent-site pair products carry two $Y$
factors and at most two exterior $Z$ factors; distance-two pair products
carry two $X$ factors and at most two exterior $Z$ factors (preserving
maximum weight $4$). The adjacent pairs supply $Y$ on all $s$ sites; the
distance-two pairs together with $K_2$ supply $X$ on all $s$ sites except
the last; and neighboring pair products together with $K_2$ supply $Z$ on
all $s$ sites. Because site $0$ was the sole original three-axis site in
each block, the per-block three-axis count becomes $1+(s-1)=s$, giving
three-axis density $s/(13+t)$. For any rational $\alpha\in(0,1)$, choose
$13+t$ to be a sufficiently large multiple of $4$ times the denominator of
$\alpha$ and set $s=\alpha(13+t)$; the encoding rate $1/(13+t)$ remains
positive as $p$ grows.
\end{proof}

\subsection{Families with diverging distance}\label{app:f_diverging}

\noindent\textit{Proof strategy.}---We verify the rotated planar and toric
families via checkerboard connectivity and disjoint logical lines, construct
the intrinsically non-graphical CSS family by coupling $S_7$ simplex
stabilizer states to the top-right and top-left corners, respectively, of a rotated planar patch so that
coordinate contraction exposes the non-graphical minor $S_7$ in both
sectors, and prove the exact distance $2L+1$ of the genuinely non-CSS
subdivided cube for all $L\ge 1$ via spherical radial coboundaries,
height-cut parity, and horizontal projection of a spanning tree.

\begin{proof}[Proof of Theorem~\ref{thm:extremal}(c)]
\textit{Rotated squares.}---For odd $L\ge 3$, place qubits on the grid
$\{0,\dots,L-1\}^2$ in row--column order. Assign an $X$ check to each unit
square whose upper-left coordinate sum is even, and a $Z$ check to each unit
square whose upper-left coordinate sum is odd. Include exterior weight-2
half-squares matching this checkerboard coloring: $Z$ along the top and
bottom edges, $X$ along the left and right edges. Opposite-type checks meet
evenly, so all checks commute. Each sector has $(L^2-1)/2$ checks. In any
linear relation within one sector, coefficients agree across diagonal
neighbors (the only two checks of that sector touching their shared site).
Interior squares connect diagonally to the top row and along it via the next
row, and half-squares connect to the interior; since a top boundary site
touches only one $X$ check and a left boundary site touches only one $Z$
check, both check sets are independent, giving $k=1$. On the even torus
$L\ge 4$, take all periodic checkerboard squares; diagonal steps generate
all color-preserving translations and each site touches two checks per
sector, leaving exactly one relation per sector and hence $k=2$.

Horizontal $X$ lines and vertical $Z$ lines centralize the planar checks,
and both axes in both directions centralize the toric checks. Transverse
lines intersect once while coincident toric lines have even length, so one
representative per type has nonsingular symplectic pairing and spans the
logical quotient of dimension $2$ (planar) or $4$ (toric). Parallel shifts
have identical pairings and logical classes; every nontrivial logical
operator therefore intersects all $L$ disjoint parallel copies of some dual
type, proving $d=L$.

\textit{Intrinsically non-graphical CSS codes.}---Let $C\le\mathbb{F}_2^7$
be the three-dimensional simplex code whose generator columns are the seven
distinct nonzero triples in $\mathbb{F}_2^3$, labeled $1,\dots,7$. Its dual
$C^\perp$ has basis $123,145,246,347$ in support notation. Alongside a
rotated planar patch $[[L^2,1,L]]$ (odd $L\ge 3$), attach two $7$-qubit
stabilizer states with pure check spaces $(C,C^\perp)$ and $(C^\perp,C)$,
respectively. Apply a CNOT gate from the top-right planar corner to site $1$
of the first state, and a CNOT gate from site $1$ of the second state to the
top-left planar corner. The growing planar corner checks initially had
weight $2$ (becoming weight $3$) and the growing auxiliary checks initially
had weight $3$ (becoming weight $4$), keeping maximum check weight $4$.
Inverting the two CNOT gates maps logical operators to planar logical
operators tensored with stabilizers of the two states. Grouping each corner
with its attached state, every occupied planar site after inversion requires
an occupied output group, so $d\ge L$; a logical line avoiding both corners
achieves $d=L$. Taking $k$ disjoint copies gives $[[k(L^2+14),k,L]]$.

A binary check matrix of column weight at most two is the incidence matrix
of a graph with one vertex omitted (sending weight-1 columns to that omitted
vertex). Setting a coordinate to zero identifies its endpoint potentials
(contracting that edge), and restricting to a coordinate subset deletes
edges; both operations preserve representability with column weight at most
two. In the $X$ check space of our code, impose zero at the top-right planar
corner and restrict to the first $7$-qubit state. This eliminates the CNOT
contribution and leaves precisely the simplex space $C$. Because every
basis of $C$ contains the weight-3 column $111$, no generating matrix of $C$
(even redundant, since a basis subset suffices) can have column weight at
most two. Imposing zero at the top-left corner and restricting to the second
state yields the identical obstruction in the $Z$ check space.

\textit{Subdivided cube.}---Subdivide each face of a cube into $L^2$ unit
squares ($L\ge 1$). Incidence counting and Euler's formula yield $6L^2$
faces, $12L^2$ mesh edges, and $6L^2+2$ mesh vertices. Form the spherical
radial graph joining each mesh vertex to the centers of its incident
squares. Place one physical qubit on each of the $12L^2+2$ radial vertices
(both mesh vertices and square centers), and place one weight-4 check on
each of the $12L^2$ quadrangles—one per mesh edge, supported on its two
endpoints and two incident square centers. At every degree-4 radial vertex
alternate two Pauli axes around the four incident sectors, and at each of
the $8$ degree-3 cube corners assign three distinct Pauli axes. Local
anticommutations occur precisely between consecutive mesh edges at their
shared vertex and shared face, so all checks pairwise commute.

Represent each local Pauli at a radial vertex by binary bits on its incident
radial edges so that consecutive bits XOR to the commutator with the
intervening sector check. At degree $4$, equal opposite sector syndromes
require even bit parity; at degree $3$, all $3$-bit lists are allowed. In
both cases the kernel consists of the constant bit assignments and the
quotient is isomorphic to the local Pauli plane $\mathbb{F}_2^2$. For any
centralizer, the discrepancies between the two endpoint bits of each radial
edge sum to zero around every quadrangle. Because face boundaries span the
cycle space of the sphere, the discrepancies form a vertex coboundary by
path integration; flipping local constants yields a single global edge set
$D$ of radial edges, unique up to taking the global complement. Conversely,
every radial edge set $D$ having even degree at every vertex away from the
$8$ cube corners defines a centralizer, whose physical weight equals the
number of \emph{mixed} vertices (those incident to both edges in $D$ and
edges outside $D$).

A quadrangle boundary represents its own check, since at each of its four
vertices precisely the two neighboring sectors detect it. Cycles therefore
correspond precisely to stabilizers. By joining pairs of corners by radial
paths, every even subset $T$ of the $8$ cube corners occurs as the odd-degree
boundary $T=\partial D$, and global complementation toggles all $8$ corners.
Thus the logical quotient is isomorphic to even subsets of the $8$ corners
modulo complementation, of binary dimension $6$ ($k=3$). Its symplectic
pairing is $|T\cap T'|\bmod 2$: locally, the bilinear form given by the bit
dot product at degree $4$, and by the bit dot product plus the product of
total parities at degree $3$, descends to the unique nonzero alternating
form on the local Pauli plane, and summing over all vertices cancels the dot
products edge by edge.

Removing the four vertices of any single quadrangle leaves the radial graph
connected: in the mesh, bypass the first removed endpoint along the cycle of
its mesh neighbors and opposite square corners; around the second removed
endpoint only one neighbor of its surrounding cycle was lost, leaving the
rest connected; every surviving mesh edge retains an available incident
square (only the removed edge shared both omitted squares), and every
remaining square retains a surviving mesh vertex. Consequently, any
stabilizer supported inside a single quadrangle has a constant bit on all
exterior and crossing radial edges. Complementing makes that bit zero,
leaving an induced $4$-cycle inside the quadrangle, which cannot produce an
$8$-corner boundary. Hence only zero and the quadrangle check itself lie on
its support. Just as in Sec.~\ref{app:f_eight}, this forces every check to
be pure in any CSS frame, contradicting the three distinct axes at each cube
corner and proving that the code is genuinely non-CSS.

For the distance upper bound, trace a radial path along one original cube
edge by joining successive mesh vertices through the intervening square
centers on one chosen side. This path has a two-corner boundary and $2L+1$
mixed vertices, so $d\le 2L+1$.

For the lower bound, let a minimum-weight logical operator have weight $w$.
Its support is connected under sharing a quadrangle, since otherwise each
connected component would centralize all checks and some component would be
a lighter logical operator. Scale the cube surface to $[0,2L]^3$ so that
mesh vertices have even coordinates and each square center has two odd
coordinates and one extreme coordinate ($0$ or $2L$).
\begin{itemize}
 \item \emph{Case 1: Some original cube face meets $T=\partial D$ oddly.}
 Orient that face as the bottom ($z=0$). For every $0\le j<2L$, the
 horizontal cut between heights $j$ and $j+1$ crosses an odd number of
 selected edges in $D$ by boundary parity. Every radial edge changes height
 by at most $1$. At every radial vertex, the numbers of available upward
 and downward incident radial edges are separately even: side centers and
 interior side or ridge vertices have $2$ edges each way, bottom and top rim
 vertices (including corners) have $2$ edges inward, and horizontal face
 interiors have none. Therefore each cut between $j$ and $j+1$ must have a
 mixed lower endpoint at height $j$, and the topmost cut must have a mixed
 upper endpoint at height $2L$ as well. This produces at least $2L+1$
 distinct heights among mixed vertices, so $w\ge 2L+1$.
 \item \emph{Case 2: Every original cube face meets $T$ evenly.} Identify
 the $8$ cube corners with $\mathbb{F}_2^3$. Then the indicator function of
 $T$ is orthogonal to $1,x,y,z$. Because the span of $\{1,x,y,z\}$ on
 $\mathbb{F}_2^3$ is self-orthogonal of dimension $4$, the indicator of $T$
 must be a nonconstant affine linear function. Choose a coordinate whose
 linear coefficient is $1$ as the vertical height. Every vertical ridge of
 the cube then has exactly one endpoint in $T$. By the pairing formula
 $|T\cap T'|\bmod 2$, the logical support must intersect every vertical
 ridge path constructed above, for either choice of side.

 Project horizontally onto $[0,2L]^2$. Every step between two vertices of a
 shared quadrangle has Manhattan length at most $2$, even across a cube fold
 where two adjacent face centers differ by $1$ in two coordinates. Each
 vertical ridge hit projects within distance $1$ in each coordinate of its
 corresponding square corner. Clamping coordinates to $[1,2L-1]^2$ is
 nonexpanding in Manhattan distance and yields points hitting all four
 corners of a square of side $s=2L-2$.

 For $L\ge 3$, a spanning tree on the connected support has projected
 Manhattan length at most $2(w-1)$ and at least $3s$: attach zero-length
 terminal leaves at the four corner hits, retain the subtree edges
 separating odd terminal counts, and pair incident edges at every even-degree
 vertex to obtain two edge-disjoint paths linking the four terminals in
 pairs. Linking diagonal corners costs at least $4s$; linking parallel sides
 forces total variation at least $2s$ in one coordinate while the connected
 tree spans at least $s$ in the other coordinate, totaling at least $3s$.
 Hence $2(w-1)\ge 3(2L-2)$, giving $w\ge 3L-2\ge 2L+1$.

 For $L=1$, choose at each of the four vertical ridges the side facing the
 next ridge cyclically; the resulting four ridge paths are pairwise
 vertex-disjoint, forcing $w\ge 4>3$. For $L=2$, the two paths along a
 given vertical ridge share only its mesh vertices, and the unions for
 distinct vertical ridges are pairwise disjoint because their square centers
 occupy distinct columns of squares. If $w\le 4$, each of the four disjoint
 unions would contain exactly one hit, which would have to lie on the ridge
 itself (to hit both sides); however, distinct vertical ridges project at
 Manhattan distance at least $4$ apart, contradicting connectedness by steps
 of length at most $2$. Thus $w\ge 5=2L+1$.
\end{itemize}
This establishes $[[12L^2+2,3,2L+1]]$ for all $L\ge 1$, with
$\eta=3(2L+1)^2/(12L^2+2)\to 1$.
\end{proof}

\subsection{Average check weight four permits positive rate and growing distance}\label{app:f_average}

\noindent\textit{Proof strategy.}---We sample a sparse binary parity-check
matrix $H$ of linear kernel distance and average column weight at most $3$,
form its self hypergraph product to obtain a CSS code with $k=\Theta(n)$ and
$d=\Omega(\sqrt{n})$, and dilute the basis with single-$Z$ ancillas until
the mean generator weight drops to at most four.

\begin{proof}[Proof of Theorem~\ref{thm:extremal}(d)]
For even $N$, sample $N$ columns independently, each equal to the binary XOR
of three uniformly chosen unit vectors in $\mathbb{F}_2^{N/2}$ with
replacement. A zero sum of $s$ columns requires every bin to be hit an even
number of times, which forces $s$ to be even and confines the $3s$ draws to
at most $3s/2$ bins. For even $s\le N/3$, a union bound gives the failure
probability at weight $s$ to be at most
\[
 \binom{N}{s}\binom{N/2}{3s/2}\left(\frac{3s}{N}\right)^{3s}
 \le \Bigl[e^{5/2} 3^{3/2}\sqrt{s/N}\Bigr]^s.
\]
Choose a constant $\delta\in(0,1/3)$ small enough that the bracket is
strictly below $1/2$ at $s=\delta N$. Summing over even $2\le s\le\delta N$
gives $o(1)$ as $N\to\infty$ by convergence at fixed $s$ and geometric
domination in the bulk. Retain a row basis from a successful matrix to
obtain a full-row-rank matrix $H\in\mathbb{F}_2^{m\times N}$ with
$m\le N/2$, total Hamming weight $|H|_1\le 3N$, and kernel minimum distance
at least $\delta N$.

Form the hypergraph product of $H$ with itself on two qubit arrays of sizes
$N^2$ and $m^2$, defining the $X$ and $Z$ check spaces by
\begin{align*}
 C_X &= \bigl\{(H^T M,\, M H^T) : M\in\mathbb{F}_2^{m\times N}\bigr\}, \\
 C_Z &= \bigl\{(P H,\, H P) : P\in\mathbb{F}_2^{N\times m}\bigr\}.
\end{align*}
The Frobenius inner products cancel identically, so $C_X\perp C_Z$. Because
$H$ has full row rank, the first coordinate maps are injective on both
spaces. The elementary matrices give independent bases of total rank
$h=2mN$, total check weight $W=2(N+m)|H|_1\le 9N^2$, and logical dimension
$k=N^2+m^2-2mN=(N-m)^2$. Any pure $X$ centralizer $(U,V)$ satisfies
$U H^T + H^T V = 0$. For every $x\in\ker H$, the vector $x^T U$ lies in
$\ker H$ and has weight at most the weight of $(U,V)$. If the weight of
$(U,V)$ is strictly below $\delta N$, every such $x^T U$ vanishes, so each
column of $U$ lies in $(\ker H)^\perp=\operatorname{im}H^T$, giving
$U=H^T M$ and then $V=M H^T$ by injectivity of $H^T$. Transposition yields
the same lower bound $\delta N$ for pure $Z$ logicals, and any mixed logical
operator has a nontrivial pure logical part, so $d\ge\delta N$.

Finally, append $A=\max\bigl(0,\lceil(W-4h)/3\rceil\bigr)$ independent
single-qubit $Z$ ancillas. Single-$Z$ factors on the ancillas clear modulo
stabilizers without altering $k$ or $d$. The augmented independent CSS basis
has mean check weight $(W+A)/(h+A)\le 4$, total physical length
$n=N^2+m^2+A=\Theta(N^2)$, $k=(N-m)^2\ge N^2/4=\Theta(n)$,
$d\ge\delta N=\Omega(\sqrt{n})$, and $\eta=kd^2/n\to\infty$. This completes
the proof of Theorem~\ref{thm:extremal}.
\end{proof}